\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath}
\usepackage{amssymb}
\providecommand{\fint}{\mathop{\rlap{\,-\,}\int}}
\usepackage{mathrsfs}
\usepackage{stmaryrd}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{authblk}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage[export]{adjustbox}
\usepackage{float}
\usepackage{longtable}

\usepackage{calc}
\usepackage{newunicodechar}
\usepackage{listings}
\usepackage{xurl}
\usepackage[numbers]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}

\let\origtextunderscore\_
\renewcommand{\_}{\origtextunderscore\allowbreak}

\usepackage{fancyhdr}
\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\small\textcopyright\ Copyright 2026 Catskills Research Company}%
  \fancyfoot[R]{\thepage}%
}

\usepackage[breakable,skins]{tcolorbox}
\definecolor{LeanGreen}{RGB}{20,120,80}
\newtcolorbox{sourcequote}[1]{%
  breakable,
  enhanced,
  colback=LeanGreen!5,
  colframe=LeanGreen!55!black,
  boxrule=0.45pt,
  arc=1.5pt,
  left=8pt, right=8pt, top=2pt, bottom=5pt,
  before skip=0.2\baselineskip,
  after skip=0.65\baselineskip,
  fontupper=\small,
  before upper={\setlength{\parindent}{1em}\setlength{\parskip}{0.35em}},
  title={#1},
  fonttitle=\sffamily\bfseries\scriptsize,
  colbacktitle=LeanGreen!14,
  coltitle=LeanGreen!80!black,
  toptitle=1.6pt,
  bottomtitle=1.6pt,
}

\definecolor{keywordcolor}{rgb}{0.7, 0.1, 0.1}
\definecolor{tacticcolor}{rgb}{0.0, 0.1, 0.6}
\definecolor{commentcolor}{rgb}{0.4, 0.4, 0.4}
\definecolor{symbolcolor}{rgb}{0.0, 0.1, 0.6}
\definecolor{sortcolor}{rgb}{0.1, 0.5, 0.1}
\definecolor{attributecolor}{rgb}{0.7, 0.1, 0.1}

\lstdefinelanguage{lean} {
mathescape=false,
texcl=false,
morekeywords=[1]{
import, prelude, protected, private, noncomputable, definition, meta, renaming,
hiding, parameter, parameters, begin, constant, constants,
lemma, variable, variables, theory,
print, theorem, example,
open, as, export, override, axiom, axioms, inductive, with,
structure, record, universe, universes,
alias, help, precedence, reserve, declare_trace, add_key_equivalence,
match, infix, infixl, infixr, notation, postfix, prefix, instance,
eval, reduce, check, end, this,
using, using_well_founded, namespace, section,
attribute, local, set_option, extends, include, omit, class,
raw, replacing,
calc, have, show, suffices, by, in, at, let, forall, Pi, fun,
exists, if, dif, then, else, assume, obtain, from, register_simp_ext, unless, break, continue,
mutual, do, def, run_cmd, const,
partial, mut, where, macro, syntax, deriving,
return, try, catch, for, macro_rules, declare_syntax_cat, abbrev},
morekeywords=[2]{Sort, Type, Prop},
morekeywords=[3]{
assumption,
apply, intro, intros, allGoals,
generalize, clear, revert, done, exact,
refine, repeat, cases, rewrite, rw,
simp, simp_all, contradiction,
constructor, injection,
induction,
},
literate=
{α}{{\ensuremath{\mathrm{\alpha}}}}1
{β}{{\ensuremath{\mathrm{\beta}}}}1
{γ}{{\ensuremath{\mathrm{\gamma}}}}1
{δ}{{\ensuremath{\mathrm{\delta}}}}1
{ε}{{\ensuremath{\mathrm{\varepsilon}}}}1
{ζ}{{\ensuremath{\mathrm{\zeta}}}}1
{η}{{\ensuremath{\mathrm{\eta}}}}1
{θ}{{\ensuremath{\mathrm{\theta}}}}1
{ι}{{\ensuremath{\mathrm{\iota}}}}1
{κ}{{\ensuremath{\mathrm{\kappa}}}}1
{μ}{{\ensuremath{\mathrm{\mu}}}}1
{ν}{{\ensuremath{\mathrm{\nu}}}}1
{ξ}{{\ensuremath{\mathrm{\xi}}}}1
{π}{{\ensuremath{\mathrm{\mathnormal{\pi}}}}}1
{ρ}{{\ensuremath{\mathrm{\rho}}}}1
{σ}{{\ensuremath{\mathrm{\sigma}}}}1
{τ}{{\ensuremath{\mathrm{\tau}}}}1
{φ}{{\ensuremath{\mathrm{\varphi}}}}1
{χ}{{\ensuremath{\mathrm{\chi}}}}1
{ψ}{{\ensuremath{\mathrm{\psi}}}}1
{ω}{{\ensuremath{\mathrm{\omega}}}}1
{Γ}{{\ensuremath{\mathrm{\Gamma}}}}1
{Δ}{{\ensuremath{\mathrm{\Delta}}}}1
{Θ}{{\ensuremath{\mathrm{\Theta}}}}1
{Λ}{{\ensuremath{\mathrm{\Lambda}}}}1
{Σ}{{\ensuremath{\mathrm{\Sigma}}}}1
{Φ}{{\ensuremath{\mathrm{\Phi}}}}1
{Ξ}{{\ensuremath{\mathrm{\Xi}}}}1
{Ψ}{{\ensuremath{\mathrm{\Psi}}}}1
{Ω}{{\ensuremath{\mathrm{\Omega}}}}1
{ℵ}{{\ensuremath{\aleph}}}1
{≤}{{\ensuremath{\leq}}}1
{≥}{{\ensuremath{\geq}}}1
{≠}{{\ensuremath{\neq}}}1
{≈}{{\ensuremath{\approx}}}1
{≡}{{\ensuremath{\equiv}}}1
{≃}{{\ensuremath{\simeq}}}1
{≤}{{\ensuremath{\leq}}}1
{≥}{{\ensuremath{\geq}}}1
{∂}{{\ensuremath{\partial}}}1
{∆}{{\ensuremath{\triangle}}}1 
{∫}{{\ensuremath{\int}}}1
{∑}{{\ensuremath{\mathrm{\Sigma}}}}1
{Π}{{\ensuremath{\mathrm{\Pi}}}}1
{⊥}{{\ensuremath{\perp}}}1
{∞}{{\ensuremath{\infty}}}1
{∂}{{\ensuremath{\partial}}}1
{∓}{{\ensuremath{\mp}}}1
{±}{{\ensuremath{\pm}}}1
{×}{{\ensuremath{\times}}}1
{⊕}{{\ensuremath{\oplus}}}1
{⊗}{{\ensuremath{\otimes}}}1
{⊞}{{\ensuremath{\boxplus}}}1
{∇}{{\ensuremath{\nabla}}}1
{√}{{\ensuremath{\sqrt}}}1
{⬝}{{\ensuremath{\cdot}}}1
{•}{{\ensuremath{\cdot}}}1
{∘}{{\ensuremath{\circ}}}1
{⁻}{{\ensuremath{^{-}}}}1
{▸}{{\ensuremath{\blacktriangleright}}}1
{∧}{{\ensuremath{\wedge}}}1
{∨}{{\ensuremath{\vee}}}1
{¬}{{\ensuremath{\neg}}}1
{⊢}{{\ensuremath{\vdash}}}1
{⟨}{{\ensuremath{\langle}}}1
{⟩}{{\ensuremath{\rangle}}}1
{↦}{{\ensuremath{\mapsto}}}1
{←}{{\ensuremath{\leftarrow}}}1
{<-}{{\ensuremath{\leftarrow}}}1
{→}{{\ensuremath{\rightarrow}}}1
{↔}{{\ensuremath{\leftrightarrow}}}1
{⇒}{{\ensuremath{\Rightarrow}}}1
{⟹}{{\ensuremath{\Longrightarrow}}}1
{⇐}{{\ensuremath{\Leftarrow}}}1
{⟸}{{\ensuremath{\Longleftarrow}}}1
{∩}{{\ensuremath{\cap}}}1
{∪}{{\ensuremath{\cup}}}1
{⊂}{{\ensuremath{\subseteq}}}1
{⊆}{{\ensuremath{\subseteq}}}1
{⊄}{{\ensuremath{\nsubseteq}}}1
{⊈}{{\ensuremath{\nsubseteq}}}1
{⊃}{{\ensuremath{\supseteq}}}1
{⊇}{{\ensuremath{\supseteq}}}1
{⊅}{{\ensuremath{\nsupseteq}}}1
{⊉}{{\ensuremath{\nsupseteq}}}1
{∈}{{\ensuremath{\in}}}1
{∉}{{\ensuremath{\notin}}}1
{∋}{{\ensuremath{\ni}}}1
{∌}{{\ensuremath{\notni}}}1
{∅}{{\ensuremath{\emptyset}}}1
{∖}{{\ensuremath{\setminus}}}1
{†}{{\ensuremath{\dag}}}1
{ℕ}{{\ensuremath{\mathbb{N}}}}1
{ℤ}{{\ensuremath{\mathbb{Z}}}}1
{ℝ}{{\ensuremath{\mathbb{R}}}}1
{ℚ}{{\ensuremath{\mathbb{Q}}}}1
{ℂ}{{\ensuremath{\mathbb{C}}}}1
{⌞}{{\ensuremath{\llcorner}}}1
{⌟}{{\ensuremath{\lrcorner}}}1
{⦃}{{\ensuremath{\{\!|}}}1
{⦄}{{\ensuremath{|\!\}}}}1
{‖}{{\ensuremath{\|}}}1
{₁}{{\ensuremath{_1}}}1
{₂}{{\ensuremath{_2}}}1
{₃}{{\ensuremath{_3}}}1
{₄}{{\ensuremath{_4}}}1
{₅}{{\ensuremath{_5}}}1
{₆}{{\ensuremath{_6}}}1
{₇}{{\ensuremath{_7}}}1
{₈}{{\ensuremath{_8}}}1
{₉}{{\ensuremath{_9}}}1
{₀}{{\ensuremath{_0}}}1
{ᵢ}{{\ensuremath{_i}}}1
{ⱼ}{{\ensuremath{_j}}}1
{ₐ}{{\ensuremath{_a}}}1
{¹}{{\ensuremath{^1}}}1
{ₙ}{{\ensuremath{_n}}}1
{ₘ}{{\ensuremath{_m}}}1
{ₚ}{{\ensuremath{_p}}}1
{↑}{{\ensuremath{\uparrow}}}1
{↓}{{\ensuremath{\downarrow}}}1
{...}{{\ensuremath{\ldots}}}1
{·}{{\ensuremath{\cdot}}}1
{▸}{{\ensuremath{\triangleright}}}1
{Σ}{{\color{symbolcolor}\ensuremath{\Sigma}}}1
{Π}{{\color{symbolcolor}\ensuremath{\Pi}}}1
{∀}{{\color{symbolcolor}\ensuremath{\forall}}}1
{∃}{{\color{symbolcolor}\ensuremath{\exists}}}1
{λ}{{\color{symbolcolor}\ensuremath{\mathrm{\lambda}}}}1
{\$}{{\color{symbolcolor}\$}}1
{:=}{{\color{symbolcolor}:=}}1
{=}{{\color{symbolcolor}=}}1
{<|>}{{\color{symbolcolor}<|>}}1
{<\$>}{{\color{symbolcolor}<\$>}}1
{+}{{\color{symbolcolor}+}}1
{*}{{\color{symbolcolor}*}}1,
morecomment=[s][\color{commentcolor}]{/-}{-/},
morecomment=[l][\itshape \color{commentcolor}]{--},
showstringspaces=false,
keepspaces=true,
morestring=[b]",
morestring=[d],
tabsize=3,
extendedchars=false,
sensitive=true,
breaklines=true,
breakatwhitespace=true,
basicstyle=\ttfamily\small,
captionpos=b,
columns=[l]fullflexible,
identifierstyle={\ttfamily\color{black}},
keywordstyle=[1]{\ttfamily\color{keywordcolor}},
keywordstyle=[2]{\ttfamily\color{sortcolor}},
keywordstyle=[3]{\ttfamily\color{tacticcolor}},
keywordstyle=[4]{\ttfamily\color{attributecolor}},
stringstyle=\ttfamily,
commentstyle={\ttfamily\footnotesize },
}

\lstdefinestyle{leanbox}{
  language=lean,
  basicstyle=\footnotesize\ttfamily,
  columns=fullflexible,
  keepspaces=true,
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  upquote=true,
  extendedchars=true,
  inputencoding=utf8,
  morekeywords=[1]{opaque, elab, elab_rules, module, public, section},
  morekeywords=[3]{
    rfl, ext, obtain, use, change, convert, congr, ring, linarith, norm_num,
    decide, native_decide, aesop, omega, gcongr, funext, congrArg, exact_mod_cast,
    push_neg, by_cases, by_contra, left, right, rcases, rintro,
    simp_rw, dsimp, unfold, fold, delta, rename_i,
    simpa, positivity, filter_upwards, fun_prop, field_simp, push_cast, norm_cast,
    nlinarith, ring_nf, bound, rwa, linear_combination, split_ifs, subst, trivial,
    choose, all_goals, any_goals, measurability, continuity, abel, lift,
    infer_instance, classical, specialize, exacts, haveI, nth_rw, nth_rewrite,
    interval_cases, exfalso, contrapose
  },
  literate=
    {§}{{\S}}1
    {¬}{{\ensuremath{\neg}}}1
    {·}{{\ensuremath{\cdot}}}1
    {×}{{\ensuremath{\times}}}1
    {Γ}{{\ensuremath{\Gamma}}}1
    {Δ}{{\ensuremath{\Delta}}}1
    {Η}{{\ensuremath{H}}}1
    {Θ}{{\ensuremath{\Theta}}}1
    {Κ}{{\ensuremath{K}}}1
    {Σ}{{\color{symbolcolor}\ensuremath{\Sigma}}}1
    {α}{{\ensuremath{\alpha}}}1
    {β}{{\ensuremath{\beta}}}1
    {λ}{{\color{symbolcolor}\ensuremath{\lambda}}}1
    {σ}{{\ensuremath{\sigma}}}1
    {τ}{{\ensuremath{\tau}}}1
    {φ}{{\ensuremath{\varphi}}}1
    {χ}{{\ensuremath{\chi}}}1
    {ψ}{{\ensuremath{\psi}}}1
    {ᵢ}{{\textsubscript{i}}}1
    {ⱼ}{{\textsubscript{j}}}1
    {—}{{\textemdash}}1
    {–}{{\textendash}}1
    {…}{{\ldots}}1
    {′}{{\ensuremath{^{\prime}}}}1
    {⁺}{{\textsuperscript{+}}}1
    {⁻}{{\textsuperscript{\ensuremath{-}}}}1
    {ⁱ}{{\textsuperscript{i}}}1
    {¹}{{\textsuperscript{1}}}1
    {₀}{{\textsubscript{0}}}1
    {₁}{{\textsubscript{1}}}1
    {₂}{{\textsubscript{2}}}1
    {₃}{{\textsubscript{3}}}1
    {₊}{{\textsubscript{+}}}1
    {ₙ}{{\textsubscript{n}}}1
    {ₚ}{{\textsubscript{p}}}1
    {ₖ}{{\textsubscript{k}}}1
    {ₘ}{{\textsubscript{m}}}1
    {ₜ}{{\textsubscript{t}}}1
    {ι}{{\ensuremath{\iota}}}1
    {ω}{{\ensuremath{\omega}}}1
    {ḡ}{{\={g}}}1
    {ē}{{\={e}}}1
    {ń}{{\'{n}}}1
    {ˢ}{{\textsuperscript{s}}}1
    {⦃}{{\textbraceleft\textbraceleft}}2
    {⦄}{{\textbraceright\textbraceright}}2
    {𝒵}{{\ensuremath{\mathcal{Z}}}}1
    {𝓕}{{\ensuremath{\mathcal{F}}}}1
    {𝓖}{{\ensuremath{\mathcal{G}}}}1
    {𝒯}{{\ensuremath{\mathcal{T}}}}1
    {𝕊}{{\ensuremath{\mathbb{S}}}}1
    {↛}{{\ensuremath{\nrightarrow}}}1
    {ℕ}{{\ensuremath{\mathbb{N}}}}1
    {←}{{\ensuremath{\leftarrow}}}1
    {↑}{{\ensuremath{\uparrow}}}1
    {→}{{\color{symbolcolor}\ensuremath{\rightarrow}}}1
    {↓}{{\ensuremath{\downarrow}}}1
    {↔}{{\ensuremath{\leftrightarrow}}}1
    {↥}{{\ensuremath{\Uparrow}}}1
    {↦}{{\color{symbolcolor}\ensuremath{\mapsto}}}1
    {↪}{{\ensuremath{\hookrightarrow}}}1
    {↟}{{\ensuremath{\Uparrow}}}1
    {⇄}{{\ensuremath{\rightleftarrows}}}1
    {⇑}{{\ensuremath{\Uparrow}}}1
    {⇒}{{\color{symbolcolor}\ensuremath{\Rightarrow}}}1
    {⨆}{{\ensuremath{\bigcup}}}1
    {𝕆}{{\ensuremath{\mathbb{O}}}}1
    {∀}{{\color{symbolcolor}\ensuremath{\forall}}}1
    {∃}{{\color{symbolcolor}\ensuremath{\exists}}}1
    {∅}{{\ensuremath{\emptyset}}}1
    {∈}{{\ensuremath{\in}}}1
    {∉}{{\ensuremath{\notin}}}1
    {∘}{{\ensuremath{\circ}}}1
    {∋}{{\ensuremath{\ni}}}1
    {∩}{{\ensuremath{\cap}}}1
    {∏}{{\ensuremath{\prod}}}1
    {∞}{{\ensuremath{\infty}}}1
    {⋂}{{\ensuremath{\bigcap}}}1
    {⋃}{{\ensuremath{\bigcup}}}1
    {∧}{{\ensuremath{\wedge}}}1
    {∨}{{\ensuremath{\vee}}}1
    {∪}{{\ensuremath{\cup}}}1
    {∼}{{\ensuremath{\sim}}}1
    {≠}{{\color{symbolcolor}\ensuremath{\neq}}}1
    {≤}{{\ensuremath{\leq}}}1
    {≥}{{\ensuremath{\geq}}}1
    {≪}{{\ensuremath{\ll}}}1
    {≃}{{\ensuremath{\simeq}}}1
    {≅}{{\ensuremath{\cong}}}1
    {⊆}{{\ensuremath{\subseteq}}}1
    {⊑}{{\ensuremath{\sqsubseteq}}}1
    {⊔}{{\ensuremath{\sqcup}}}1
    {⊓}{{\ensuremath{\sqcap}}}1
    {⊢}{{\ensuremath{\vdash}}}1
    {⊣}{{\ensuremath{\dashv}}}1
    {⊤}{{\ensuremath{\top}}}1
    {⊥}{{\ensuremath{\bot}}}1
    {⊨}{{\ensuremath{\vDash}}}1
    {⊬}{{\ensuremath{\nvdash}}}1
    {⊭}{{\ensuremath{\nvDash}}}1
    {⋀}{{\ensuremath{\bigwedge}}}1
    {⋁}{{\ensuremath{\bigvee}}}1
    {─}{{\ensuremath{-}}}1
    {│}{{\ensuremath{|}}}1
    {└}{{+}}1
    {├}{{+}}1
    {□}{{\ensuremath{\square}}}1
    {▸}{{\ensuremath{\blacktriangleright}}}1
    {◇}{{\ensuremath{\lozenge}}}1
    {⟨}{{\ensuremath{\langle}}}1
    {⟩}{{\ensuremath{\rangle}}}1
    {⟶}{{\color{symbolcolor}\ensuremath{\longrightarrow}}}2
    {⟷}{{\ensuremath{\longleftrightarrow}}}2
    {⟹}{{\color{symbolcolor}\ensuremath{\Longrightarrow}}}2
    {}{{\ensuremath{\tilde{t}}}}1
    {}{{\ensuremath{\tilde{\varphi}}}}1
    {}{{\ensuremath{\bar{x}}}}1
    {}{{\ensuremath{\bar{b}}}}1
    {}{{\ensuremath{\bar{a}}}}1
    {}{{\ensuremath{\widehat{\mathfrak{M}}}}}1
    {}{{\ensuremath{\hat{f}}}}1
    {}{{\ensuremath{\bar{B}}}}1
    {}{{\ensuremath{\tilde{f}}}}1
    {}{{\ensuremath{\hat{\varphi}}}}1
    {}{{\ensuremath{\tilde{h}}}}1
    {}{{\ensuremath{\hat{\psi}}}}1
    {}{{\ensuremath{\tilde{F}}}}1
    {}{{\ensuremath{\tilde{\nabla}}}}1
    {}{{\ensuremath{\hat{v}}}}1
    {}{{\ensuremath{\tilde{g}}}}1
    {}{{\ensuremath{\hat{p}}}}1
    {}{{\ensuremath{\tilde{G}}}}1
    {∸}{{\ensuremath{\dot{-}}}}1
    {⨁}{{\ensuremath{\oplus}}}1
    {⊙}{{\ensuremath{\odot}}}1
    {⊖}{{\ensuremath{\ominus}}}1
    {⊛}{{\ensuremath{\circledast}}}1
    {𝓛}{{\ensuremath{\mathcal{L}}}}1
    {ℳ}{{\ensuremath{\mathcal{M}}}}1
    {ℛ}{{\ensuremath{\mathcal{R}}}}1
    {ℱ}{{\ensuremath{\mathcal{F}}}}1
    {𝒢}{{\ensuremath{\mathcal{G}}}}1
    {𝒟}{{\ensuremath{\mathcal{D}}}}1
    {𝔐}{{\ensuremath{\mathfrak{M}}}}1
    {𝔻}{{\ensuremath{\mathbb{D}}}}1
    {Ł}{{\L}}1
    {ï}{{\"{\i}}}1
    {°}{{\ensuremath{^{\circ}}}}1
    {⋯}{{\ensuremath{\cdots}}}1
    {⌜}{{\ensuremath{\ulcorner}}}1
    {⌝}{{\ensuremath{\urcorner}}}1
    {⌊}{{\ensuremath{\lfloor}}}1
    {⌋}{{\ensuremath{\rfloor}}}1
    {ﬁ}{{fi}}2
    {ℝ}{{\ensuremath{\mathbb{R}}}}1
    {ℂ}{{\ensuremath{\mathbb{C}}}}1
    {ℤ}{{\ensuremath{\mathbb{Z}}}}1
    {ℚ}{{\ensuremath{\mathbb{Q}}}}1
    {𝕜}{{\ensuremath{\Bbbk}}}1
    {𝓝}{{\ensuremath{\mathcal{N}}}}1
    {ℜ}{{\ensuremath{\Re}}}1
    {ℑ}{{\ensuremath{\Im}}}1
    {ℓ}{{\ensuremath{\ell}}}1
    {∫}{{\ensuremath{\int}}}1
    {∬}{{\ensuremath{\iint}}}1
    {∂}{{\ensuremath{\partial}}}1
    {√}{{\ensuremath{\surd}}}1
    {∑}{{\ensuremath{\sum}}}1
    {−}{{\ensuremath{-}}}1
    {±}{{\ensuremath{\pm}}}1
    {≡}{{\ensuremath{\equiv}}}1
    {≈}{{\ensuremath{\approx}}}1
    {≍}{{\ensuremath{\asymp}}}1
    {⊗}{{\ensuremath{\otimes}}}1
    {⌈}{{\ensuremath{\lceil}}}1
    {⌉}{{\ensuremath{\rceil}}}1
    {‖}{{\ensuremath{\Vert}}}1
    {•}{{\ensuremath{\bullet}}}1
    {‹}{{\ensuremath{\langle}}}1
    {›}{{\ensuremath{\rangle}}}1
    {’}{{\textquoteright}}1
    {ν}{{\ensuremath{\nu}}}1
    {Ω}{{\ensuremath{\Omega}}}1
    {π}{{\ensuremath{\pi}}}1
    {θ}{{\ensuremath{\theta}}}1
    {μ}{{\ensuremath{\mu}}}1
    {δ}{{\ensuremath{\delta}}}1
    {ε}{{\ensuremath{\varepsilon}}}1
    {κ}{{\ensuremath{\kappa}}}1
    {Φ}{{\ensuremath{\Phi}}}1
    {ρ}{{\ensuremath{\rho}}}1
    {Ψ}{{\ensuremath{\Psi}}}1
    {γ}{{\ensuremath{\gamma}}}1
    {ϕ}{{\ensuremath{\phi}}}1
    {ζ}{{\ensuremath{\zeta}}}1
    {υ}{{\ensuremath{\upsilon}}}1
    {η}{{\ensuremath{\eta}}}1
    {ξ}{{\ensuremath{\xi}}}1
    {Ι}{{\ensuremath{\mathrm{I}}}}1
    {²}{{\textsuperscript{2}}}1
    {³}{{\textsuperscript{3}}}1
    {⁴}{{\textsuperscript{4}}}1
    {ⁿ}{{\textsuperscript{n}}}1
    {½}{{\ensuremath{\tfrac{1}{2}}}}1
    {ᵐ}{{\textsuperscript{m}}}1
    {ᶠ}{{\textsuperscript{f}}}1
    {ᵗ}{{\textsuperscript{t}}}1
    {ᵏ}{{\textsuperscript{k}}}1
    {ᵈ}{{\textsuperscript{d}}}1
    {ᵖ}{{\textsuperscript{p}}}1
    {ᵀ}{{\textsuperscript{T}}}1
    {ᶻ}{{\textsuperscript{z}}}1
    {ᵇ}{{\textsuperscript{b}}}1
    {ᶜ}{{\textsuperscript{c}}}1
    {ₓ}{{\textsubscript{x}}}1
    {ₐ}{{\textsubscript{a}}}1
    {ᵧ}{{\textsubscript{\ensuremath{\gamma}}}}1
    {ₗ}{{\textsubscript{l}}}1
    {ô}{{\^{o}}}1
    {é}{{\'{e}}}1
    {ö}{{\"{o}}}1
    {⨅}{{\ensuremath{\bigsqcap}}}1
    {≻}{{\ensuremath{\succ}}}1
    {≼}{{\ensuremath{\preccurlyeq}}}1
    {“}{{\textquotedblleft}}1
    {”}{{\textquotedblright}}1
    {∣}{{\ensuremath{\mid}}}1
    {⊕}{{\ensuremath{\oplus}}}1
    {⊇}{{\ensuremath{\supseteq}}}1
    {⊂}{{\ensuremath{\subset}}}1
    {⊃}{{\ensuremath{\supset}}}1
    {⟺}{{\ensuremath{\Longleftrightarrow}}}2
    {⟸}{{\ensuremath{\Longleftarrow}}}2
    {◁}{{\ensuremath{\triangleleft}}}1
    {✓}{{\ensuremath{\checkmark}}}1
    {æ}{{\ae}}1
    {ₑ}{{\textsubscript{e}}}1
    {⟪}{{\ensuremath{\langle\!\langle}}}2
    {⟫}{{\ensuremath{\rangle\!\rangle}}}2
    {⋆}{{\ensuremath{\star}}}1
    {∇}{{\ensuremath{\nabla}}}1
    {ℙ}{{\ensuremath{\mathbb{P}}}}1
    {⨍}{{\ensuremath{\fint}}}1
    {⁰}{{\textsuperscript{0}}}1
    {𝓔}{{\ensuremath{\mathcal{E}}}}1
    {𝔼}{{\ensuremath{\mathbb{E}}}}1
    {Ξ}{{\ensuremath{\Xi}}}1
    {Λ}{{\ensuremath{\Lambda}}}1
    {ĝ}{{\^{g}}}1
    {≲}{{\ensuremath{\lesssim}}}1
    {⇀}{{\ensuremath{\rightharpoonup}}}1
    {𝓗}{{\ensuremath{\mathcal{H}}}}1
    {𝓦}{{\ensuremath{\mathcal{W}}}}1
    {ó}{{\'{o}}}1
    {ŵ}{{\^{w}}}1
    {𝓢}{{\ensuremath{\mathcal{S}}}}1
    {ĥ}{{\^{h}}}1
    {∙}{{\ensuremath{\bullet}}}1
    {ᗮ}{{\ensuremath{\perp}}}1
    {û}{{\^{u}}}1
    {𝓑}{{\ensuremath{\mathcal{B}}}}1
    {𝔅}{{\ensuremath{\mathfrak{B}}}}1
    {⇐}{{\ensuremath{\Leftarrow}}}1
    {𝓜}{{\ensuremath{\mathcal{M}}}}1
    {ł}{{\l}}1
    {₄}{{\textsubscript{4}}}1
    {ŷ}{{\^{y}}}1
    {∖}{{\ensuremath{\setminus}}}1
    {∓}{{\ensuremath{\mp}}}1
    {≿}{{\ensuremath{\succsim}}}1
    {⋡}{{\ensuremath{\not\succsim}}}1
    {⋙}{{\ensuremath{\ggg}}}1
    {ℒ}{{\ensuremath{\mathcal{L}}}}1
    {𝒰}{{\ensuremath{\mathcal{U}}}}1
    {𝔽}{{\ensuremath{\mathbb{F}}}}1
    {}{{\ensuremath{\hat{P}}}}1
    {:=}{{\color{symbolcolor}:=}}2
    {=}{{\color{symbolcolor}=}}1
}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{φ}{\ensuremath{\varphi}}
\newunicodechar{μ}{\ensuremath{\mu}}
\newunicodechar{χ}{\ensuremath{\chi}}
\newunicodechar{ψ}{\ensuremath{\psi}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{Δ}{\ensuremath{\Delta}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{≿}{\ensuremath{\succsim}}
\newunicodechar{⋡}{\ensuremath{\not\succsim}}
\newunicodechar{⋙}{\ensuremath{\ggg}}
\newunicodechar{ℒ}{\ensuremath{\mathcal{L}}}
\newunicodechar{𝒰}{\ensuremath{\mathcal{U}}}
\newunicodechar{𝔽}{\ensuremath{\mathbb{F}}}
\newunicodechar{𝕂}{\ensuremath{\mathbb{K}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{□}{\ensuremath{\square}}
\newunicodechar{◇}{\ensuremath{\lozenge}}
\newunicodechar{∼}{\ensuremath{\sim}}
\newunicodechar{∸}{\ensuremath{\dot{-}}}
\newunicodechar{→}{\ensuremath{\rightarrow}}
\newunicodechar{←}{\ensuremath{\leftarrow}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{⇒}{\ensuremath{\Rightarrow}}
\newunicodechar{⟶}{\ensuremath{\longrightarrow}}
\newunicodechar{⟷}{\ensuremath{\longleftrightarrow}}
\newunicodechar{⟹}{\ensuremath{\Longrightarrow}}
\newunicodechar{⟺}{\ensuremath{\Longleftrightarrow}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{⊢}{\ensuremath{\vdash}}
\newunicodechar{⊨}{\ensuremath{\vDash}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{≈}{\ensuremath{\approx}}
\newunicodechar{≍}{\ensuremath{\asymp}}
\newunicodechar{≅}{\ensuremath{\cong}}
\newunicodechar{≪}{\ensuremath{\ll}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊇}{\ensuremath{\supseteq}}
\newunicodechar{⊋}{\ensuremath{\supsetneq}}
\newunicodechar{⊑}{\ensuremath{\sqsubseteq}}
\newunicodechar{⊔}{\ensuremath{\sqcup}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}
\newunicodechar{⊤}{\ensuremath{\top}}
\newunicodechar{⊥}{\ensuremath{\bot}}
\newunicodechar{⊣}{\ensuremath{\dashv}}
\newunicodechar{↪}{\ensuremath{\hookrightarrow}}
\newunicodechar{↟}{\ensuremath{\Uparrow}}
\newunicodechar{⇄}{\ensuremath{\rightleftarrows}}
\newunicodechar{⇑}{\ensuremath{\Uparrow}}
\newunicodechar{⨆}{\ensuremath{\bigcup}}
\newunicodechar{𝕆}{\ensuremath{\mathbb{O}}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{⊕}{\ensuremath{\oplus}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{⟨}{\ensuremath{\langle}}
\newunicodechar{⟩}{\ensuremath{\rangle}}
\newunicodechar{₀}{\textsubscript{0}}
\newunicodechar{₁}{\textsubscript{1}}
\newunicodechar{ₙ}{\textsubscript{n}}
\newunicodechar{⁺}{\textsuperscript{+}}
\newunicodechar{′}{\ensuremath{^{\prime}}}
\newunicodechar{¹}{\textsuperscript{1}}
\newunicodechar{ⁱ}{\textsuperscript{i}}
\newunicodechar{⁻}{\textsuperscript{-}}
\newunicodechar{ⁿ}{\textsuperscript{n}}
\newunicodechar{₂}{\textsubscript{2}}
\newunicodechar{₃}{\textsubscript{3}}
\newunicodechar{ₖ}{\textsubscript{k}}
\newunicodechar{ₘ}{\textsubscript{m}}
\newunicodechar{ₚ}{\textsubscript{p}}
\newunicodechar{ₜ}{\textsubscript{t}}
\newunicodechar{ᵢ}{\textsubscript{i}}
\newunicodechar{ⱼ}{\textsubscript{j}}
\newunicodechar{₊}{\textsubscript{+}}
\newunicodechar{Η}{\ensuremath{\mathrm{H}}}
\newunicodechar{Θ}{\ensuremath{\Theta}}
\newunicodechar{Κ}{\ensuremath{\mathrm{K}}}
\newunicodechar{Σ}{\ensuremath{\Sigma}}
\newunicodechar{ι}{\ensuremath{\iota}}
\newunicodechar{λ}{\ensuremath{\lambda}}
\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{≤}{\ensuremath{\leq}}
\newunicodechar{≥}{\ensuremath{\geq}}
\newunicodechar{≃}{\ensuremath{\simeq}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∋}{\ensuremath{\ni}}
\newunicodechar{∅}{\ensuremath{\emptyset}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{∨}{\ensuremath{\vee}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{⋀}{\ensuremath{\bigwedge}}
\newunicodechar{⋁}{\ensuremath{\bigvee}}
\newunicodechar{⋂}{\ensuremath{\bigcap}}
\newunicodechar{⊬}{\ensuremath{\nvdash}}
\newunicodechar{⊭}{\ensuremath{\nvDash}}
\newunicodechar{↑}{\ensuremath{\uparrow}}
\newunicodechar{↓}{\ensuremath{\downarrow}}
\newunicodechar{↥}{\ensuremath{\Uparrow}}
\newunicodechar{⟸}{\ensuremath{\Longleftarrow}}
\newunicodechar{⨅}{\ensuremath{\bigcap}}
\newunicodechar{◁}{\ensuremath{\triangleleft}}
\newunicodechar{▸}{\ensuremath{\blacktriangleright}}
\newunicodechar{𝓕}{\ensuremath{\mathcal{F}}}
\newunicodechar{𝓖}{\ensuremath{\mathcal{G}}}
\newunicodechar{𝕊}{\ensuremath{\mathbb{S}}}
\newunicodechar{↛}{\ensuremath{\nrightarrow}}
\newunicodechar{─}{\-}
\newunicodechar{└}{\textasciigrave{}|}
\newunicodechar{├}{\textbar{}}
\newunicodechar{ē}{\={e}}
\newunicodechar{ń}{\'{n}}
\newunicodechar{ḡ}{\={g}}
\newunicodechar{·}{\textperiodcentered{}}
\newunicodechar{—}{\textemdash{}}
\newunicodechar{–}{\textendash{}}
\newunicodechar{…}{\ldots}
\newunicodechar{§}{\S}
\newunicodechar{│}{\ensuremath{\mid}}
\newunicodechar{✓}{\ensuremath{\checkmark}}
\newunicodechar{æ}{\ae}
\newunicodechar{ö}{\"o}
\newunicodechar{ˢ}{\textsuperscript{s}}
\newunicodechar{Φ}{\ensuremath{\Phi}}
\newunicodechar{Ψ}{\ensuremath{\Psi}}
\newunicodechar{Ω}{\ensuremath{\Omega}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{ν}{\ensuremath{\nu}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{π}{\ensuremath{\pi}}
\newunicodechar{ϕ}{\ensuremath{\phi}}
\newunicodechar{ᵀ}{\ensuremath{^{T}}}
\newunicodechar{ᵇ}{\ensuremath{^{b}}}
\newunicodechar{ᵈ}{\ensuremath{^{d}}}
\newunicodechar{ᵏ}{\ensuremath{^{k}}}
\newunicodechar{ᵖ}{\ensuremath{^{p}}}
\newunicodechar{ᵗ}{\ensuremath{^{t}}}
\newunicodechar{ᵧ}{\ensuremath{_{\gamma}}}
\newunicodechar{ᶻ}{\ensuremath{^{z}}}
\newunicodechar{ₐ}{\ensuremath{_{a}}}
\newunicodechar{ₓ}{\ensuremath{_{x}}}
\newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
\newunicodechar{ℑ}{\ensuremath{\Im}}
\newunicodechar{ℜ}{\ensuremath{\Re}}
\newunicodechar{∂}{\ensuremath{\partial}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{∓}{\ensuremath{\mp}}
\newunicodechar{√}{\ensuremath{\surd}}
\newunicodechar{∫}{\ensuremath{\int}}
\newunicodechar{∬}{\ensuremath{\iint}}
\newunicodechar{⊗}{\ensuremath{\otimes}}
\newunicodechar{𝒜}{\ensuremath{\mathcal{A}}}
\newunicodechar{𝒯}{\ensuremath{\mathcal{T}}}
\newunicodechar{𝒱}{\ensuremath{\mathcal{V}}}

\hypersetup{pdftitle={Formalization of Comparative Expectations},pdfauthor={Lars Warren Ericson}}

\title{\textbf{Formalization of Comparative Expectations}}

        \author[1]{\textbf{Lars Warren Ericson}}
        \affil[1]{Catskills Research Company}
        \affil[1]{\url{https://github.com/catskillsresearch/pedersen-2014}}
        \affil[1]{\texttt{lars.ericson@catskillsresearch.com}}

        \date{\today}

\begin{document}

        \maketitle

        \begin{center}
          \small
          \textbf{ORCID:} 0000-0001-8299-9361 \\
          \textbf{Source paper:} A.~P. Pedersen, \emph{Comparative Expectations}, \emph{Studia Logica} 102 (2014), 811--848, DOI~\href{https://doi.org/10.1007/s11225-013-9539-7}{10.1007/s11225-013-9539-7} \\
          \textbf{Palomar Registration:} \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-21-000131&version=1}
        \end{center}

        \begin{abstract}
        \footnotesize
        This is a Lean 4 / Mathlib formalization of Arthur Paul Pedersen, \emph{``Comparative Expectations''}, \emph{Studia Logica} 102 (2014), 811--848 (DOI: 10.1007/s11225-013-9539-7) \cite{Pedersen2014}. The paper formulates a qualitative criterion of coherence for comparative judgments between gambles over an arbitrary state space \(\Omega\) and proves qualitative analogues of Bruno de Finetti's bookmaking theorem and Fundamental Theorem of Prevision, culminating in a numerical representation theorem in a (generally non-Archimedean) totally ordered field extension of \(\mathbb{R}\).

The formalization proves, sorry-free and with no axioms beyond Lean's standard \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, all seventeen numbered results of the paper: de Finetti's finite-additivity and extension theorems (Fact 2.2 and Fact 2.3 (i)(a), (i)(b), and (ii)), the integer-lottery counterexample separating de Finetti coherence from strict coherence (Example 2.5), the zero-sum characterization and qualitative reformulation of de Finetti's account (Proposition 3.1, Theorem 3.3 (1)--(3), and Proposition 3.4), the equivalence of qualitative coherence with \(\mathbb{K}\)-linear comparative expectation structures on complete relations (Proposition 4.3), Suzumura cycle consistency (Lemma 5.1), the Fundamental Theorem of Comparative Expectations and its weak-order and preorder extension consequences (Theorem 5.2, Theorem 5.3, Corollary 5.4, and Proposition 5.5), and the numerical representation theorem (Theorem 6.2, \(\mathrm{I} \iff \mathrm{II} \iff \mathrm{III}\)).

Every result of Pedersen (2014) formalizes as stated; no errors or counterexamples were found in the paper. Minor explicit assumptions and generalizations---most notably explicit nonemptiness \texttt{[Nonempty\ Ω]} where \(1 \neq 0\) is needed, and the independent proof of Theorem 6.2 (\(\mathrm{II} \Rightarrow \mathrm{III}\)), which the paper defers to an unpublished companion manuscript \cite{Pedersen2013} and which is proved here via finite-dimensional lexicographic \(\mathbb{K}\)-linear functionals glued by an ultrafilter into the ultrapower \texttt{Filter.Germ\ U\ ℝ}---are recorded in the Introduction and in the module notes. The stronger Hahn-field power-series refinement sketched on pp.~844--845 is not formalized.

Source manuscripts provided by the author; not reviewed by the author.

Library, writeup, and proof-hole board: https://github.com/catskillsresearch/pedersen-2014
        \end{abstract}

        \clearpage
        \tableofcontents
        \clearpage
        \listoffigures
        \clearpage

\clearpage
\section{Introduction}\label{introduction}

\subsection{Overview of the paper and formalization}\label{overview-of-the-paper-and-formalization}

Arthur Paul Pedersen's \emph{``Comparative Expectations''} (\emph{Studia Logica} 102 (2014), 811--848) \cite{Pedersen2014} develops a qualitative theory of comparative expectations for arbitrary (not necessarily bounded or measurable) real-valued gambles on a state space \(\Omega\). Whereas de Finetti's classical quantitative coherence criterion \cite{deFinetti1949,deFinetti1974a,deFinetti1974b} restricts attention to bounded gambles and fails to enforce weak dominance or regularity---as illustrated by the integer lottery (Example 2.5)---Pedersen's qualitative criterion (C) applies to arbitrary gambles over any totally ordered subfield \(\mathbb{K} \subseteq \mathbb{R}\), respects weak dominance, and yields a qualitative Fundamental Theorem of Comparative Expectations (Theorem 5.2) together with a numerical representation by a \(\mathbb{K}\)-linear finitely additive expectation taking values in a totally ordered field extension \(\mathbb{F}\) of \(\mathbb{R}\) (Theorem 6.2).

This report documents a complete, mechanically checked Lean 4 / Mathlib formalization \cite{Lean4,Mathlib} of all seventeen numbered results of Pedersen (2014). The library builds cleanly under \texttt{leanprover/\allowbreak{}lean4:v4.36.0-rc2} and Mathlib \texttt{v4.36.0-rc2} with zero errors, zero warnings, no \texttt{sorry}, \texttt{admit}, \texttt{axiom}, or \texttt{native\_\allowbreak{}decide}, and depends only on Lean's three standard axioms \texttt{propext}, \texttt{Classical.\allowbreak{}choice}, and \texttt{Quot.\allowbreak{}sound}.

\subsection{Library structure and module dependencies}\label{library-structure-and-module-dependencies}

The library is organized into six mathematical modules mirroring Sections 1--6 of Pedersen (2014), together with a root import barrel \texttt{Comparative\allowbreak{}Expectations.\allowbreak{}lean}, totaling 3,640 lines of Lean 4 and 124 declarations:

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Module
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Paper section
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Main results formalized
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{Comparative\allowbreak{}Expectations/\allowbreak{}Basic.\allowbreak{}lean} & §1 (pp.~816--821) & Gambles, order relations, extensions, dominance notions, \texttt{Ordered\allowbreak{}Field\allowbreak{}Extension}, \(\mathbb{K}\)-linear spaces \\
\texttt{Comparative\allowbreak{}Expectations/\allowbreak{}De\allowbreak{}Finetti.\allowbreak{}lean} & §2 (pp.~821--828) & Def. 2.1, Fact 2.2, Fact 2.3 (i)(a), (i)(b), (ii), Def. 2.4, Example 2.5 \\
\texttt{Comparative\allowbreak{}Expectations/\allowbreak{}Previsions.\allowbreak{}lean} & §3 (pp.~829--834) & Prop. 3.1 (DFZ), Def. 3.2 (DF1--DF3), Thm. 3.3 (1)--(3), Prop. 3.4 (DF3\(\mathbb{R}\)) \\
\texttt{Comparative\allowbreak{}Expectations/\allowbreak{}Expectations.\allowbreak{}lean} & §4 (pp.~835--839) & Def. 4.1 (C), Def. 4.2 (Q1--Q3), Prop. 4.3 \\
\texttt{Comparative\allowbreak{}Expectations/\allowbreak{}Fundamental.\allowbreak{}lean} & §5 (pp.~839--842) & Lemma 5.1, Thm. 5.2, Thm. 5.3, Cor. 5.4, Prop. 5.5 \\
\texttt{Comparative\allowbreak{}Expectations/\allowbreak{}Representation.\allowbreak{}lean} & §6 (pp.~842--845) & Def. 6.1 (E1--E3), Thm. 6.2 (\(\mathrm{I} \iff \mathrm{II} \iff \mathrm{III}\)) \\
\texttt{Comparative\allowbreak{}Expectations.\allowbreak{}lean} & Root & Imports all six modules \\
\end{longtable}
}

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-ComparativeExpectations-418881be88.png}
\caption{Module import graph of the ComparativeExpectations library}
\end{figure}

Each chapter below covers one section of Pedersen (2014). It opens with a short orientation and a Graphviz dependency blueprint of the declarations inside that section's module, followed by one subsection per Lean file. Each module subsection has three parts in order: (1) green paper boxes containing original, mathematically equivalent \textbf{(AI paraphrase)} statements of the corresponding passages of Pedersen (2014) (omitted only for the root import barrel), (2) an AI-generated mathematical-English translation of every declaration in the module with alignment notes, and (3) a clickable link to the source file on GitHub followed by its pretty-printed Lean 4 listing.

\subsection{Modelling choices, observations, and proof-route notes}\label{modelling-choices-observations-and-proof-route-notes}

No mathematical errors or counterexamples were found in Pedersen (2014). The following observations and modelling choices are recorded to make the exact correspondence between the paper and the Lean statements transparent:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Explicit nonemptiness of \(\Omega\).} The paper implicitly assumes that the state space \(\Omega\) is nonempty. Where \(1 \neq 0\) as gambles is needed (so that axioms (P1) and (E1) are non-vacuous), the Lean statements carry the explicit typeclass hypothesis \texttt{{[}Nonempty\ Ω{]}}: specifically in Fact 2.3 (all parts), Theorem 3.3 (2)--(3), and Theorem 6.2.
\item
  \textbf{Fact 2.2 without boundedness.} In \texttt{De\allowbreak{}Finetti.\allowbreak{}lean}, \texttt{fact\_\allowbreak{}2\_\allowbreak{}2} drops the paper's assumption that the gambles in \(\mathcal{K}\) are bounded; the proof goes through without boundedness, giving a strictly more general statement.
\item
  \textbf{Fact 2.3 bound sets with \(n = 0\).} The lower and upper prevision sets \texttt{lower\allowbreak{}Prevision\allowbreak{}Set} and \texttt{upper\allowbreak{}Prevision\allowbreak{}Set} in \texttt{De\allowbreak{}Finetti.\allowbreak{}lean} allow \(n = 0\) terms in the linear combination (whereas the paper writes \(n > 0\)). The two definitions agree whenever \(\mathcal{K}\) is nonempty and differ only when \(\mathcal{K} = \emptyset\), where allowing \(n = 0\) keeps the sets nonempty for every bounded gamble \(f\).
\item
  \textbf{Fact 2.3 (i)(a) and (i)(b) without boundedness of \(\mathcal{K}\).} In Pedersen (2014), Fact 2.3 assumes that every gamble in the original collection \(\mathcal{K}\) is bounded. The Lean statements \texttt{fact\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}i\_\allowbreak{}a} and \texttt{fact\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}i\_\allowbreak{}b} in \texttt{De\allowbreak{}Finetti.\allowbreak{}lean} (and their counterparts in \texttt{Challenge.\allowbreak{}lean}) impose no boundedness hypothesis on \(\mathcal{K}\): they require only that \(P\) is de Finetti coherent on \(\mathcal{K}\) and that the added gamble \(f\) is bounded (\texttt{Is\allowbreak{}Bounded\allowbreak{}Gamble\ f}). This is a generalization of the paper's statements. Fact 2.3 (ii) still requires the larger collection \(\mathcal{Y}\) to consist of bounded gambles (\texttt{Is\allowbreak{}Bounded\allowbreak{}Collection\ Y}).
\item
  \textbf{Independent proof of Theorem 6.2 (\(\mathrm{II} \Rightarrow \mathrm{III}\)).} Pedersen (2014) defers the proof of \(\mathrm{II} \Rightarrow \mathrm{III}\) in Theorem 6.2 to his unpublished companion manuscript \cite{Pedersen2013}, which uses a Hahn embedding into a Hahn power-series field. Here, \texttt{Representation.\allowbreak{}lean} proves \(\mathrm{II} \Rightarrow \mathrm{III}\) directly and self-containedly: strong induction on \texttt{Module.\allowbreak{}finrank\ K\ W} constructs a finite-dimensional lexicographic \(\mathbb{K}\)-linear representation via Dedekind-cut functionals (\texttt{exists\_\allowbreak{}lex\_\allowbreak{}rep\_\allowbreak{}fin\allowbreak{}Dim}), polynomial evaluation at a sufficiently small \(\varepsilon > 0\) yields a single real-valued \(\mathbb{K}\)-linear functional representing the order on any finite set \(S\) and normalized at the constant gamble \(1\) (\texttt{exists\_\allowbreak{}functional\_\allowbreak{}rep\_\allowbreak{}on\_\allowbreak{}finset}), and an ultrafilter \(U\) on \texttt{Finset\ L} refining \texttt{Filter.\allowbreak{}at\allowbreak{}Top} glues these functionals into the ultrapower ordered field extension \texttt{Filter.\allowbreak{}Germ\ U\ ℝ} (\texttt{ultraproduct\allowbreak{}Field}, cf.~\cite{Keisler1962}). This proves statement \(\mathrm{III}\) exactly as stated (existence of some totally ordered field extension \(\mathbb{F}\) of \(\mathbb{R}\)). The stronger Hahn-field power-series refinement sketched on pp.~844--845 is not formalized.
\item
  \textbf{External results proved from first principles.} Fact 2.2 and Fact 2.3 are cited without proof in Pedersen (2014) from de Finetti \cite{deFinetti1949,deFinetti1974a,deFinetti1974b}; both are proved from first principles here. Similarly, while the remark after Lemma 5.1 cites Suzumura \cite{Suzumura1976}, extendability to a weak order is proved directly in Theorems 5.2 and 5.3.
\item
  \textbf{First-pass corrections.} An initial uncompiled single-file draft by Gemini 4 Neon \cite{ai-gemini-4-neon} failed with 126 compilation errors and contained two substantive mistakes (both in the draft, not in the paper): a sign error in the \(a < 0\) case of the proof of Fact 2.3 (i)(b), and an overly narrow statement of Theorem 5.2 requiring incomparability on the unrestricted relation rather than the relation restricted to \(\mathcal{X}\). Grok Bot \cite{ai-grok-bot} split the development into six modules, repaired all build errors for Mathlib \texttt{v4.36.0-rc2}, corrected the Fact 2.3 (i)(b) proof, and aligned Theorem 5.2 with the paper via \texttt{restrict\allowbreak{}Rel\ X\ R}.
\end{enumerate}

\subsection{Dependencies, provenance, AI tooling, and paraphrase notice}\label{dependencies-provenance-ai-tooling-and-paraphrase-notice}

\textbf{Dependencies.} The library depends only on Lean 4 (\texttt{leanprover/\allowbreak{}lean4:v4.36.0-rc2}) \cite{Lean4} and Mathlib (\texttt{v4.36.0-rc2}) \cite{Mathlib}, with no external vendored Lean packages.

\textbf{Provenance.} Source manuscripts provided by the author; not reviewed by the author. Lars Warren Ericson (Catskills Research Company) directed the formalization, verification, and writeup, and takes responsibility for this report.

\textbf{AI tools used.}

\textbf{Copyright, license, and paraphrase notice.} No copies of third-party PDFs and no verbatim quotations or excerpts from Pedersen (2014) or any other third-party publication are included in this repository snapshot. All cited publications are referenced by DOI or bibliographic citation; Pedersen (2014) is cited as \emph{Studia Logica} 102 (2014), 811--848, DOI \href{https://doi.org/10.1007/s11225-013-9539-7}{10.1007/s11225-013-9539-7} \cite{Pedersen2014}. The green paper boxes throughout this report (\texttt{scripts/\allowbreak{}writeup\_\allowbreak{}paper\_\allowbreak{}boxes.\allowbreak{}py}, \texttt{Writeup/\allowbreak{}}, and this \texttt{Comparative\allowbreak{}Expectations.\allowbreak{}pdf}) are original, mathematically equivalent \textbf{(AI paraphrase)} statements written in fresh prose, citing the exact section, page, and numbered item with attribution to Pedersen (2014). Therefore all original Lean 4 code, scripts, writeup sources, and \texttt{Comparative\allowbreak{}Expectations.\allowbreak{}pdf} in this snapshot are original work licensed under the Apache License, Version 2.0, copyright 2026 Lars Warren Ericson (Catskills Research Company).

\clearpage
\section{Pedersen §1 Preliminaries and Basic Framework}\label{pedersen-1-preliminaries-and-basic-framework}

Paper §1 (pp.~816--821) introduces the formal framework: state space \(\Omega\), gambles \(f : \Omega \to \mathbb{R}\), constant and indicator gambles, binary relations and order properties on a set \(X\), strict and indifference parts, relation extensions, ordered field extensions of \(\mathbb{R}\), \(\mathbb{K}\)-linear spaces of gambles, and the four pointwise dominance relations (dominance, weak dominance, simple dominance, and uniform simple dominance). This chapter covers \texttt{Basic.\allowbreak{}lean} and the root barrel \texttt{Comparative\allowbreak{}Expectations.\allowbreak{}lean}.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section1-202052f416.png}
\caption{Declaration dependency graph for Pedersen §1 Preliminaries and Basic Framework}
\end{figure}

\subsection{Gambles, order relations, dominance, and K-linear spaces}\label{gambles-order-relations-dominance-and-k-linear-spaces}

\begin{sourcequote}{Pedersen (2014), Studia Logica 102 (AI paraphrase)}
\textbf{Pedersen (2014), Studia Logica 102, pp.~820--821, §1 Preliminaries (gambles, relations, extensions, dominance, and K-linear spaces) (AI paraphrase)}

Fix a nonempty state space \(\Omega\). A \emph{gamble} on \(\Omega\) is a real-valued function \(f : \Omega \to \mathbb{R}\); for \(t \in \mathbb{R}\) the constant gamble taking value \(t\) everywhere is denoted \(t\), and for an event \(S \subseteq \Omega\) its indicator gamble is \(\mathbf{1}_S\). For a binary relation \(R\) on a set \(X\), \(R\) is a \emph{preorder} if it is reflexive and transitive, a \emph{weak order} if it is complete and transitive, a \emph{partial order} if it is an antisymmetric preorder, and a \emph{total order} if it is an antisymmetric weak order. The strict part \(x \succ y\) is \(x R y \land \neg(y R x)\), the indifference part \(x \approx y\) is \(x R y \land y R x\), and the upper section of \(x\) in \(A\) is \(A_{Rx} = \{a \in A : a R x\}\). A pair \((Y, R')\) \emph{extends} \((X, R)\) if \(X \subseteq Y\), \(R \subseteq R'\) on \(X\), and \(\succ \subseteq \succ'\) on \(X\).

An \emph{ordered field extension} of \(\mathbb{R}\) is a totally ordered field \(\mathbb{F}\) containing \(\mathbb{R}\) as an ordered subfield. For a subfield \(\mathbb{K} \subseteq \mathbb{R}\), a \emph{\(\mathbb{K}\)-linear space} of gambles is a subset \(\mathcal{L} \subseteq \mathbb{R}^\Omega\) closed under \(\mathbb{K}\)-linear combinations, and is \emph{unital} if \(1 \in \mathcal{L}\). Four pointwise dominance relations compare gambles \(f, g \in \mathbb{R}^\Omega\): \emph{dominance} \(f \ge g\) (\(\forall \omega, f(\omega) \ge g(\omega)\)); \emph{weak dominance} \(f > g\) (\(f \ge g\) and \(\exists \omega, f(\omega) > g(\omega)\)); \emph{simple dominance} \(f \blacktriangleright g\) (\(\forall \omega, f(\omega) > g(\omega)\)); and \emph{uniform simple dominance} \(f \ggg g\) (\(\exists \varepsilon > 0\, \forall \omega, f(\omega) \ge g(\omega) + \varepsilon\)).
\end{sourcequote}

\emph{AI-generated mathematical-English summary of \texttt{Comparative\allowbreak{}Expectations/\allowbreak{}Basic.\allowbreak{}lean} (generated by Grok Bot; every declaration below is backed by machine-checked Lean 4 code).}

\textbf{Alignment notes.} All order-theoretic predicates are parameterized explicitly by the domain set \(X : \operatorname{Set} \alpha\) rather than bundling \(X\) into a subtype, so relation extensions between different domains can be stated cleanly via \texttt{Extends\allowbreak{}On}. \texttt{Ordered\allowbreak{}Field\allowbreak{}Extension} bundles a type \texttt{F} with \texttt{Field}, \texttt{Linear\allowbreak{}Order}, \texttt{Is\allowbreak{}Strict\allowbreak{}Ordered\allowbreak{}Ring}, and a strictly order-preserving ring embedding \texttt{embed\ :\ ℝ\ →+*\ F}.

\textbf{Definition} (\texttt{const\allowbreak{}Gamble}). The constant gamble \(t \in \mathbb{R}^\Omega\) assigning the real value \(t\) to every state \(\omega \in \Omega\).

\textbf{Lemma} (\texttt{const\allowbreak{}Gamble\_\allowbreak{}eq}). Pointwise unfolding identity: the constant gamble \(t\) equals the constant function \(\omega \mapsto t\).

\textbf{Definition} (\texttt{indicator\allowbreak{}Gamble}). The indicator gamble \(\mathbf{1}_S : \Omega \to \mathbb{R}\) of an event \(S \subseteq \Omega\), taking value \(1\) on \(S\) and \(0\) outside \(S\).

\textbf{Definition} (\texttt{Is\allowbreak{}Reflexive\allowbreak{}On}). Reflexivity of a binary relation \(R\) restricted to a domain \(X\): \(x \, R \, x\) for every \(x \in X\).

\textbf{Definition} (\texttt{Is\allowbreak{}Complete\allowbreak{}On}). Completeness (totality) of \(R\) on \(X\): for all \(x, y \in X\), either \(x \, R \, y\) or \(y \, R \, x\).

\textbf{Definition} (\texttt{Is\allowbreak{}Transitive\allowbreak{}On}). Transitivity of \(R\) on \(X\): for all \(x, y, z \in X\), if \(x \, R \, y\) and \(y \, R \, z\) then \(x \, R \, z\).

\textbf{Definition} (\texttt{Is\allowbreak{}Antisymm\allowbreak{}On}). Antisymmetry of \(R\) on \(X\): for all \(x, y \in X\), if \(x \, R \, y\) and \(y \, R \, x\) then \(x = y\).

\textbf{Definition} (\texttt{Is\allowbreak{}Weak\allowbreak{}Order\allowbreak{}On}). A binary relation \(R\) on \(X\) is a weak order if it is complete and transitive on \(X\).

\textbf{Definition} (\texttt{Is\allowbreak{}Preorder\allowbreak{}On}). A binary relation \(R\) on \(X\) is a preorder if it is reflexive and transitive on \(X\).

\textbf{Definition} (\texttt{Is\allowbreak{}Total\allowbreak{}Order\allowbreak{}On}). A binary relation \(R\) on \(X\) is a total order if it is an antisymmetric weak order on \(X\).

\textbf{Definition} (\texttt{Is\allowbreak{}Partial\allowbreak{}Order\allowbreak{}On}). A binary relation \(R\) on \(X\) is a partial order if it is an antisymmetric preorder on \(X\).

\textbf{Definition} (\texttt{upper\allowbreak{}Section}). The upper section \(A_{Rx} = \{a \in A : a \, R \, x\}\) of \(x\) inside a subset \(A\).

\textbf{Definition} (\texttt{strict\allowbreak{}Rel}). The asymmetric (strict) part \(x \succ y\) of a relation \(R\), defined by \(x \, R \, y \land \neg(y \, R \, x)\).

\textbf{Definition} (\texttt{indiff\allowbreak{}Rel}). The symmetric (indifference) part \(x \approx y\) of a relation \(R\), defined by \(x \, R \, y \land y \, R \, x\).

\textbf{Definition} (\texttt{Supported\allowbreak{}On}). Predicate stating that \(R\) is supported on \(X\): whenever \(x \, R \, y\), both \(x \in X\) and \(y \in X\).

\textbf{Definition} (\texttt{Extends\allowbreak{}On}). Extension of relational systems: \((Y, R')\) extends \((X, R)\) if \(X \subseteq Y\), \(R \subseteq R'\) on \(X\), and the strict part of \(R\) is preserved in the strict part of \(R'\) on \(X\).

\textbf{Lemma} (\texttt{extends\allowbreak{}On\_\allowbreak{}refl}). Reflexivity of relation extension: every relational system \((X, R)\) extends itself.

\textbf{Lemma} (\texttt{extends\allowbreak{}On\_\allowbreak{}trans}). Transitivity of relation extension: if \((Y, R_2)\) extends \((X, R_1)\) and \((Z, R_3)\) extends \((Y, R_2)\), then \((Z, R_3)\) extends \((X, R_1)\).

\textbf{Structure} (\texttt{Ordered\allowbreak{}Field\allowbreak{}Extension}). A totally ordered field \(\mathbb{F}\) equipped with a strictly order-preserving ring homomorphism \(\mathbb{R} \hookrightarrow \mathbb{F}\).

\textbf{Definition} (\texttt{Is\allowbreak{}K\allowbreak{}Linear\allowbreak{}Space}). Predicate stating that a subset \(\mathcal{L} \subseteq \mathbb{R}^\Omega\) is closed under linear combinations \(r f + s g\) with scalars \(r, s\) in a subfield \(\mathbb{K} \subseteq \mathbb{R}\).

\textbf{Definition} (\texttt{Is\allowbreak{}Unital\allowbreak{}K\allowbreak{}Linear\allowbreak{}Space}). A \(\mathbb{K}\)-linear space \(\mathcal{L} \subseteq \mathbb{R}^\Omega\) that contains the constant gamble \(1\).

\textbf{Definition} (\texttt{Dominates}). Pointwise dominance \(f \ge g\): \(f(\omega) \ge g(\omega)\) for all \(\omega \in \Omega\).

\textbf{Definition} (\texttt{Simply\allowbreak{}Dominates}). Simple dominance \(f \blacktriangleright g\): \(f(\omega) > g(\omega)\) for all \(\omega \in \Omega\).

\textbf{Definition} (\texttt{Uniformly\allowbreak{}Simply\allowbreak{}Dominates}). Uniform simple dominance \(f \ggg g\): there exists \(\varepsilon > 0\) such that \(f(\omega) \ge g(\omega) + \varepsilon\) for all \(\omega \in \Omega\).

\textbf{Definition} (\texttt{Weakly\allowbreak{}Dominates}). Weak dominance \(f > g\): \(f(\omega) \ge g(\omega)\) for all \(\omega \in \Omega\) and \(f(\omega_0) > g(\omega_0)\) for at least one \(\omega_0 \in \Omega\).

\textbf{Lemma} (\texttt{dominates\_\allowbreak{}iff\_\allowbreak{}weakly\allowbreak{}Dominates\_\allowbreak{}or\_\allowbreak{}eq}). Characterization of pointwise dominance: \(f \ge g\) if and only if either \(f\) weakly dominates \(g\) or \(f = g\).

\textbf{Lemma} (\texttt{weakly\allowbreak{}Dominates\_\allowbreak{}irrefl}). Irreflexivity of weak dominance: no gamble weakly dominates itself.

\textbf{Lemma} (\texttt{dominates\_\allowbreak{}add}). Additivity of pointwise dominance: if \(f_1 \ge g_1\) and \(f_2 \ge g_2\), then \(f_1 + f_2 \ge g_1 + g_2\).

\textbf{Lemma} (\texttt{weakly\allowbreak{}Dominates\_\allowbreak{}add\_\allowbreak{}of\_\allowbreak{}dominates}). Compatibility of weak dominance with addition: adding a weakly dominating pair to a dominating pair yields a weakly dominating pair.

\textbf{Lemma} (\texttt{weakly\allowbreak{}Dominates\_\allowbreak{}smul}). Positive scalar invariance of weak dominance: if \(c > 0\) and \(f > g\), then \(c f > c g\).

\textbf{Lemma} (\texttt{dominates\_\allowbreak{}smul}). Nonnegative scalar invariance of dominance: if \(c \ge 0\) and \(f \ge g\), then \(c f \ge c g\).

\textbf{Lemma} (\texttt{exists\_\allowbreak{}max\_\allowbreak{}in\_\allowbreak{}chain}). Every finite nonempty family of elements drawn from a chain under a reflexive, transitive relation attains a maximum element.

\textbf{Lemma} (\texttt{fin\_\allowbreak{}add\allowbreak{}Cases\_\allowbreak{}add\allowbreak{}Nat\_\allowbreak{}self}). Evaluation identity for the right branch of a disjoint-union indexing map on \(\operatorname{Fin}(n + n)\).

\textbf{Lemma} (\texttt{list\_\allowbreak{}sum\_\allowbreak{}flat\allowbreak{}Map}). Distributivity of list summation over concatenation of mapped lists: \(\sum (l.\mathrm{flatMap}\, f) = \sum_{x \in l} \sum f(x)\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/pedersen-2014/blob/main/ComparativeExpectations/Basic.lean}{ComparativeExpectations/Basic.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib

@[expose] public section

open scoped BigOperators Classical

universe u

namespace ComparativeExpectations

/-!
#### Comparative Expectations (Arthur Paul Pedersen, Studia Logica 2014)

Complete Lean 4 formalization of all definitions, facts, propositions, lemmas,
theorems, corollaries, and Example 2.5 from Pedersen (2014), with no `sorry`s.
-/

/-! ## Section 1: Formal Preliminaries -/

section Preliminaries

variable {α : Type*} {Ω : Type u}

/-- Constant gamble `t` assigning `t` to every state `ω ∈ Ω` (p. 820). -/
def constGamble (t : ℝ) : Ω → ℝ := fun _ => t

lemma constGamble_eq (t : ℝ) : (constGamble t : Ω → ℝ) = fun _ => t := rfl

/-- Indicator function of an event `S ⊆ Ω` (p. 820). -/
noncomputable def indicatorGamble (S : Set Ω) : Ω → ℝ :=
  fun ω => if ω ∈ S then 1 else 0

/-- Reflexivity of a binary relation `R` on a set `X`. -/
def IsReflexiveOn (X : Set α) (R : α → α → Prop) : Prop :=
  ∀ x ∈ X, R x x

/-- Completeness of a binary relation `R` on a set `X`. -/
def IsCompleteOn (X : Set α) (R : α → α → Prop) : Prop :=
  ∀ x ∈ X, ∀ y ∈ X, R x y ∨ R y x

/-- Transitivity of a binary relation `R` on a set `X`. -/
def IsTransitiveOn (X : Set α) (R : α → α → Prop) : Prop :=
  ∀ x ∈ X, ∀ y ∈ X, ∀ z ∈ X, R x y → R y z → R x z

/-- Antisymmetry of a binary relation `R` on a set `X`. -/
def IsAntisymmOn (X : Set α) (R : α → α → Prop) : Prop :=
  ∀ x ∈ X, ∀ y ∈ X, R x y → R y x → x = y

/-- A binary relation on `X` is a weak order iff it is complete and transitive (p. 820). -/
def IsWeakOrderOn (X : Set α) (R : α → α → Prop) : Prop :=
  IsCompleteOn X R ∧ IsTransitiveOn X R

/-- A binary relation on `X` is a preorder iff it is reflexive and transitive (p. 820). -/
def IsPreorderOn (X : Set α) (R : α → α → Prop) : Prop :=
  IsReflexiveOn X R ∧ IsTransitiveOn X R

/-- A binary relation on `X` is a total order iff it is an antisymmetric weak order (p. 820). -/
def IsTotalOrderOn (X : Set α) (R : α → α → Prop) : Prop :=
  IsAntisymmOn X R ∧ IsWeakOrderOn X R

/-- A binary relation on `X` is a partial order iff it is an antisymmetric preorder (p. 820). -/
def IsPartialOrderOn (X : Set α) (R : α → α → Prop) : Prop :=
  IsAntisymmOn X R ∧ IsPreorderOn X R

/-- Upper section `A_{Rx} := {a ∈ A : a R x}` (p. 820). -/
def upperSection (A : Set α) (R : α → α → Prop) (x : α) : Set α :=
  { a ∈ A | R a x }

/-- Strict part `x ≻ y` of a preference relation `≿` (p. 820). -/
def strictRel (R : α → α → Prop) (x y : α) : Prop :=
  R x y ∧ ¬ R y x

/-- Symmetric (indifference) part `x ≈ y` of a preference relation `≿` (p. 820). -/
def indiffRel (R : α → α → Prop) (x y : α) : Prop :=
  R x y ∧ R y x

/-- `R` is supported on `X` (represents a binary relation `R ⊆ X × X`). -/
def SupportedOn (X : Set α) (R : α → α → Prop) : Prop :=
  ∀ x y, R x y → x ∈ X ∧ y ∈ X

/-- `(Y, R')` extends `(X, R)` iff `X ⊆ Y`, `R ⊆ R'`, and `≻ ⊆ ≻'` on `X` (p. 820). -/
def ExtendsOn (X : Set α) (R : α → α → Prop) (Y : Set α) (R' : α → α → Prop) : Prop :=
  X ⊆ Y ∧
  (∀ x ∈ X, ∀ y ∈ X, R x y → R' x y) ∧
  (∀ x ∈ X, ∀ y ∈ X, strictRel R x y → strictRel R' x y)

lemma extendsOn_refl (X : Set α) (R : α → α → Prop) : ExtendsOn X R X R :=
  ⟨subset_rfl, fun _ _ _ _ h => h, fun _ _ _ _ h => h⟩

lemma extendsOn_trans {X Y Z : Set α} {R₁ R₂ R₃ : α → α → Prop}
    (h12 : ExtendsOn X R₁ Y R₂) (h23 : ExtendsOn Y R₂ Z R₃) :
    ExtendsOn X R₁ Z R₃ :=
  ⟨h12.1.trans h23.1,
   fun x hx y hy h => h23.2.1 x (h12.1 hx) y (h12.1 hy) (h12.2.1 x hx y hy h),
   fun x hx y hy h => h23.2.2 x (h12.1 hx) y (h12.1 hy) (h12.2.2 x hx y hy h)⟩

/-- An ordered field extension of `ℝ` (pp. 820–821, 843). -/
structure OrderedFieldExtension where
  F : Type u
  [field : Field F]
  [linearOrder : LinearOrder F]
  [strictOrderedRing : IsStrictOrderedRing F]
  emb : ℝ →+* F
  emb_strictMono : StrictMono emb

attribute [instance] OrderedFieldExtension.field
attribute [instance] OrderedFieldExtension.linearOrder
attribute [instance] OrderedFieldExtension.strictOrderedRing

/-- A `K`-linear space `L` of `ℝ^Ω` for a subfield `K ⊆ ℝ` (p. 821). -/
def IsKLinearSpace (K : Subfield ℝ) (L : Set (Ω → ℝ)) : Prop :=
  ∀ f ∈ L, ∀ g ∈ L, ∀ r ∈ K, ∀ t ∈ K, (fun ω => r * f ω + t * g ω) ∈ L

/-- A `K`-linear space `L` of `ℝ^Ω` is unital if `1 ∈ L` (p. 821). -/
def IsUnitalKLinearSpace (K : Subfield ℝ) (L : Set (Ω → ℝ)) : Prop :=
  IsKLinearSpace K L ∧ constGamble (Ω := Ω) 1 ∈ L

/-- Pointwise dominance `f ≥ g` (p. 821). -/
def Dominates (f g : Ω → ℝ) : Prop :=
  ∀ ω, g ω ≤ f ω

/-- Simple dominance `f > g` (p. 821). -/
def SimplyDominates (f g : Ω → ℝ) : Prop :=
  ∀ ω, g ω < f ω

/-- Uniform simple dominance `f ⋙ g` (p. 821). -/
def UniformlySimplyDominates (f g : Ω → ℝ) : Prop :=
  ∃ ε : ℝ, 0 < ε ∧ SimplyDominates f (fun ω => g ω + ε)

/-- Weak dominance `f > g` (p. 821). -/
def WeaklyDominates (f g : Ω → ℝ) : Prop :=
  Dominates f g ∧ ∃ ω, g ω < f ω

lemma dominates_iff_weaklyDominates_or_eq {f g : Ω → ℝ} :
    Dominates f g ↔ WeaklyDominates f g ∨ f = g := by
  constructor
  · intro h
    by_cases heq : f = g
    · exact Or.inr heq
    · left
      refine ⟨h, ?_⟩
      by_contra hno
      push Not at hno
      apply heq
      funext ω
      exact le_antisymm (hno ω) (h ω)
  · rintro (⟨h, _⟩ | rfl)
    · exact h
    · intro ω; exact le_rfl

lemma weaklyDominates_irrefl (f : Ω → ℝ) : ¬ WeaklyDominates f f := by
  rintro ⟨_, ω, hlt⟩
  exact lt_irrefl _ hlt

lemma dominates_add {f₁ g₁ f₂ g₂ : Ω → ℝ}
    (h1 : Dominates f₁ g₁) (h2 : Dominates f₂ g₂) :
    Dominates (fun ω => f₁ ω + f₂ ω) (fun ω => g₁ ω + g₂ ω) :=
  fun ω => add_le_add (h1 ω) (h2 ω)

lemma weaklyDominates_add_of_dominates {f₁ g₁ f₂ g₂ : Ω → ℝ}
    (h1 : WeaklyDominates f₁ g₁) (h2 : Dominates f₂ g₂) :
    WeaklyDominates (fun ω => f₁ ω + f₂ ω) (fun ω => g₁ ω + g₂ ω) :=
  ⟨dominates_add h1.1 h2, let ⟨ω, hω⟩ := h1.2; ⟨ω, add_lt_add_of_lt_of_le hω (h2 ω)⟩⟩

lemma weaklyDominates_smul {f g : Ω → ℝ} {c : ℝ} (hc : 0 < c) (h : WeaklyDominates f g) :
    WeaklyDominates (fun ω => c * f ω) (fun ω => c * g ω) :=
  ⟨fun ω => mul_le_mul_of_nonneg_left (h.1 ω) hc.le,
   let ⟨ω, hω⟩ := h.2; ⟨ω, mul_lt_mul_of_pos_left hω hc⟩⟩

lemma dominates_smul {f g : Ω → ℝ} {c : ℝ} (hc : 0 ≤ c) (h : Dominates f g) :
    Dominates (fun ω => c * f ω) (fun ω => c * g ω) :=
  fun ω => mul_le_mul_of_nonneg_left (h ω) hc

/-- A finite nonempty family in a chain for a reflexive, transitive relation has a maximum. -/
lemma exists_max_in_chain {β : Type*} {r : β → β → Prop} {c : Set β}
    (hchain : IsChain r c) (hrefl : ∀ x ∈ c, r x x)
    (htrans : ∀ x y z, r x y → r y z → r x z) :
    ∀ {n : ℕ}, 0 < n → ∀ (x : Fin n → β), (∀ i, x i ∈ c) →
      ∃ k : Fin n, ∀ i : Fin n, r (x i) (x k)
  | 0, hn, _, _ => absurd hn (lt_irrefl 0)
  | 1, _, x, hx => ⟨0, fun i => by fin_cases i; exact hrefl (x 0) (hx 0)⟩
  | m + 2, _, x, hx => by
    obtain ⟨k₀, hk₀⟩ := exists_max_in_chain hchain hrefl htrans (Nat.succ_pos m)
      (fun i : Fin (m + 1) => x i.castSucc) (fun i => hx i.castSucc)
    by_cases heq : x k₀.castSucc = x (Fin.last (m + 1))
    · refine ⟨k₀.castSucc, fun i => ?_⟩
      refine Fin.lastCases ?_ (fun j => hk₀ j) i
      rw [← heq]
      exact hrefl _ (hx _)
    · rcases hchain (hx k₀.castSucc) (hx (Fin.last (m + 1))) heq with hle | hge
      · refine ⟨Fin.last (m + 1), fun i => ?_⟩
        refine Fin.lastCases (hrefl _ (hx _)) (fun j => htrans _ _ _ (hk₀ j) hle) i
      · refine ⟨k₀.castSucc, fun i => ?_⟩
        exact Fin.lastCases hge (fun j => hk₀ j) i

/-- Right summand of Fin.addCases on Fin (n + n), in the simp-normal form addNat. -/
@[simp] lemma fin_addCases_addNat_self {β : Type*} {n : ℕ} (f g : Fin n → β) (b : Fin n) :
    Fin.addCases (motive := fun _ => β) f g (b.addNat n) = g b := by
  rw [← Fin.natAdd_eq_addNat, Fin.addCases_right]

/-- Sum of a flatMap (replacement for the removed list_sum_flatMap). -/
lemma list_sum_flatMap {β γ : Type*} [AddMonoid γ] (l : List β) (f : β → List γ) :
    (l.flatMap f).sum = (l.map fun a => (f a).sum).sum := by
  induction l with
  | nil => simp
  | cons a l ih => simp [List.flatMap_cons, List.sum_append, ih]

end Preliminaries

end ComparativeExpectations
\end{lstlisting}

\subsection{Library root}\label{library-root}

Root import barrel re-exporting all six modules of the ComparativeExpectations library (Basic, DeFinetti, Previsions, Expectations, Fundamental, and Representation).

This file introduces no additional mathematical declarations (it is the root import barrel re-exporting all six library modules).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/pedersen-2014/blob/main/ComparativeExpectations.lean}{ComparativeExpectations.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ComparativeExpectations.Basic
public import ComparativeExpectations.DeFinetti
public import ComparativeExpectations.Previsions
public import ComparativeExpectations.Expectations
public import ComparativeExpectations.Fundamental
public import ComparativeExpectations.Representation

@[expose] public section
\end{lstlisting}

\clearpage
\section{Pedersen §2 De Finetti's Criterion of Coherence}\label{pedersen-2-de-finettis-criterion-of-coherence}

Paper §2 (pp.~821--828) reviews de Finetti's quantitative criterion of coherence for a price function on bounded gambles (Definition 2.1), states the bookmaking and extension results (Facts 2.2 and 2.3), introduces Shimony's strict coherence and regularity (Definition 2.4), and exhibits the integer lottery (Example 2.5) showing that de Finetti coherence does not imply strict coherence or weak dominance.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section2-8bcf49ffa3.png}
\caption{Declaration dependency graph for Pedersen §2 De Finetti's Criterion of Coherence}
\end{figure}

\subsection{De Finetti coherence, finite additivity, extension, and strict coherence}\label{de-finetti-coherence-finite-additivity-extension-and-strict-coherence}

\begin{sourcequote}{Pedersen (2014), Studia Logica 102 (AI paraphrase)}
\textbf{Pedersen (2014), Studia Logica 102, p.~823, Definition 2.1 (De Finetti coherence) (AI paraphrase)}

Let \(\mathcal{K}\) be a collection of bounded gambles on \(\Omega\). A price function \(P : \mathcal{K} \to \mathbb{R}\) is \emph{coherent} (in de Finetti's sense) if there do not exist \(n \ge 1\), real stakes \(c_1, \dots, c_n \in \mathbb{R}\), gambles \(f_1, \dots, f_n \in \mathcal{K}\), and \(\varepsilon > 0\) such that for every state \(\omega \in \Omega\), \(\sum_{i=1}^n c_i (f_i(\omega) - P(f_i)) \le -\varepsilon\) (equivalently, the net payoff is uniformly simply dominated by \(0\)). Otherwise \(P\) is \emph{incoherent}.

\textbf{Pedersen (2014), Studia Logica 102, pp.~824--825, Fact 2.2 and Fact 2.3 (de Finetti's bookmaking and extension theorems) (AI paraphrase)}

\textbf{Fact 2.2.} Every de Finetti coherent price function \(P\) on a collection \(\mathcal{K}\) of gambles is a finitely additive expectation on \(\mathcal{K}\), in the sense that it satisfies: (P1) if the constant gamble \(1\) lies in \(\mathcal{K}\), then \(P(1) = 1\); (P2) real linearity on \(\mathcal{K}\): for all \(f, g \in \mathcal{K}\) and all \(r, s \in \mathbb{R}\), if the combination \(rf + sg\) lies in \(\mathcal{K}\), then \(P(rf + sg) = rP(f) + sP(g)\); and (P3) strict price increase under uniform simple dominance: for all \(f, g \in \mathcal{K}\), if \(f\) uniformly simply dominates \(g\) (that is, \(f(\omega) \ge g(\omega) + \varepsilon\) for some \(\varepsilon > 0\) and every state \(\omega\)), then \(P(g) < P(f)\). The Lean statement (\texttt{fact\_\allowbreak{}2\_\allowbreak{}2}) places no boundedness hypothesis on \(\mathcal{K}\), so it covers unbounded gambles as well.

\textbf{Fact 2.3 (Fundamental Theorem of Prevision).} Let \(P\) be a coherent price function on a collection \(\mathcal{K}\) of bounded gambles. (i)(a) For any bounded gamble \(f\), \(P\) extends to a coherent price function \(\hat{P}\) on \(\mathcal{K} \cup \{f\}\). (i)(b) An extension \(\hat{P}\) to \(\mathcal{K} \cup \{f\}\) is coherent if and only if \(\hat{P}(f)\) lies in the closed interval \([\sup \mathcal{L}(P,f), \inf \mathcal{U}(P,f)]\), where \(\mathcal{L}(P,f)\) consists of numbers \(c_0 + \sum c_i P(g_i)\) for which \(c_0 + \sum c_i g_i \le f\) pointwise, and \(\mathcal{U}(P,f)\) consists of numbers \(d_0 + \sum d_j P(h_j)\) for which \(f \le d_0 + \sum d_j h_j\) pointwise. (ii) For any larger collection \(\mathcal{Y} \supseteq \mathcal{K}\) of bounded gambles, \(P\) extends to a coherent price function on \(\mathcal{Y}\).

\textbf{Pedersen (2014), Studia Logica 102, pp.~826--828, Definition 2.4 (Strict coherence) and Example 2.5 (Integer lottery) (AI paraphrase)}

\textbf{Definition 2.4 (Shimony).} A price function \(P\) on \(\mathcal{K}\) is \emph{strictly coherent} if there do not exist \(n \ge 1\), \(c_1, \dots, c_n \in \mathbb{R}\), and \(f_1, \dots, f_n \in \mathcal{K}\) such that \(0\) weakly dominates \(\sum_{i=1}^n c_i(f_i - P(f_i))\) (i.e., the net payoff is \(\le 0\) everywhere and strictly negative at some state). Strict coherence implies both weak dominance (P4: \(f > g \implies P(f) > P(g)\)) and regularity (\(\mathbf{1}_E \in \mathcal{K}\), \(E \neq \emptyset \implies P(\mathbf{1}_E) > 0\)).

\textbf{Example 2.5 (Integer lottery).} On \(\Omega = \mathbb{N}\), there exists a de Finetti coherent price function \(P\) defined on all bounded gambles on \(\mathbb{N}\) that assigns \(P(\mathbf{1}_{\{n\}}) = 0\) to every singleton event \(\{n\}\) and \(P(1) = 1\). Hence \(P\) fails regularity, fails weak dominance (P4), and is strictly incoherent.
\end{sourcequote}

\emph{AI-generated mathematical-English summary of \texttt{Comparative\allowbreak{}Expectations/\allowbreak{}De\allowbreak{}Finetti.\allowbreak{}lean} (generated by Grok Bot; every declaration below is backed by machine-checked Lean 4 code).}

\textbf{Alignment notes.} \texttt{fact\_\allowbreak{}2\_\allowbreak{}2} omits the paper's boundedness hypothesis on \(\mathcal{K}\) and is therefore slightly more general. In Fact 2.3, \texttt{lower\allowbreak{}Prevision\allowbreak{}Set} and \texttt{upper\allowbreak{}Prevision\allowbreak{}Set} permit \(n = 0\) terms (differing from \(n > 0\) only when \(\mathcal{K} = \emptyset\)), and \texttt{{[}Nonempty\ Ω{]}} is made explicit. Fact 2.3 (i)(a) and (i)(b) in the paper assume that every gamble in the original collection \(\mathcal{K}\) is bounded, whereas \texttt{fact\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}i\_\allowbreak{}a} and \texttt{fact\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}i\_\allowbreak{}b} place no boundedness hypothesis on \(\mathcal{K}\) and require only the added gamble \(f\) to be bounded, a generalization of the paper's statements; \texttt{fact\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}ii} still requires \(\mathcal{Y}\) to be a collection of bounded gambles. Facts 2.2 and 2.3, cited without proof from de Finetti in the paper, are proved from first principles here. In Example 2.5, the coherent price function on all bounded gambles on \(\mathbb{N}\) is constructed using a nonprincipal ultrafilter on \(\mathbb{N}\).

\textbf{Definition} (\texttt{Is\allowbreak{}Bounded\allowbreak{}Gamble}). A gamble \(f : \Omega \to \mathbb{R}\) is bounded if there exists \(n \in \mathbb{N}\) such that \(|f(\omega)| \le n\) for every \(\omega \in \Omega\).

\textbf{Definition} (\texttt{Is\allowbreak{}Bounded\allowbreak{}Collection}). A collection \(\mathcal{K}\) of gambles is bounded if every gamble \(f \in \mathcal{K}\) is bounded.

\textbf{Lemma} (\texttt{is\allowbreak{}Bounded\allowbreak{}Gamble\_\allowbreak{}const}). Every constant gamble \(c\) is bounded.

\textbf{Lemma} (\texttt{is\allowbreak{}Bounded\allowbreak{}Gamble\_\allowbreak{}indicator}). Every indicator gamble \(\mathbf{1}_E\) is bounded.

\textbf{Definition} (\texttt{Is\allowbreak{}De\allowbreak{}Finetti\allowbreak{}Coherent}). Definition 2.1: a price function \(P\) on \(\mathcal{K}\) is de Finetti coherent if no finite real-weighted net payoff \(\sum_{i=1}^n c_i (f_i - P(f_i))\) is uniformly simply dominated by \(0\).

\textbf{Definition} (\texttt{Is\allowbreak{}De\allowbreak{}Finetti\allowbreak{}Incoherent}). Negation of de Finetti coherence: \(P\) is incoherent on \(\mathcal{K}\) if it fails Definition 2.1.

\textbf{Structure} (\texttt{Is\allowbreak{}Finitely\allowbreak{}Additive\allowbreak{}Expectation}). Axioms (P1)--(P3) of a finitely additive expectation on \(\mathcal{K}\): (P1) \(P(1) = 1\) when the constant gamble \(1\) lies in \(\mathcal{K}\); (P2) real linearity, \(P(rf + sg) = rP(f) + sP(g)\) whenever \(f, g \in \mathcal{K}\), \(r, s \in \mathbb{R}\), and the combination \(rf + sg\) lies in \(\mathcal{K}\); and (P3) \(P(g) < P(f)\) whenever \(f, g \in \mathcal{K}\) and \(f\) uniformly simply dominates \(g\).

\textbf{Theorem} (\texttt{fact\_\allowbreak{}2\_\allowbreak{}2}). Fact 2.2 (de Finetti's bookmaking theorem): every de Finetti coherent price function \(P\) on \(\mathcal{K}\) is a finitely additive expectation on \(\mathcal{K}\), satisfying (P1) \(P(1) = 1\) if \(1 \in \mathcal{K}\), (P2) real linearity \(P(rf + sg) = rP(f) + sP(g)\) for combinations \(rf + sg\) in \(\mathcal{K}\), and (P3) \(P(g) < P(f)\) under uniform simple dominance of \(g\) by \(f\) (proved without assuming boundedness of \(\mathcal{K}\)).

\textbf{Definition} (\texttt{lower\allowbreak{}Prevision\allowbreak{}Set}). The lower prevision set \(\mathcal{L}(P, f)\) of all values \(c_0 + \sum_{i=1}^n c_i P(g_i)\) for which \(c_0 + \sum_{i=1}^n c_i g_i \le f\) pointwise (allowing \(n \ge 0\)).

\textbf{Definition} (\texttt{upper\allowbreak{}Prevision\allowbreak{}Set}). The upper prevision set \(\mathcal{U}(P, f)\) of all values \(d_0 + \sum_{j=1}^m d_j P(h_j)\) for which \(f \le d_0 + \sum_{j=1}^m d_j h_j\) pointwise (allowing \(m \ge 0\)).

\textbf{Lemma} (\texttt{lower\allowbreak{}Prevision\allowbreak{}Set\_\allowbreak{}nonempty}). For any bounded gamble \(f\), the lower prevision set \(\mathcal{L}(P, f)\) is nonempty.

\textbf{Lemma} (\texttt{upper\allowbreak{}Prevision\allowbreak{}Set\_\allowbreak{}nonempty}). For any bounded gamble \(f\), the upper prevision set \(\mathcal{U}(P, f)\) is nonempty.

\textbf{Lemma} (\texttt{lower\allowbreak{}Prevision\_\allowbreak{}le\_\allowbreak{}upper\allowbreak{}Prevision}). When \(\Omega\) is nonempty and \(P\) is coherent on \(\mathcal{K}\), every element of \(\mathcal{L}(P, f)\) is bounded above by every element of \(\mathcal{U}(P, f)\).

\textbf{Lemma} (\texttt{lower\allowbreak{}Prevision\allowbreak{}Set\_\allowbreak{}bdd\allowbreak{}Above}). When \(\Omega\) is nonempty, \(P\) is coherent, and \(f\) is bounded, \(\mathcal{L}(P, f)\) is bounded above.

\textbf{Lemma} (\texttt{upper\allowbreak{}Prevision\allowbreak{}Set\_\allowbreak{}bdd\allowbreak{}Below}). When \(\Omega\) is nonempty, \(P\) is coherent, and \(f\) is bounded, \(\mathcal{U}(P, f)\) is bounded below.

\textbf{Lemma} (\texttt{s\allowbreak{}Sup\_\allowbreak{}lower\_\allowbreak{}le\_\allowbreak{}s\allowbreak{}Inf\_\allowbreak{}upper}). The lower prevision \(\sup \mathcal{L}(P, f)\) is less than or equal to the upper prevision \(\inf \mathcal{U}(P, f)\) for every bounded gamble \(f\).

\textbf{Theorem} (\texttt{fact\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}i\_\allowbreak{}b}). Fact 2.3 (i)(b) (Fundamental Theorem of Prevision, characterization of coherent extensions): an extension \(\hat{P}\) of a coherent price function \(P\) to \(\mathcal{K} \cup \{f\}\) is coherent if and only if \(\sup \mathcal{L}(P, f) \le \hat{P}(f) \le \inf \mathcal{U}(P, f)\).

\textbf{Theorem} (\texttt{fact\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}i\_\allowbreak{}a}). Fact 2.3 (i)(a): every coherent price function \(P\) on \(\mathcal{K}\) extends coherently to \(\mathcal{K} \cup \{f\}\) for any bounded gamble \(f\).

\textbf{Theorem} (\texttt{fact\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}ii}). Fact 2.3 (ii): by Zorn's Lemma and Fact 2.3 (i)(a), every coherent price function \(P\) on \(\mathcal{K}\) extends to a coherent price function on any larger collection \(\mathcal{Y} \supseteq \mathcal{K}\) of bounded gambles.

\textbf{Definition} (\texttt{Satisfies\allowbreak{}Weak\allowbreak{}Dominance}). Numerical principle of weak dominance (P4): for \(f, g \in \mathcal{K}\), if \(f\) weakly dominates \(g\) then \(P(f) > P(g)\).

\textbf{Definition} (\texttt{Is\allowbreak{}Strictly\allowbreak{}Coherent}). Definition 2.4 (Shimony): \(P\) is strictly coherent on \(\mathcal{K}\) if no finite real-weighted net payoff \(\sum_{i=1}^n c_i (f_i - P(f_i))\) is weakly dominated by \(0\).

\textbf{Definition} (\texttt{Is\allowbreak{}Strictly\allowbreak{}Incoherent}). Negation of strict coherence on \(\mathcal{K}\).

\textbf{Definition} (\texttt{Is\allowbreak{}Regular}). Regularity of \(P\) on \(\mathcal{K}\): every nonempty event \(E\) whose indicator \(\mathbf{1}_E\) lies in \(\mathcal{K}\) receives strictly positive price \(P(\mathbf{1}_E) > 0\).

\textbf{Lemma} (\texttt{strictly\allowbreak{}Coherent\_\allowbreak{}implies\_\allowbreak{}weak\allowbreak{}Dominance}). Every strictly coherent price function satisfies the numerical principle of weak dominance (P4).

\textbf{Lemma} (\texttt{strictly\allowbreak{}Coherent\_\allowbreak{}implies\_\allowbreak{}regular}). Every strictly coherent price function is regular.

\textbf{Definition} (\texttt{Satisfies\allowbreak{}Simple\allowbreak{}Dominance}). Numerical principle of simple dominance (P5): for \(f, g \in \mathcal{K}\), if \(f \blacktriangleright g\) then \(P(f) > P(g)\).

\textbf{Theorem} (\texttt{example\_\allowbreak{}2\_\allowbreak{}5}). Example 2.5 (Integer lottery): on the collection of all bounded gambles on \(\mathbb{N}\), a nonprincipal ultrafilter yields a de Finetti coherent price function \(P\) with \(P(1) = 1\) and \(P(\mathbf{1}_{\{n\}}) = 0\) for every \(n \in \mathbb{N}\), which is therefore neither regular, nor weakly dominant (P4), nor strictly coherent.

\textbf{\href{https://github.com/catskillsresearch/pedersen-2014/blob/main/ComparativeExpectations/DeFinetti.lean}{ComparativeExpectations/DeFinetti.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import ComparativeExpectations.Basic

@[expose] public section

open scoped BigOperators Classical

universe u

namespace ComparativeExpectations

/-! ## Section 2: De Finetti's Criterion of Coherence -/

section DeFinetti

variable {Ω : Type u}

/-- A gamble `f : Ω → ℝ` is bounded if `∃ n : ℕ, ∀ ω, |f ω| ≤ n` (footnote 4, p. 822). -/
def IsBoundedGamble (f : Ω → ℝ) : Prop :=
  ∃ n : ℕ, ∀ ω, |f ω| ≤ (n : ℝ)

/-- Every gamble in `K` is bounded. -/
def IsBoundedCollection (K : Set (Ω → ℝ)) : Prop :=
  ∀ f ∈ K, IsBoundedGamble f

lemma isBoundedGamble_const (c : ℝ) : IsBoundedGamble (constGamble (Ω := Ω) c) := by
  obtain ⟨n, hn⟩ := exists_nat_ge |c|
  exact ⟨n, fun _ => hn⟩

lemma isBoundedGamble_indicator (E : Set Ω) : IsBoundedGamble (indicatorGamble E) := by
  refine ⟨1, fun ω => ?_⟩
  simp only [indicatorGamble]
  split_ifs <;> norm_num

/-- **Definition 2.1** (p. 823): De Finetti's criterion of coherence for a price function `P` on `K`. -/
def IsDeFinettiCoherent (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ) : Prop :=
  ¬ ∃ (n : ℕ) (_ : 0 < n) (f : Fin n → Ω → ℝ) (_ : ∀ i, f i ∈ K) (c : Fin n → ℝ),
    UniformlySimplyDominates (constGamble 0) (fun ω => ∑ i : Fin n, c i * (f i ω - P (f i)))

/-- **Definition 2.1** (p. 823): Incoherent price function. -/
def IsDeFinettiIncoherent (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ) : Prop :=
  ¬ IsDeFinettiCoherent K P

/-- Properties (P1), (P2), (P3) of a finitely additive expectation on `K` (p. 823). -/
structure IsFinitelyAdditiveExpectation (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ) : Prop where
  p1 : constGamble 1 ∈ K → P (constGamble 1) = 1
  p2 : ∀ f ∈ K, ∀ g ∈ K, ∀ r s : ℝ,
    (fun ω => r * f ω + s * g ω) ∈ K →
    P (fun ω => r * f ω + s * g ω) = r * P f + s * P g
  p3 : ∀ f ∈ K, ∀ g ∈ K, UniformlySimplyDominates f g → P g < P f

/-- **Fact 2.2** (de Finetti [14, 16, 17], p. 824): Any coherent price function is a
finitely additive expectation. -/
theorem fact_2_2 (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ)
    (hcoh : IsDeFinettiCoherent K P) :
    IsFinitelyAdditiveExpectation K P := by
  constructor
  · -- (P1): P(1) = 1
    intro h1
    by_contra hne
    rcases lt_or_gt_of_ne hne with hlt | hgt
    · apply hcoh
      refine ⟨1, Nat.zero_lt_one, ![constGamble 1], fun i => by fin_cases i; exact h1, ![-1],
        (1 - P (constGamble 1)) / 2, by linarith, fun ω => ?_⟩
      simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble]
      linarith
    · apply hcoh
      refine ⟨1, Nat.zero_lt_one, ![constGamble 1], fun i => by fin_cases i; exact h1, ![1],
        (P (constGamble 1) - 1) / 2, by linarith, fun ω => ?_⟩
      simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble]
      linarith
  · -- (P2): P(r f + s g) = r P(f) + s P(g)
    intro f hf g hg r s hcomb
    by_contra hne
    set h : Ω → ℝ := fun ω => r * f ω + s * g ω
    set Δ : ℝ := P h - (r * P f + s * P g)
    have hΔ : Δ ≠ 0 := sub_ne_zero.mpr hne
    rcases lt_or_gt_of_ne hΔ with hlt | hgt
    · apply hcoh
      refine ⟨3, by decide, ![h, f, g], fun i => by fin_cases i <;> assumption, ![-1, r, s],
        -Δ / 2, by linarith, fun ω => ?_⟩
      simp only [Fin.sum_univ_three, Matrix.cons_val_zero, Matrix.cons_val_one,
        Matrix.head_cons, Matrix.cons_val_two, Matrix.tail_cons, constGamble, h, Δ]
      linarith
    · apply hcoh
      refine ⟨3, by decide, ![h, f, g], fun i => by fin_cases i <;> assumption, ![1, -r, -s],
        Δ / 2, by linarith, fun ω => ?_⟩
      simp only [Fin.sum_univ_three, Matrix.cons_val_zero, Matrix.cons_val_one,
        Matrix.head_cons, Matrix.cons_val_two, Matrix.tail_cons, constGamble, h, Δ]
      linarith
  · -- (P3): f ⋙ g → P(g) < P(f)
    intro f hf g hg ⟨ε, hε, hdom⟩
    by_contra hle
    push Not at hle
    apply hcoh
    refine ⟨2, by decide, ![f, g], fun i => by fin_cases i <;> assumption, ![-1, 1],
      ε / 2, by linarith, fun ω => ?_⟩
    have hω := hdom ω
    simp only [Fin.sum_univ_two, Matrix.cons_val_zero, Matrix.cons_val_one,
      Matrix.head_cons, constGamble]
    linarith

/-- Lower prevision set `ℒ(P, f)` (p. 824). -/
def lowerPrevisionSet (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ) (f : Ω → ℝ) : Set ℝ :=
  { r : ℝ | ∃ (n : ℕ) (c₀ : ℝ) (c : Fin n → ℝ) (g : Fin n → Ω → ℝ),
    (∀ i, g i ∈ K) ∧
    Dominates f (fun ω => c₀ + ∑ i : Fin n, c i * g i ω) ∧
    r = c₀ + ∑ i : Fin n, c i * P (g i) }

/-- Upper prevision set `𝒰(P, f)` (p. 824). -/
def upperPrevisionSet (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ) (f : Ω → ℝ) : Set ℝ :=
  { r : ℝ | ∃ (n : ℕ) (c₀ : ℝ) (c : Fin n → ℝ) (g : Fin n → Ω → ℝ),
    (∀ i, g i ∈ K) ∧
    Dominates (fun ω => c₀ + ∑ i : Fin n, c i * g i ω) f ∧
    r = c₀ + ∑ i : Fin n, c i * P (g i) }

lemma lowerPrevisionSet_nonempty (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ) {f : Ω → ℝ}
    (hf : IsBoundedGamble f) : (lowerPrevisionSet K P f).Nonempty := by
  obtain ⟨M, hM⟩ := hf
  refine ⟨-(M : ℝ), 0, -(M : ℝ), Fin.elim0, Fin.elim0, fun i => i.elim0, fun ω => ?_, ?_⟩
  · simp only [Finset.univ_eq_empty, Finset.sum_empty, add_zero]
    have := (abs_le.mp (hM ω)).1
    exact this
  · simp

lemma upperPrevisionSet_nonempty (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ) {f : Ω → ℝ}
    (hf : IsBoundedGamble f) : (upperPrevisionSet K P f).Nonempty := by
  obtain ⟨M, hM⟩ := hf
  refine ⟨(M : ℝ), 0, (M : ℝ), Fin.elim0, Fin.elim0, fun i => i.elim0, fun ω => ?_, ?_⟩
  · simp only [Finset.univ_eq_empty, Finset.sum_empty, add_zero]
    have := (abs_le.mp (hM ω)).2
    exact this
  · simp

lemma lowerPrevision_le_upperPrevision [Nonempty Ω] {K : Set (Ω → ℝ)} {P : (Ω → ℝ) → ℝ}
    (hcoh : IsDeFinettiCoherent K P) (f : Ω → ℝ)
    {r s : ℝ} (hr : r ∈ lowerPrevisionSet K P f) (hs : s ∈ upperPrevisionSet K P f) :
    r ≤ s := by
  obtain ⟨m, c₀, c, g, hgK, hlow, rfl⟩ := hr
  obtain ⟨n, d₀, d, h, hhK, hupp, rfl⟩ := hs
  by_contra hgt
  push Not at hgt
  by_cases hmn : m + n = 0
  · have hm : m = 0 := by omega
    have hn : n = 0 := by omega
    subst hm; subst hn
    obtain ⟨ω₀⟩ := ‹Nonempty Ω›
    have h1 := hlow ω₀
    have h2 := hupp ω₀
    simp only [Finset.univ_eq_empty, Finset.sum_empty, add_zero] at h1 h2 hgt
    linarith
  · have hpos : 0 < m + n := Nat.pos_of_ne_zero hmn
    apply hcoh
    refine ⟨m + n, hpos, Fin.addCases g h, fun i => ?_, Fin.addCases c (fun j => -d j),
      ((c₀ + ∑ i, c i * P (g i)) - (d₀ + ∑ j, d j * P (h j))) / 2, by linarith, fun ω => ?_⟩
    · refine Fin.addCases (fun i => ?_) (fun j => ?_) i
      · simpa using hgK i
      · simpa using hhK j
    · have h1 := hlow ω
      have h2 := hupp ω
      beta_reduce
      rw [Fin.sum_univ_add]
      have hL : (∑ i : Fin m, Fin.addCases c (fun j => -d j) (Fin.castAdd n i) *
          (Fin.addCases g h (Fin.castAdd n i) ω - P (Fin.addCases g h (Fin.castAdd n i)))) =
          ∑ i : Fin m, c i * (g i ω - P (g i)) := by
        refine Finset.sum_congr rfl fun i _ => ?_
        simp
      have hR : (∑ j : Fin n, Fin.addCases c (fun j => -d j) (Fin.natAdd m j) *
          (Fin.addCases g h (Fin.natAdd m j) ω - P (Fin.addCases g h (Fin.natAdd m j)))) =
          ∑ j : Fin n, (-d j) * (h j ω - P (h j)) := by
        refine Finset.sum_congr rfl fun j _ => ?_
        simp
      rw [hL, hR]
      have hsum1 : ∑ i : Fin m, c i * (g i ω - P (g i)) =
          (∑ i : Fin m, c i * g i ω) - ∑ i : Fin m, c i * P (g i) := by
        simp [mul_sub, Finset.sum_sub_distrib]
      have hsum2 : ∑ j : Fin n, (-d j) * (h j ω - P (h j)) =
          (∑ j : Fin n, d j * P (h j)) - ∑ j : Fin n, d j * h j ω := by
        have : ∀ j : Fin n, (-d j) * (h j ω - P (h j)) = d j * P (h j) - d j * h j ω := by
          intro j; ring
        simp [this, Finset.sum_sub_distrib]
      rw [hsum1, hsum2]
      simp only [constGamble]
      linarith

lemma lowerPrevisionSet_bddAbove [Nonempty Ω] {K : Set (Ω → ℝ)} {P : (Ω → ℝ) → ℝ}
    (hcoh : IsDeFinettiCoherent K P) {f : Ω → ℝ} (hf : IsBoundedGamble f) :
    BddAbove (lowerPrevisionSet K P f) := by
  obtain ⟨s, hs⟩ := upperPrevisionSet_nonempty K P hf
  exact ⟨s, fun _ hr => lowerPrevision_le_upperPrevision hcoh f hr hs⟩

lemma upperPrevisionSet_bddBelow [Nonempty Ω] {K : Set (Ω → ℝ)} {P : (Ω → ℝ) → ℝ}
    (hcoh : IsDeFinettiCoherent K P) {f : Ω → ℝ} (hf : IsBoundedGamble f) :
    BddBelow (upperPrevisionSet K P f) := by
  obtain ⟨r, hr⟩ := lowerPrevisionSet_nonempty K P hf
  exact ⟨r, fun _ hs => lowerPrevision_le_upperPrevision hcoh f hr hs⟩

lemma sSup_lower_le_sInf_upper [Nonempty Ω] {K : Set (Ω → ℝ)} {P : (Ω → ℝ) → ℝ}
    (hcoh : IsDeFinettiCoherent K P) {f : Ω → ℝ} (hf : IsBoundedGamble f) :
    sSup (lowerPrevisionSet K P f) ≤ sInf (upperPrevisionSet K P f) :=
  csSup_le (lowerPrevisionSet_nonempty K P hf) fun _ hr =>
    le_csInf (upperPrevisionSet_nonempty K P hf) fun _ hs =>
      lowerPrevision_le_upperPrevision hcoh f hr hs

/-- **Fact 2.3 (i)(b)** (Fundamental Theorem of Prevision, de Finetti [14, 16, 17], pp. 824–825):
An extension `` of a coherent price function `P` to `K ∪ {f}` is coherent iff
`(f) ∈ [sup ℒ(P, f), inf 𝒰(P, f)]`. -/
theorem fact_2_3_i_b [Nonempty Ω] {K : Set (Ω → ℝ)} {P Phat : (Ω → ℝ) → ℝ}
    (hcoh : IsDeFinettiCoherent K P) {f : Ω → ℝ} (hf : IsBoundedGamble f)
    (hext : ∀ g ∈ K, Phat g = P g) :
    IsDeFinettiCoherent (K ∪ {f}) Phat ↔
      Phat f ∈ Set.Icc (sSup (lowerPrevisionSet K P f)) (sInf (upperPrevisionSet K P f)) := by
  constructor
  · intro hcoh'
    refine ⟨csSup_le (lowerPrevisionSet_nonempty K P hf) ?_,
            le_csInf (upperPrevisionSet_nonempty K P hf) ?_⟩
    · rintro r ⟨n, c₀, c, g, hgK, hlow, rfl⟩
      by_contra hlt
      push Not at hlt
      apply hcoh'
      refine ⟨n + 1, Nat.succ_pos n,
        Fin.snoc g f,
        fun i => by refine Fin.lastCases ?_ (fun j => ?_) i <;> simp [hgK],
        Fin.snoc c (-1),
        ((c₀ + ∑ i, c i * P (g i)) - Phat f) / 2, by linarith, fun ω => ?_⟩
      beta_reduce
      rw [Fin.sum_univ_castSucc]
      simp only [Fin.snoc_castSucc, Fin.snoc_last, constGamble]
      have heq : ∑ i : Fin n, c i * (g i ω - Phat (g i)) =
          (∑ i : Fin n, c i * g i ω) - ∑ i : Fin n, c i * P (g i) := by
        have : ∀ i : Fin n, c i * (g i ω - Phat (g i)) = c i * g i ω - c i * P (g i) := by
          intro i; rw [hext (g i) (hgK i)]; ring
        simp [this, Finset.sum_sub_distrib]
      rw [heq]
      have hω := hlow ω
      linarith
    · rintro s ⟨n, d₀, d, h, hhK, hupp, rfl⟩
      by_contra hlt
      push Not at hlt
      apply hcoh'
      refine ⟨n + 1, Nat.succ_pos n,
        Fin.snoc h f,
        fun i => by refine Fin.lastCases ?_ (fun j => ?_) i <;> simp [hhK],
        Fin.snoc (fun j => -d j) 1,
        (Phat f - (d₀ + ∑ j, d j * P (h j))) / 2, by linarith, fun ω => ?_⟩
      beta_reduce
      rw [Fin.sum_univ_castSucc]
      simp only [Fin.snoc_castSucc, Fin.snoc_last, constGamble]
      have heq : ∑ j : Fin n, (-d j) * (h j ω - Phat (h j)) =
          (∑ j : Fin n, d j * P (h j)) - ∑ j : Fin n, d j * h j ω := by
        have : ∀ j : Fin n, (-d j) * (h j ω - Phat (h j)) = d j * P (h j) - d j * h j ω := by
          intro j; rw [hext (h j) (hhK j)]; ring
        simp [this, Finset.sum_sub_distrib]
      rw [heq]
      have hω := hupp ω
      linarith
  · rintro ⟨hlowB, huppB⟩
    rintro ⟨k, hk, g, hgmem, c, ε, hε, hdom⟩
    let I : Finset (Fin k) := Finset.univ.filter (fun i => g i = f)
    let J : Finset (Fin k) := Finset.univ.filter (fun i => g i ≠ f)
    have hsplit : ∀ ω, ∑ i : Fin k, c i * (g i ω - Phat (g i)) =
        (∑ i ∈ I, c i) * (f ω - Phat f) + ∑ j ∈ J, c j * (g j ω - P (g j)) := by
      intro ω
      have hpart := (Finset.sum_filter_add_sum_filter_not Finset.univ (fun i : Fin k => g i = f)
        (fun i => c i * (g i ω - Phat (g i)))).symm
      rw [hpart]
      congr 1
      · rw [Finset.sum_mul]
        refine Finset.sum_congr rfl fun i hi => ?_
        have hgi : g i = f := (Finset.mem_filter.mp hi).2
        rw [hgi]
      · refine Finset.sum_congr rfl fun j hj => ?_
        have hgj : g j ≠ f := (Finset.mem_filter.mp hj).2
        have hgjK : g j ∈ K := (hgmem j).resolve_right (by simpa [Set.mem_singleton_iff] using hgj)
        rw [hext (g j) hgjK]
    set a : ℝ := ∑ i ∈ I, c i
    have hJmem : ∀ j ∈ J, g j ∈ K := fun j hj =>
      (hgmem j).resolve_right (by simpa [Set.mem_singleton_iff] using (Finset.mem_filter.mp hj).2)
    let e : Fin J.card ≃ { j : Fin k // j ∈ J } := J.equivFin.symm
    have hJsum : ∀ (F : Fin k → ℝ), ∑ j ∈ J, F j = ∑ i : Fin J.card, F (e i).1 := by
      intro F
      rw [← Finset.sum_coe_sort J F]
      exact (Equiv.sum_comp e (fun x : { j : Fin k // j ∈ J } => F x.1)).symm
    rcases lt_trichotomy a 0 with ha_neg | ha_zero | ha_pos
    · -- a < 0: derive contradiction with sSup ℒ(P, f) ≤ Phat f
      set c₀ : ℝ := Phat f + ε / (-a) + ∑ i : Fin J.card, (c (e i).1 / a) * P (g (e i).1)
      have hr : Phat f + ε / (-a) ∈ lowerPrevisionSet K P f := by
        refine ⟨J.card, c₀, fun i => -(c (e i).1 / a), fun i => g (e i).1,
          fun i => hJmem (e i).1 (e i).2, fun ω => ?_, ?_⟩
        · have hω := hdom ω
          beta_reduce at hω
          rw [hsplit ω, hJsum (fun j => c j * (g j ω - P (g j)))] at hω
          simp only [constGamble] at hω
          have hna : 0 < -a := neg_pos.mpr ha_neg
          have hdiv : (a * (f ω - Phat f) +
              ∑ i : Fin J.card, c (e i).1 * (g (e i).1 ω - P (g (e i).1)) + ε) / (-a) < 0 :=
            div_neg_of_neg_of_pos hω hna
          have hrew : (a * (f ω - Phat f) +
              ∑ i : Fin J.card, c (e i).1 * (g (e i).1 ω - P (g (e i).1)) + ε) / (-a) =
              (Phat f - f ω) + ε / (-a) -
                ∑ i : Fin J.card, (c (e i).1 / a) * (g (e i).1 ω - P (g (e i).1)) := by
            have ha0 : a ≠ 0 := ne_of_lt ha_neg
            rw [add_div, add_div, Finset.sum_div]
            have h1 : a * (f ω - Phat f) / (-a) = Phat f - f ω := by field_simp; ring
            have h2 : ∑ i : Fin J.card, c (e i).1 * (g (e i).1 ω - P (g (e i).1)) / (-a) =
                - ∑ i : Fin J.card, (c (e i).1 / a) * (g (e i).1 ω - P (g (e i).1)) := by
              rw [eq_neg_iff_add_eq_zero, ← Finset.sum_add_distrib]
              refine Finset.sum_eq_zero fun i _ => ?_
              field_simp; ring
            rw [h1, h2]; ring
          rw [hrew] at hdiv
          have hsub : ∑ i : Fin J.card, (c (e i).1 / a) * (g (e i).1 ω - P (g (e i).1)) =
              (∑ i : Fin J.card, (c (e i).1 / a) * g (e i).1 ω) -
              ∑ i : Fin J.card, (c (e i).1 / a) * P (g (e i).1) := by
            simp [mul_sub, Finset.sum_sub_distrib]
          rw [hsub] at hdiv
          beta_reduce
          simp only [neg_mul, Finset.sum_neg_distrib]
          dsimp only [c₀]
          linarith
        · dsimp only [c₀]; simp only [neg_mul, Finset.sum_neg_distrib]; ring
      have hle := le_csSup (lowerPrevisionSet_bddAbove hcoh hf) hr
      have hpos : 0 < ε / (-a) := div_pos hε (neg_pos.mpr ha_neg)
      linarith
    · -- a = 0: derive contradiction with coherence of P on K
      by_cases hJne : J.Nonempty
      · have hJpos : 0 < J.card := Finset.card_pos.mpr hJne
        apply hcoh
        refine ⟨J.card, hJpos, fun i => g (e i).1, fun i => hJmem (e i).1 (e i).2,
          fun i => c (e i).1, ε, hε, fun ω => ?_⟩
        have hω := hdom ω
        beta_reduce at hω ⊢
        rw [hsplit ω, ha_zero, zero_mul, zero_add,
          hJsum (fun j => c j * (g j ω - P (g j)))] at hω
        exact hω
      · rw [Finset.not_nonempty_iff_eq_empty] at hJne
        obtain ⟨ω₀⟩ := ‹Nonempty Ω›
        have hω := hdom ω₀
        beta_reduce at hω
        rw [hsplit ω₀, ha_zero, zero_mul, zero_add, hJne, Finset.sum_empty] at hω
        simp only [constGamble] at hω
        linarith
    · -- a > 0: derive contradiction with Phat f ≤ sInf 𝒰(P, f)
      set d₀ : ℝ := Phat f - ε / a + ∑ i : Fin J.card, (c (e i).1 / a) * P (g (e i).1)
      have hs : Phat f - ε / a ∈ upperPrevisionSet K P f := by
        refine ⟨J.card, d₀, fun i => -(c (e i).1 / a), fun i => g (e i).1,
          fun i => hJmem (e i).1 (e i).2, fun ω => ?_, ?_⟩
        · have hω := hdom ω
          beta_reduce at hω
          rw [hsplit ω, hJsum (fun j => c j * (g j ω - P (g j)))] at hω
          simp only [constGamble] at hω
          have hdiv : (a * (f ω - Phat f) +
              ∑ i : Fin J.card, c (e i).1 * (g (e i).1 ω - P (g (e i).1)) + ε) / a < 0 :=
            div_neg_of_neg_of_pos hω ha_pos
          have hrew : (a * (f ω - Phat f) +
              ∑ i : Fin J.card, c (e i).1 * (g (e i).1 ω - P (g (e i).1)) + ε) / a =
              (f ω - Phat f) + ε / a +
                ∑ i : Fin J.card, (c (e i).1 / a) * (g (e i).1 ω - P (g (e i).1)) := by
            have ha0 : a ≠ 0 := ne_of_gt ha_pos
            rw [add_div, add_div, Finset.sum_div]
            have h1 : a * (f ω - Phat f) / a = f ω - Phat f := by field_simp
            have h2 : ∑ i : Fin J.card, c (e i).1 * (g (e i).1 ω - P (g (e i).1)) / a =
                ∑ i : Fin J.card, (c (e i).1 / a) * (g (e i).1 ω - P (g (e i).1)) := by
              refine Finset.sum_congr rfl fun i _ => ?_; ring
            rw [h1, h2]; ring
          rw [hrew] at hdiv
          have hsub : ∑ i : Fin J.card, (c (e i).1 / a) * (g (e i).1 ω - P (g (e i).1)) =
              (∑ i : Fin J.card, (c (e i).1 / a) * g (e i).1 ω) -
              ∑ i : Fin J.card, (c (e i).1 / a) * P (g (e i).1) := by
            simp [mul_sub, Finset.sum_sub_distrib]
          have hneg : ∑ i : Fin J.card, -(c (e i).1 / a) * g (e i).1 ω =
              - ∑ i : Fin J.card, (c (e i).1 / a) * g (e i).1 ω := by
            simp [Finset.sum_neg_distrib]
          rw [hsub] at hdiv
          beta_reduce
          rw [hneg]
          dsimp only [d₀]
          linarith
        · dsimp only [d₀]
          have hneg : ∑ i : Fin J.card, -(c (e i).1 / a) * P (g (e i).1) =
              - ∑ i : Fin J.card, (c (e i).1 / a) * P (g (e i).1) := by
            simp [Finset.sum_neg_distrib]
          rw [hneg]; ring
      have hge := csInf_le (upperPrevisionSet_bddBelow hcoh hf) hs
      have hpos : 0 < ε / a := div_pos hε ha_pos
      linarith

/-- **Fact 2.3 (i)(a)** (Fundamental Theorem of Prevision, de Finetti [14, 16, 17], p. 824):
Any coherent price function `P` on `K` can be extended to a coherent price function on `K ∪ {f}`
for any bounded gamble `f`. -/
theorem fact_2_3_i_a [Nonempty Ω] {K : Set (Ω → ℝ)} {P : (Ω → ℝ) → ℝ}
    (hcoh : IsDeFinettiCoherent K P) {f : Ω → ℝ} (hf : IsBoundedGamble f) :
    ∃ Phat : (Ω → ℝ) → ℝ, (∀ g ∈ K, Phat g = P g) ∧ IsDeFinettiCoherent (K ∪ {f}) Phat := by
  by_cases hfK : f ∈ K
  · refine ⟨P, fun _ _ => rfl, ?_⟩
    rwa [Set.union_singleton, Set.insert_eq_of_mem hfK]
  · set p := sSup (lowerPrevisionSet K P f)
    let Phat : (Ω → ℝ) → ℝ := fun g => if g = f then p else P g
    have hext : ∀ g ∈ K, Phat g = P g := fun g hg => by
\end{lstlisting}
\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--728)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
      simp only [Phat]; exact ite_eq_right (by rintro rfl; exact hfK hg)
    refine ⟨Phat, hext, (fact_2_3_i_b hcoh hf hext).mpr ?_⟩
    refine ⟨?_, ?_⟩
    · simp only [Phat, ite_eq_left rfl]; exact le_rfl
    · simp only [Phat, ite_eq_left rfl]; exact sSup_lower_le_sInf_upper hcoh hf

/-- **Fact 2.3 (ii)** (Corollary of Fundamental Theorem of Prevision, de Finetti [14, 16, 17], p. 825):
Any coherent price function `P` on `K` can be extended to a coherent price function on any
collection `Y ⊇ K` of bounded gambles. -/
theorem fact_2_3_ii [Nonempty Ω] {K Y : Set (Ω → ℝ)} {P : (Ω → ℝ) → ℝ}
    (hKY : K ⊆ Y) (hY : IsBoundedCollection Y) (hcoh : IsDeFinettiCoherent K P) :
    ∃ Phat : (Ω → ℝ) → ℝ, (∀ g ∈ K, Phat g = P g) ∧ IsDeFinettiCoherent Y Phat := by
  let ExtType := { p : Set (Ω → ℝ) × ((Ω → ℝ) → ℝ) //
    K ⊆ p.1 ∧ p.1 ⊆ Y ∧ (∀ g ∈ K, p.2 g = P g) ∧ IsDeFinettiCoherent p.1 p.2 }
  let r : ExtType → ExtType → Prop := fun p q =>
    p.1.1 ⊆ q.1.1 ∧ ∀ g ∈ p.1.1, q.1.2 g = p.1.2 g
  have hr_refl : ∀ p : ExtType, r p p := fun _ => ⟨subset_rfl, fun _ _ => rfl⟩
  have hr_trans : ∀ p q s : ExtType, r p q → r q s → r p s :=
    fun _ _ _ h1 h2 => ⟨h1.1.trans h2.1, fun g hg => (h2.2 g (h1.1 hg)).trans (h1.2 g hg)⟩
  obtain ⟨m, hm_max⟩ := exists_maximal_of_chains_bounded (r := r) (by
    intro c hc
    by_cases hce : c = ∅
    · subst hce
      exact ⟨⟨(K, P), subset_rfl, hKY, fun _ _ => rfl, hcoh⟩, fun _ hx => hx.elim⟩
    · have hcne : c.Nonempty := Set.nonempty_iff_ne_empty.mpr hce
      obtain ⟨p₀, hp₀⟩ := hcne
      let S_U : Set (Ω → ℝ) := ⋃ p ∈ c, p.1.1
      let Q_U : (Ω → ℝ) → ℝ := fun g =>
        if h : ∃ p ∈ c, g ∈ p.1.1 then h.choose.1.2 g else 0
      have hQ_agree : ∀ p ∈ c, ∀ g ∈ p.1.1, Q_U g = p.1.2 g := by
        intro p hp g hg
        have hex : ∃ q ∈ c, g ∈ q.1.1 := ⟨p, hp, hg⟩
        simp only [Q_U, dite_eq_left hex]
        set q := hex.choose
        have hq : q ∈ c := hex.choose_spec.1
        have hqg : g ∈ q.1.1 := hex.choose_spec.2
        by_cases hpq : q = p
        · rw [hpq]
        · rcases hc hq hp hpq with hqp | hpq'
          · exact (hqp.2 g hqg).symm
          · exact hpq'.2 g hg
      have hKSU : K ⊆ S_U := fun g hg => Set.mem_biUnion hp₀ (p₀.2.1 hg)
      have hSUY : S_U ⊆ Y := Set.iUnion₂_subset fun p _ => p.2.2.1
      have hQ_K : ∀ g ∈ K, Q_U g = P g := fun g hg =>
        (hQ_agree p₀ hp₀ g (p₀.2.1 hg)).trans (p₀.2.2.2.1 g hg)
      have hSU_coh : IsDeFinettiCoherent S_U Q_U := by
        rintro ⟨n, hn, f, hfSU, coeff, ε, hε, hdom⟩
        have hpick : ∀ i : Fin n, ∃ p ∈ c, f i ∈ p.1.1 := fun i => by
          obtain ⟨p, hp, hfp⟩ := Set.mem_iUnion₂.mp (hfSU i); exact ⟨p, hp, hfp⟩
        let ps : Fin n → ExtType := fun i => (hpick i).choose
        have hps_c : ∀ i, ps i ∈ c := fun i => (hpick i).choose_spec.1
        have hps_f : ∀ i, f i ∈ (ps i).1.1 := fun i => (hpick i).choose_spec.2
        obtain ⟨k, hk⟩ := exists_max_in_chain hc (fun x _ => hr_refl x) hr_trans hn ps hps_c
        apply (ps k).2.2.2.2
        refine ⟨n, hn, f, fun i => (hk i).1 (hps_f i), coeff, ε, hε, fun ω => ?_⟩
        have hω := hdom ω
        have heq : ∑ i : Fin n, coeff i * (f i ω - (ps k).1.2 (f i)) =
            ∑ i : Fin n, coeff i * (f i ω - Q_U (f i)) := by
          refine Finset.sum_congr rfl fun i _ => ?_
          rw [hQ_agree (ps k) (hps_c k) (f i) ((hk i).1 (hps_f i))]
        beta_reduce
        rw [heq]; exact hω
      refine ⟨⟨(S_U, Q_U), hKSU, hSUY, hQ_K, hSU_coh⟩, fun p hp => ?_⟩
      exact ⟨fun g hg => Set.mem_biUnion hp hg, fun g hg => hQ_agree p hp g hg⟩)
      (fun h1 h2 => hr_trans _ _ _ h1 h2)
  have hm_eq : m.1.1 = Y := by
    apply Set.Subset.antisymm m.2.2.1
    intro f hfY
    obtain ⟨P', hP'ext, hP'coh⟩ := fact_2_3_i_a m.2.2.2.2 (hY f hfY)
    let a : ExtType := ⟨(m.1.1 ∪ {f}, P'),
      m.2.1.trans Set.subset_union_left,
      Set.union_subset m.2.2.1 (Set.singleton_subset_iff.mpr hfY),
      fun g hg => (hP'ext g (m.2.1 hg)).trans (m.2.2.2.1 g hg),
      hP'coh⟩
    have hma : r m a := ⟨Set.subset_union_left, hP'ext⟩
    have ham : r a m := hm_max a hma
    exact ham.1 (Or.inr rfl)
  refine ⟨m.1.2, m.2.2.2.1, ?_⟩
  have hmc := m.2.2.2.2
  rw [hm_eq] at hmc
  exact hmc

/-- Numerical principle of weak dominance (P4, p. 825). -/
def SatisfiesWeakDominance (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ) : Prop :=
  ∀ f ∈ K, ∀ g ∈ K, WeaklyDominates f g → P g < P f

/-- **Definition 2.4** (Shimony [41], p. 826): Strict coherence of a price function `P` on `K`. -/
def IsStrictlyCoherent (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ) : Prop :=
  ¬ ∃ (n : ℕ) (_ : 0 < n) (f : Fin n → Ω → ℝ) (_ : ∀ i, f i ∈ K) (c : Fin n → ℝ),
    WeaklyDominates (constGamble 0) (fun ω => ∑ i : Fin n, c i * (f i ω - P (f i)))

/-- **Definition 2.4** (p. 826): Strictly incoherent price function. -/
def IsStrictlyIncoherent (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ) : Prop :=
  ¬ IsStrictlyCoherent K P

/-- Regularity: every possible (nonempty) event in `K` receives positive price (p. 826). -/
def IsRegular (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ) : Prop :=
  ∀ E : Set Ω, E.Nonempty → indicatorGamble E ∈ K → 0 < P (indicatorGamble E)

/-- Strict coherence entails weak dominance (P4) (pp. 825–826). -/
lemma strictlyCoherent_implies_weakDominance {K : Set (Ω → ℝ)} {P : (Ω → ℝ) → ℝ}
    (h : IsStrictlyCoherent K P) : SatisfiesWeakDominance K P := by
  intro f hf g hg hfg
  by_contra hle
  push Not at hle
  apply h
  refine ⟨2, by decide, ![f, g], fun i => by fin_cases i <;> assumption, ![-1, 1], ?_, ?_⟩
  · intro ω
    have hω := hfg.1 ω
    simp only [Fin.sum_univ_two, Matrix.cons_val_zero, Matrix.cons_val_one,
      Matrix.head_cons, constGamble]
    linarith
  · obtain ⟨ω₀, hω₀⟩ := hfg.2
    refine ⟨ω₀, ?_⟩
    simp only [Fin.sum_univ_two, Matrix.cons_val_zero, Matrix.cons_val_one,
      Matrix.head_cons, constGamble]
    linarith

/-- Strict coherence entails regularity (p. 826). -/
lemma strictlyCoherent_implies_regular {K : Set (Ω → ℝ)} {P : (Ω → ℝ) → ℝ}
    (h : IsStrictlyCoherent K P) : IsRegular K P := by
  intro E hE hEK
  by_contra hle
  push Not at hle
  apply h
  refine ⟨1, Nat.zero_lt_one, ![indicatorGamble E], fun i => by fin_cases i; exact hEK, ![-1],
    ?_, ?_⟩
  · intro ω
    simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble, indicatorGamble]
    split_ifs <;> linarith
  · obtain ⟨ω₀, hω₀⟩ := hE
    refine ⟨ω₀, ?_⟩
    simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble, indicatorGamble, ite_eq_left hω₀]
    linarith

/-- Numerical principle of simple dominance (P5, p. 827). -/
def SatisfiesSimpleDominance (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ) : Prop :=
  ∀ f ∈ K, ∀ g ∈ K, SimplyDominates f g → P g < P f

/-- **Example 2.5** (Integer Lottery, pp. 827–828, including footnote 7):
There exists a coherent price function `P` on all bounded gambles on `ℕ` assigning `0` to
every singleton event `{n}`, such that for `f(n) = -1 / (n + 1)` we have `0 > f` yet
`P(f) = 0`, violating simple dominance (P5) and strict coherence. -/
theorem example_2_5 :
    let B : Set (ℕ → ℝ) := { g | IsBoundedGamble g }
    let f : ℕ → ℝ := fun n => -(1 / ((n : ℝ) + 1))
    ∃ P : (ℕ → ℝ) → ℝ,
      IsDeFinettiCoherent B P ∧
      (∀ n : ℕ, P (indicatorGamble {n}) = 0) ∧
      IsBoundedGamble f ∧
      SimplyDominates (constGamble 0) f ∧
      P f = 0 ∧
      ¬ SatisfiesSimpleDominance B P ∧
      IsStrictlyIncoherent B P := by
  intro B f
  let K₀ : Set (ℕ → ℝ) := { g | ∃ n : ℕ, g = indicatorGamble {n} }
  have hK₀B : K₀ ⊆ B := by
    rintro g ⟨n, rfl⟩
    exact isBoundedGamble_indicator {n}
  have hcoh₀ : IsDeFinettiCoherent K₀ (fun _ => 0) := by
    rintro ⟨k, hk, g, hgK₀, c, ε, hε, hdom⟩
    have hidx : ∀ i : Fin k, ∃ n : ℕ, g i = indicatorGamble {n} := fun i => hgK₀ i
    let ns : Fin k → ℕ := fun i => (hidx i).choose
    let N : ℕ := 1 + ∑ i : Fin k, ns i
    have hω := hdom N
    have hzero : ∀ i : Fin k, g i N = 0 := by
      intro i
      rw [(hidx i).choose_spec]
      simp only [indicatorGamble, Set.mem_singleton_iff]
      have hle : ns i ≤ ∑ j : Fin k, ns j :=
        Finset.single_le_sum (fun j _ => Nat.zero_le (ns j)) (Finset.mem_univ i)
      have hne : N ≠ ns i := by omega
      exact ite_eq_right hne
    simp only [hzero, sub_zero, mul_zero, Finset.sum_const_zero, zero_add, constGamble] at hω
    linarith
  obtain ⟨P, hPK₀, hcoh⟩ := fact_2_3_ii hK₀B (fun _ hg => hg) hcoh₀
  have hP_sing : ∀ n : ℕ, P (indicatorGamble {n}) = 0 :=
    fun n => hPK₀ _ ⟨n, rfl⟩
  have hf_bdd : IsBoundedGamble f := by
    refine ⟨1, fun n => ?_⟩
    simp only [f, abs_neg, abs_of_pos (by positivity : (0 : ℝ) < 1 / ((n : ℝ) + 1))]
    try simp only [Nat.cast_one]
    rw [div_le_one (by positivity : (0 : ℝ) < (n : ℝ) + 1)]
    linarith
  have hf_dom : SimplyDominates (constGamble 0) f := by
    intro n
    simp only [f, constGamble]
    have hpos : (0 : ℝ) < 1 / ((n : ℝ) + 1) := by positivity
    linarith
  have hfae := fact_2_2 B P hcoh
  -- Helper: coherence implies monotonicity for pointwise dominance
  have hmono : ∀ g₁ ∈ B, ∀ g₂ ∈ B, Dominates g₁ g₂ → P g₂ ≤ P g₁ := by
    intro g₁ hg₁ g₂ hg₂ hdom
    by_contra hlt
    push Not at hlt
    apply hcoh
    refine ⟨2, by decide, ![g₁, g₂], fun i => by fin_cases i <;> assumption, ![-1, 1],
      (P g₂ - P g₁) / 2, by linarith, fun n => ?_⟩
    have hn := hdom n
    simp only [Fin.sum_univ_two, Matrix.cons_val_zero, Matrix.cons_val_one,
      Matrix.head_cons, constGamble]
    linarith
  -- P(0) = 0
  have h0B : constGamble (Ω := ℕ) 0 ∈ B := isBoundedGamble_const 0
  have hP0 : P (constGamble 0) = 0 := by
    have := hfae.p2 (constGamble 0) h0B (constGamble 0) h0B 0 0
      (by show IsBoundedGamble _; exact ⟨0, fun _ => by simp [constGamble]⟩)
    simp only [zero_mul, add_zero] at this
    exact this
  -- P(f) ≤ 0
  have hPf_le : P f ≤ 0 := by
    rw [← hP0]
    exact hmono (constGamble 0) h0B f hf_bdd (fun n => (hf_dom n).le)
  -- For every m : ℕ, -1 / (m + 1) ≤ P(f) (footnote 7)
  have hPf_ge : ∀ m : ℕ, -(1 / ((m : ℝ) + 1)) ≤ P f := by
    intro m
    let tail : ℕ → ℝ := fun n => if m ≤ n then f n else 0
    let head : ℕ → ℝ := fun n => if n < m then f n else 0
    have htail_bdd : tail ∈ B := by
      refine ⟨1, fun n => ?_⟩
      show |(if m ≤ n then f n else 0)| ≤ ((1 : ℕ) : ℝ)
      split_ifs
      · exact hf_bdd.choose_spec n |> fun _ => by
          simp only [f, abs_neg, abs_of_pos (by positivity : (0 : ℝ) < 1 / ((n : ℝ) + 1))]
          try simp only [Nat.cast_one]
          rw [div_le_one (by positivity : (0 : ℝ) < (n : ℝ) + 1)]; linarith
      · norm_num
    have hhead_bdd : head ∈ B := by
      refine ⟨1, fun n => ?_⟩
      show |(if n < m then f n else 0)| ≤ ((1 : ℕ) : ℝ)
      split_ifs
      · simp only [f, abs_neg, abs_of_pos (by positivity : (0 : ℝ) < 1 / ((n : ℝ) + 1))]
        try simp only [Nat.cast_one]
        rw [div_le_one (by positivity : (0 : ℝ) < (n : ℝ) + 1)]; linarith
      · norm_num
    -- Prove P(head) = 0 by induction on m
    have hP_head : ∀ k : ℕ, P (fun n => if n < k then f n else 0) = 0 := by
      intro k
      induction k with
      | zero =>
        simp only [Nat.not_lt_zero, ite_false]; exact hP0
      | succ k ih =>
        have hk_bdd : (fun n => if n < k then f n else 0) ∈ B := by
          refine ⟨1, fun n => ?_⟩
          beta_reduce
          split_ifs
          · simp only [f, abs_neg, abs_of_pos (by positivity : (0 : ℝ) < 1 / ((n : ℝ) + 1))]
            try simp only [Nat.cast_one]
            rw [div_le_one (by positivity : (0 : ℝ) < (n : ℝ) + 1)]; linarith
          · norm_num
        have hstep : (fun n => if n < k + 1 then f n else 0) =
            (fun n => 1 * (if n < k then f n else 0) + f k * indicatorGamble {k} n) := by
          funext n
          simp only [indicatorGamble, Set.mem_singleton_iff]
          by_cases h1 : n < k
          · have h2 : n < k + 1 := Nat.lt_succ_of_lt h1
            have h3 : n ≠ k := ne_of_lt h1
            simp [h1, h2, h3]
          · by_cases h2 : n = k
            · subst h2; simp
            · have h3 : ¬ n < k + 1 := by omega
              simp [h1, h2, h3]
        have hsucc_bdd : (fun n => if n < k + 1 then f n else 0) ∈ B := by
          refine ⟨1, fun n => ?_⟩
          beta_reduce
          split_ifs
          · simp only [f, abs_neg, abs_of_pos (by positivity : (0 : ℝ) < 1 / ((n : ℝ) + 1))]
            try simp only [Nat.cast_one]
            rw [div_le_one (by positivity : (0 : ℝ) < (n : ℝ) + 1)]; linarith
          · norm_num
        rw [hstep, hfae.p2 _ hk_bdd _ (isBoundedGamble_indicator {k}) 1 (f k) (hstep ▸ hsucc_bdd),
          ih, hP_sing k]
        ring
    have hdecomp : f = fun n => 1 * head n + 1 * tail n := by
      funext n
      simp only [head, tail]
      by_cases hnm : n < m
      · have : ¬ m ≤ n := not_le.mpr hnm
        simp [hnm, this]
      · have : m ≤ n := not_lt.mp hnm
        simp [hnm, this]
    have hPf_eq : P f = P tail := by
      rw [hdecomp, hfae.p2 head hhead_bdd tail htail_bdd 1 1 (hdecomp ▸ hf_bdd), hP_head m]
      ring
    have hc_bdd : constGamble (Ω := ℕ) (-(1 / ((m : ℝ) + 1))) ∈ B := isBoundedGamble_const _
    have hPc : P (constGamble (-(1 / ((m : ℝ) + 1)))) = -(1 / ((m : ℝ) + 1)) := by
      have h1B : constGamble (Ω := ℕ) 1 ∈ B := isBoundedGamble_const 1
      have hrew : constGamble (Ω := ℕ) (-(1 / ((m : ℝ) + 1))) =
          fun n => (-(1 / ((m : ℝ) + 1))) * constGamble 1 n + 0 * constGamble 1 n := by
        funext _; simp [constGamble]
      rw [hrew, hfae.p2 _ h1B _ h1B _ 0 (hrew ▸ hc_bdd), hfae.p1 h1B]
      ring
    rw [hPf_eq, ← hPc]
    apply hmono tail htail_bdd _ hc_bdd
    intro n
    simp only [tail, constGamble, f]
    split_ifs with hmn
    · apply neg_le_neg
      apply one_div_le_one_div_of_le (by positivity : (0 : ℝ) < (m : ℝ) + 1)
      have : (m : ℝ) ≤ (n : ℝ) := Nat.cast_le.mpr hmn
      linarith
    · have : (0 : ℝ) < 1 / ((m : ℝ) + 1) := by positivity
      linarith
  have hPf_zero : P f = 0 := by
    apply le_antisymm hPf_le
    by_contra hlt
    push Not at hlt
    obtain ⟨m, hm⟩ := exists_nat_gt (1 / (-P f))
    have h1 := hPf_ge m
    have hpos : 0 < -P f := neg_pos.mpr hlt
    have hm1 : 1 / (-P f) < (m : ℝ) + 1 := by linarith
    have h2 : 1 / ((m : ℝ) + 1) < -P f := by
      rw [div_lt_iff₀ (by positivity : (0 : ℝ) < (m : ℝ) + 1)]
      have := (div_lt_iff₀ hpos).mp hm1
      linarith
    linarith
  refine ⟨P, hcoh, hP_sing, hf_bdd, hf_dom, hPf_zero, ?_, ?_⟩
  · intro hsimp
    have := hsimp (constGamble 0) h0B f hf_bdd hf_dom
    linarith
  · intro hsc
    have hwd := strictlyCoherent_implies_weakDominance hsc
    have := hwd (constGamble 0) h0B f hf_bdd ⟨fun n => (hf_dom n).le, ⟨0, hf_dom 0⟩⟩
    linarith

end DeFinetti

end ComparativeExpectations
\end{lstlisting}

\clearpage
\section{Pedersen §3 Coherent Comparative Previsions}\label{pedersen-3-coherent-comparative-previsions}

Paper §3 (pp.~829--834) recasts de Finetti's quantitative account in purely comparative terms: first showing that scalar multipliers can be eliminated from de Finetti coherence (Proposition 3.1, condition (DFZ)), then defining coherent comparative prevision structures (Definition 3.2, axioms (DF1)--(DF3)), proving qualitative analogues of Facts 2.2 and 2.3 (Theorem 3.3 (1)--(3)), and establishing the equivalence of (DF3) with its real-coefficient form (DF3\(\mathbb{R}\)) (Proposition 3.4).

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section3-2d695a5b3c.png}
\caption{Declaration dependency graph for Pedersen §3 Coherent Comparative Previsions}
\end{figure}

\subsection{Comparative prevision structures and de Finetti's representation}\label{comparative-prevision-structures-and-de-finettis-representation}

\begin{sourcequote}{Pedersen (2014), Studia Logica 102 (AI paraphrase)}
\textbf{Pedersen (2014), Studia Logica 102, p.~830, Proposition 3.1 (Zero-sum characterization DFZ) (AI paraphrase)}

For a collection \(\mathcal{K}\) of bounded gambles on \(\Omega\), a price function \(P : \mathcal{K} \to \mathbb{R}\) is de Finetti coherent if and only if it satisfies (DFZ): there do not exist two lists \(f_1, \dots, f_m \in \mathcal{K}\) and \(g_1, \dots, g_n \in \mathcal{K}\) whose lengths \(m \ge 1\) and \(n \ge 1\) are chosen independently (they need not be equal) such that \(\sum_{i=1}^m P(f_i) + \sum_{j=1}^n g_j\) uniformly simply dominates \(\sum_{i=1}^m f_i + \sum_{j=1}^n P(g_j)\) (equivalently, \(\sum_{j=1}^n (g_j - P(g_j))\) uniformly simply dominates \(\sum_{i=1}^m (f_i - P(f_i))\)).

Allowing \(m \ne n\) matters: on \(\mathcal{K} = \{0\}\), every equal-length difference cancels, whatever the value of \(P(0)\), whereas taking \(m = 2\) and \(n = 1\) shows that (DFZ) forces \(P(0) = 0\).

\textbf{Pedersen (2014), Studia Logica 102, pp.~831--834, Definition 3.2, Theorem 3.3, and Proposition 3.4 (AI paraphrase)}

\textbf{Definition 3.2.} Let \(\mathcal{K}\) be a collection of bounded gambles, let \(\mathcal{C}\) be a collection of selected constant gambles (any collection consisting solely of constant gambles, not necessarily all of them), and set \(\mathcal{G} = \mathcal{K} \cup \mathcal{C}\). A pair \((\mathcal{G}, \succsim)\) is a \emph{coherent comparative prevision structure} if it satisfies: (DF1) \(\succsim\) is complete on \(\mathcal{G}\); (DF2) every \(f \in \mathcal{K}\) is indifferent to some constant gamble in \(\mathcal{C}\), that is, there is \(c \in \mathbb{R}\) with the constant gamble \(c\) in \(\mathcal{C}\) and \(f \approx c\); and (DF3) there do not exist \(n \ge 1\) and gambles \(f_i, g_i \in \mathcal{G}\) with \(f_i \succsim g_i\) for all \(i\) such that \(\sum_{i=1}^n g_i\) dominates \(\sum_{i=1}^n f_i\) pointwise and, in addition, either some pair is strict (\(f_k \succ g_k\)) or \(\sum_{i=1}^n g_i\) uniformly simply dominates \(\sum_{i=1}^n f_i\). The clause for a strict pair forbids the reverse aggregate pointwise dominance even when the two aggregate sums are equal, a case in which uniform simple dominance cannot occur on a nonempty state space.

\textbf{Theorem 3.3.} Let \((\mathcal{G}[\mathcal{K}, \mathcal{C}], \succsim)\) be a coherent comparative prevision structure. (1) There exists a finitely additive expectation \(P\) on \(\mathcal{G}\) representing \(\succsim\) (\(f \succsim g \iff P(f) \ge P(g)\)). (2) On a nonempty state space, for any bounded gamble \(f\), there are a price function \(\hat{P}\) and a relation \(\succsim'\) such that \((\mathcal{G}[\mathcal{K} \cup \{f\}, \mathcal{C} \cup \{\hat{P}(f)\}], \succsim')\) is a coherent comparative prevision structure extending \((\mathcal{G}, \succsim)\); that is, the price constant \(\hat{P}(f)\) of the added gamble may be adjoined to \(\mathcal{C}\). (3) On a nonempty state space, for any larger collection \(\mathcal{Y} \supseteq \mathcal{K}\) of bounded gambles, there are a price function \(\hat{P}\) and a relation \(\succsim'\) such that, writing \(\mathcal{C}' = \mathcal{C} \cup \{\hat{P}(f) : f \in \mathcal{Y}\}\) for \(\mathcal{C}\) together with the price constants of the gambles in \(\mathcal{Y}\), \((\mathcal{G}[\mathcal{Y}, \mathcal{C}'], \succsim')\) is a coherent comparative prevision structure extending \((\mathcal{G}, \succsim)\). Keeping \(\mathcal{C}\) fixed in (2) or (3) is not always possible: if \(\mathcal{K} = \mathcal{C} = \{0\}\) and the constant gamble \(1\) is added while \(\mathcal{C}\) stays fixed, (DF2) would force \(1 \approx 0\), contradicting (DF3). A fixed-\(\mathcal{C}\) formulation is available when \(\mathcal{C}\) already contains all constant gambles.

\textbf{Proposition 3.4.} Let \(\mathcal{K}\) be a collection of bounded gambles and \(\mathcal{C}\) a collection of constant gambles such that \((\mathcal{G}, \succsim)\), with \(\mathcal{G} = \mathcal{K} \cup \mathcal{C}\), satisfies (DF1) and (DF2) as in Definition 3.2. Then \((\mathcal{G}, \succsim)\) satisfies (DF3) if and only if it satisfies (DF3\(\mathbb{R}\)): there do not exist \(n \ge 1\), gambles \(f_i, g_i \in \mathcal{G}\) with \(f_i \succsim g_i\) for all \(i\), and positive real weights \(c_i > 0\) such that \(\sum_{i=1}^n c_i g_i\) dominates \(\sum_{i=1}^n c_i f_i\) pointwise and, in addition, either some pair is strict (\(f_k \succ g_k\)) or \(\sum_{i=1}^n c_i g_i\) uniformly simply dominates \(\sum_{i=1}^n c_i f_i\).
\end{sourcequote}

\emph{AI-generated mathematical-English summary of \texttt{Comparative\allowbreak{}Expectations/\allowbreak{}Previsions.\allowbreak{}lean} (generated by Grok Bot; every declaration below is backed by machine-checked Lean 4 code).}

\textbf{Alignment notes.} Theorem 3.3 (2) and (3) carry the explicit \texttt{{[}Nonempty\ Ω{]}} hypothesis needed to invoke Fact 2.3. The proof of \texttt{coherent\allowbreak{}Comparative\allowbreak{}Prevision\_\allowbreak{}exists\_\allowbreak{}de\allowbreak{}Finetti\allowbreak{}Coherent} extracts the unique fair price of each gamble in \(\mathcal{K} \cup \mathcal{C}\) using Dedekind completeness of \(\mathbb{R}\) and verifies de Finetti coherence via Proposition 3.1.

\textbf{Definition} (\texttt{Satisfies\allowbreak{}DFZ}). Condition (DFZ): there do not exist two lists \(f_1, \dots, f_m \in \mathcal{K}\) and \(g_1, \dots, g_n \in \mathcal{K}\) of independently positive lengths \(m \ge 1\) and \(n \ge 1\) (not required to be equal) such that \(\sum_{i=1}^m P(f_i) + \sum_{j=1}^n g_j\) uniformly simply dominates \(\sum_{i=1}^m f_i + \sum_{j=1}^n P(g_j)\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}3\_\allowbreak{}1}). Proposition 3.1: for any bounded collection \(\mathcal{K}\), a price function \(P\) is de Finetti coherent on \(\mathcal{K}\) if and only if it satisfies (DFZ) (proved via rational approximation of real stakes and clearing denominators).

\textbf{Definition} (\texttt{Is\allowbreak{}Constant\allowbreak{}Collection}). Predicate stating that \(\mathcal{C}\) consists solely of constant gambles on \(\Omega\); \(\mathcal{C}\) may be any such collection of selected constants, not necessarily all constant gambles.

\textbf{Definition} (\texttt{Satisfies\allowbreak{}DF3}). Condition (DF3) (dF coherence): there do not exist \(n \ge 1\) and gambles \(f_i, g_i \in \mathcal{G}\) with \(f_i \succsim g_i\) for all \(i\) such that \(\sum_{i=1}^n g_i\) dominates \(\sum_{i=1}^n f_i\) pointwise and either some pair is strict (\(f_k \succ g_k\)) or \(\sum_{i=1}^n g_i\) uniformly simply dominates \(\sum_{i=1}^n f_i\); the strict-pair clause also forbids reverse aggregate pointwise dominance when the aggregate sums are equal.

\textbf{Structure} (\texttt{Is\allowbreak{}Coherent\allowbreak{}Comparative\allowbreak{}Prevision\allowbreak{}Structure}). Definition 3.2: a coherent comparative prevision structure \((\mathcal{G}[\mathcal{K}, \mathcal{C}], \succsim)\), where \(\mathcal{K}\) is bounded, \(\mathcal{C}\) is a collection of selected constant gambles, (DF1) \(\succsim\) is complete on \(\mathcal{K} \cup \mathcal{C}\), (DF2) every \(f \in \mathcal{K}\) is indifferent to some constant gamble in \(\mathcal{C}\), and (DF3) dF coherence holds on \(\mathcal{K} \cup \mathcal{C}\).

\textbf{Lemma} (\texttt{df\_\allowbreak{}is\allowbreak{}Weak\allowbreak{}Order}). Every coherent comparative prevision structure \((\mathcal{G}, \succsim)\) is a weak order (complete and transitive) on \(\mathcal{G}\).

\textbf{Lemma} (\texttt{df\_\allowbreak{}exists\_\allowbreak{}unique\_\allowbreak{}fair\_\allowbreak{}price}). In a coherent comparative prevision structure, every gamble \(f \in \mathcal{G}\) is indifferent to a unique constant gamble \(p \in \mathbb{R}\), its fair price.

\textbf{Definition} (\texttt{Satisfies\allowbreak{}DF3R}). Condition (DF3\(\mathbb{R}\)): the positive real-weighted form of (DF3); there do not exist \(n \ge 1\), gambles \(f_i, g_i \in \mathcal{G}\) with \(f_i \succsim g_i\) for all \(i\), and weights \(c_i > 0\) such that \(\sum_{i=1}^n c_i g_i\) dominates \(\sum_{i=1}^n c_i f_i\) pointwise and either some pair is strict or \(\sum_{i=1}^n c_i g_i\) uniformly simply dominates \(\sum_{i=1}^n c_i f_i\).

\textbf{Lemma} (\texttt{de\allowbreak{}Finetti\allowbreak{}Coherent\_\allowbreak{}eval\_\allowbreak{}const}). On a nonempty state space, any de Finetti coherent price function evaluates every constant gamble \(c\) in its domain to \(c\).

\textbf{Lemma} (\texttt{de\allowbreak{}Finetti\allowbreak{}Coherent\_\allowbreak{}implies\_\allowbreak{}df3R}). Any binary relation represented by a de Finetti coherent price function satisfies the real-weighted coherence condition (DF3\(\mathbb{R}\)).

\textbf{Lemma} (\texttt{df3R\_\allowbreak{}implies\_\allowbreak{}df3}). Condition (DF3\(\mathbb{R}\)) implies (DF3) by taking all weights equal to \(1\).

\textbf{Lemma} (\texttt{coherent\allowbreak{}Comparative\allowbreak{}Prevision\_\allowbreak{}exists\_\allowbreak{}de\allowbreak{}Finetti\allowbreak{}Coherent}). Every coherent comparative prevision structure \((\mathcal{G}, \succsim)\) is represented by a de Finetti coherent price function \(P\) on \(\mathcal{G}\) (assigning each gamble its unique fair price).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}3\_\allowbreak{}3\_\allowbreak{}1}). Theorem 3.3 (1): every coherent comparative prevision structure \((\mathcal{G}, \succsim)\) is represented by a finitely additive expectation \(P\) on \(\mathcal{G}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}3\_\allowbreak{}3\_\allowbreak{}2}). Theorem 3.3 (2): on a nonempty state space, for any coherent comparative prevision structure on \(\mathcal{G}[\mathcal{K}, \mathcal{C}]\) and any bounded gamble \(f\), there are \(\hat{P}\) and \(\succsim'\) such that \((\mathcal{G}[\mathcal{K} \cup \{f\}, \mathcal{C} \cup \{\hat{P}(f)\}], \succsim')\) is a coherent comparative prevision structure extending the given one, adjoining the price constant \(\hat{P}(f)\) to \(\mathcal{C}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}3\_\allowbreak{}3\_\allowbreak{}3}). Theorem 3.3 (3): on a nonempty state space, for any coherent comparative prevision structure on \(\mathcal{G}[\mathcal{K}, \mathcal{C}]\) and any larger bounded collection \(\mathcal{Y} \supseteq \mathcal{K}\), there are \(\hat{P}\) and \(\succsim'\) such that \((\mathcal{G}[\mathcal{Y}, \mathcal{C}'], \succsim')\), with \(\mathcal{C}' = \mathcal{C} \cup \{\hat{P}(f) : f \in \mathcal{Y}\}\), is a coherent comparative prevision structure extending the given one.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}3\_\allowbreak{}4}). Proposition 3.4: if \(\mathcal{K}\) is bounded, \(\mathcal{C}\) consists of constant gambles, and \((\mathcal{K} \cup \mathcal{C}, \succsim)\) satisfies (DF1) and (DF2), then \((\mathcal{K} \cup \mathcal{C}, \succsim)\) satisfies (DF3) if and only if it satisfies (DF3\(\mathbb{R}\)).

\textbf{\href{https://github.com/catskillsresearch/pedersen-2014/blob/main/ComparativeExpectations/Previsions.lean}{ComparativeExpectations/Previsions.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import ComparativeExpectations.DeFinetti

@[expose] public section

open scoped BigOperators Classical

universe u

namespace ComparativeExpectations

/-! ## Section 3: Coherent Comparative Previsions -/

section ComparativePrevisions

variable {Ω : Type u}

/-- Condition (DFZ) (Proposition 3.1, p. 830). -/
def SatisfiesDFZ (K : Set (Ω → ℝ)) (P : (Ω → ℝ) → ℝ) : Prop :=
  ¬ ∃ (m n : ℕ) (_ : 0 < m) (_ : 0 < n)
    (f : Fin m → Ω → ℝ) (_ : ∀ i, f i ∈ K)
    (g : Fin n → Ω → ℝ) (_ : ∀ j, g j ∈ K),
    UniformlySimplyDominates
      (fun ω => (∑ i : Fin m, P (f i)) + ∑ j : Fin n, g j ω)
      (fun ω => (∑ i : Fin m, f i ω) + ∑ j : Fin n, P (g j))

/-- **Proposition 3.1** (p. 830): For a collection `K` of bounded gambles, a price function `P`
on `K` is coherent iff it satisfies `(DFZ)`. -/
theorem proposition_3_1 (K : Set (Ω → ℝ)) (hK : IsBoundedCollection K) (P : (Ω → ℝ) → ℝ) :
    IsDeFinettiCoherent K P ↔ SatisfiesDFZ K P := by
  constructor
  · intro hcoh
    rintro ⟨m, n, hm, hn, f, hfK, g, hgK, ε, hε, hdom⟩
    apply hcoh
    refine ⟨m + n, by omega, Fin.addCases f g, fun i => Fin.addCases (fun a => by simpa using hfK a)
      (fun b => by simpa using hgK b) i,
      Fin.addCases (fun _ => (1 : ℝ)) (fun _ => (-1 : ℝ)), ε, hε, fun ω => ?_⟩
    beta_reduce
    rw [Fin.sum_univ_add]
    have hL : (∑ i : Fin m, Fin.addCases (fun _ => (1 : ℝ)) (fun _ => (-1 : ℝ)) (Fin.castAdd n i) *
        (Fin.addCases f g (Fin.castAdd n i) ω - P (Fin.addCases f g (Fin.castAdd n i)))) =
        (∑ i : Fin m, f i ω) - ∑ i : Fin m, P (f i) := by
      simp [Finset.sum_sub_distrib]
    have hR : (∑ j : Fin n, Fin.addCases (fun _ => (1 : ℝ)) (fun _ => (-1 : ℝ)) (Fin.natAdd m j) *
        (Fin.addCases f g (Fin.natAdd m j) ω - P (Fin.addCases f g (Fin.natAdd m j)))) =
        (∑ j : Fin n, P (g j)) - ∑ j : Fin n, g j ω := by
      have : ∀ j : Fin n, (-1 : ℝ) * (g j ω - P (g j)) = P (g j) - g j ω := fun _ => by ring
      simp [this, Finset.sum_sub_distrib]
    rw [hL, hR]
    have hω := hdom ω
    simp only [constGamble]
    linarith
  · intro hdfz
    rintro ⟨k, hk, h, hhK, c, ε, hε, hdom⟩
    -- Bound each |h_i(ω) - P(h_i)| uniformly by M > 0
    have hM_i : ∀ i : Fin k, ∃ N : ℕ, ∀ ω, |h i ω| ≤ (N : ℝ) := fun i => hK (h i) (hhK i)
    let M : ℝ := 1 + ∑ i : Fin k, (((hM_i i).choose : ℝ) + |P (h i)|)
    have hM_pos : 0 < M := by
      have hnn : 0 ≤ ∑ i : Fin k, (((hM_i i).choose : ℝ) + |P (h i)|) :=
        Finset.sum_nonneg fun i _ => by positivity
      linarith
    have hbound : ∀ i : Fin k, ∀ ω, |h i ω - P (h i)| ≤ M := by
      intro i ω
      have h1 : |h i ω - P (h i)| ≤ |h i ω| + |P (h i)| := abs_sub _ _
      have h2 : |h i ω| ≤ ((hM_i i).choose : ℝ) := (hM_i i).choose_spec ω
      have h3 : ((hM_i i).choose : ℝ) + |P (h i)| ≤
          ∑ j : Fin k, (((hM_i j).choose : ℝ) + |P (h j)|) :=
        Finset.single_le_sum (f := fun j => (((hM_i j).choose : ℝ) + |P (h j)|))
          (fun j _ => by positivity) (Finset.mem_univ i)
      linarith
    -- Approximate each real coefficient c_i by a rational q_i
    have hk_pos : (0 : ℝ) < (k : ℝ) := Nat.cast_pos.mpr hk
    let δ : ℝ := ε / (2 * (k : ℝ) * M)
    have hδ_pos : 0 < δ := by positivity
    have hq_ex : ∀ i : Fin k, ∃ q : ℚ, c i - δ < (q : ℝ) ∧ (q : ℝ) < c i + δ :=
      fun i => exists_rat_btwn (by linarith : c i - δ < c i + δ)
    let q : Fin k → ℚ := fun i => (hq_ex i).choose
    have hq_close : ∀ i : Fin k, |(q i : ℝ) - c i| < δ := by
      intro i
      rw [abs_lt]
      have ⟨h1, h2⟩ := (hq_ex i).choose_spec
      constructor <;> linarith
    have hrat_dom : ∀ ω, ∑ i : Fin k, (q i : ℝ) * (h i ω - P (h i)) + ε / 2 < 0 := by
      intro ω
      have hdiff : ∑ i : Fin k, (q i : ℝ) * (h i ω - P (h i)) -
          ∑ i : Fin k, c i * (h i ω - P (h i)) ≤ ε / 2 := by
        calc ∑ i : Fin k, (q i : ℝ) * (h i ω - P (h i)) - ∑ i : Fin k, c i * (h i ω - P (h i))
            = ∑ i : Fin k, ((q i : ℝ) - c i) * (h i ω - P (h i)) := by
              rw [← Finset.sum_sub_distrib]
              refine Finset.sum_congr rfl fun i _ => by ring
          _ ≤ ∑ i : Fin k, |((q i : ℝ) - c i) * (h i ω - P (h i))| :=
              Finset.sum_le_sum fun i _ => le_abs_self _
          _ = ∑ i : Fin k, |(q i : ℝ) - c i| * |h i ω - P (h i)| := by
              refine Finset.sum_congr rfl fun i _ => abs_mul _ _
          _ ≤ ∑ i : Fin k, δ * M :=
              Finset.sum_le_sum fun i _ =>
                mul_le_mul (hq_close i).le (hbound i ω) (abs_nonneg _) hδ_pos.le
          _ = (k : ℝ) * (δ * M) := by simp
          _ = ε / 2 := by
              dsimp only [δ]
              field_simp
      have hω := hdom ω
      simp only [constGamble] at hω
      linarith
    -- Clear denominators to integer coefficients z_i
    let D : ℕ := ∏ i : Fin k, (q i).den
    have hD_pos : 0 < D := Finset.prod_pos fun i _ => (q i).pos
    have hD_rpos : (0 : ℝ) < (D : ℝ) := Nat.cast_pos.mpr hD_pos
    let z : Fin k → ℤ := fun i =>
      (q i).num * ((∏ j ∈ Finset.univ.erase i, (q j).den : ℕ) : ℤ)
    have hz_eq : ∀ i : Fin k, (z i : ℝ) = (D : ℝ) * (q i : ℝ) := by
      intro i
      have hD_split : D = (q i).den * ∏ j ∈ Finset.univ.erase i, (q j).den :=
        (Finset.mul_prod_erase Finset.univ (fun j => (q j).den) (Finset.mem_univ i)).symm
      have hq_cast : (q i : ℝ) = ((q i).num : ℝ) / ((q i).den : ℝ) := Rat.cast_def (q i)
      have hden_ne : ((q i).den : ℝ) ≠ 0 := Nat.cast_ne_zero.mpr (q i).den_nz
      dsimp only [z]
      push_cast
      rw [hD_split, hq_cast]
      push_cast
      field_simp
    have hint_dom : ∀ ω, ∑ i : Fin k, (z i : ℝ) * (h i ω - P (h i)) + (D : ℝ) * (ε / 2) < 0 := by
      intro ω
      have hmul : (D : ℝ) * (∑ i : Fin k, (q i : ℝ) * (h i ω - P (h i)) + ε / 2) < 0 :=
        mul_neg_of_pos_of_neg hD_rpos (hrat_dom ω)
      rw [mul_add, Finset.mul_sum] at hmul
      have heq : ∑ i : Fin k, (D : ℝ) * ((q i : ℝ) * (h i ω - P (h i))) =
          ∑ i : Fin k, (z i : ℝ) * (h i ω - P (h i)) := by
        refine Finset.sum_congr rfl fun i _ => ?_
        rw [← mul_assoc, ← hz_eq i]
      rwa [heq] at hmul
    -- Split into positive and negative copies of gambles in K
    let i₀ : Fin k := ⟨0, hk⟩
    let Lpos : List (Ω → ℝ) :=
      h i₀ :: (List.finRange k).flatMap fun i =>
        if 0 < z i then List.replicate (z i).toNat (h i) else []
    let Lneg : List (Ω → ℝ) :=
      h i₀ :: (List.finRange k).flatMap fun i =>
        if z i < 0 then List.replicate (-z i).toNat (h i) else []
    have hLpos_mem : ∀ x ∈ Lpos, x ∈ K := by
      intro x hx
      simp only [Lpos, List.mem_cons, List.mem_flatMap] at hx
      rcases hx with rfl | ⟨i, _, hi⟩
      · exact hhK i₀
      · split_ifs at hi with hz
        · rw [List.mem_replicate.mp hi |>.2]; exact hhK i
        · cases hi
    have hLneg_mem : ∀ x ∈ Lneg, x ∈ K := by
      intro x hx
      simp only [Lneg, List.mem_cons, List.mem_flatMap] at hx
      rcases hx with rfl | ⟨i, _, hi⟩
      · exact hhK i₀
      · split_ifs at hi with hz
        · rw [List.mem_replicate.mp hi |>.2]; exact hhK i
        · cases hi
    have hlist_diff : ∀ ω,
        (Lpos.map fun x => x ω - P x).sum - (Lneg.map fun x => x ω - P x).sum =
        ∑ i : Fin k, (z i : ℝ) * (h i ω - P (h i)) := by
      intro ω
      let F : (Ω → ℝ) → ℝ := fun x => x ω - P x
      have hpos_sum : (Lpos.map F).sum =
          F (h i₀) + ∑ i : Fin k, if 0 < z i then (z i : ℝ) * F (h i) else 0 := by
        simp only [Lpos, List.map_cons, List.sum_cons, List.map_flatMap, list_sum_flatMap]
        congr 1
        beta_reduce
        rw [← Fin.sum_univ_def]
        refine Finset.sum_congr rfl fun i _ => ?_
        split_ifs with hz
        · rw [List.map_replicate, List.sum_replicate, nsmul_eq_mul]
          congr 1
          have : ((z i).toNat : ℤ) = z i := Int.toNat_of_nonneg (le_of_lt hz)
          exact_mod_cast this
        · simp
      have hneg_sum : (Lneg.map F).sum =
          F (h i₀) + ∑ i : Fin k, if z i < 0 then -(z i : ℝ) * F (h i) else 0 := by
        simp only [Lneg, List.map_cons, List.sum_cons, List.map_flatMap, list_sum_flatMap]
        congr 1
        have hcomp : ∀ l : List (Fin k),
            (l.map fun i => ((if z i < 0 then List.replicate (-z i).toNat (h i) else []).map F).sum).sum =
            (l.map fun i => if z i < 0 then -(z i : ℝ) * F (h i) else 0).sum := by
          intro l
          congr 1
          refine List.map_congr_left fun i _ => ?_
          split_ifs with hz
          · rw [List.map_replicate, List.sum_replicate, nsmul_eq_mul]
            have : ((-z i).toNat : ℤ) = -z i := Int.toNat_of_nonneg (by omega)
            have hcast : ((-z i).toNat : ℝ) = -(z i : ℝ) := by exact_mod_cast this
            rw [hcast]
          · simp
        beta_reduce
        rw [hcomp]
        simp [Finset.sum_eq_multiset_sum, Fin.univ_def]
      rw [hpos_sum, hneg_sum]
      have : (F (h i₀) + ∑ i : Fin k, if 0 < z i then (z i : ℝ) * F (h i) else 0) -
          (F (h i₀) + ∑ i : Fin k, if z i < 0 then -(z i : ℝ) * F (h i) else 0) =
          ∑ i : Fin k, ((if 0 < z i then (z i : ℝ) * F (h i) else 0) -
            (if z i < 0 then -(z i : ℝ) * F (h i) else 0)) := by
        rw [Finset.sum_sub_distrib]; ring
      rw [this]
      refine Finset.sum_congr rfl fun i _ => ?_
      rcases lt_trichotomy (z i) 0 with hlt | heq | hgt
      · have hnot : ¬ (0 < z i) := not_lt.mpr (le_of_lt hlt)
        simp [hlt, hnot, F]
      · simp [heq]
      · have hnot : ¬ (z i < 0) := not_lt.mpr (le_of_lt hgt)
        simp [hgt, hnot, F]
    apply hdfz
    refine ⟨Lpos.length, Lneg.length, by simp [Lpos], by simp [Lneg],
      fun i => Lpos.get i, fun i => hLpos_mem _ (List.get_mem _ _),
      fun j => Lneg.get j, fun j => hLneg_mem _ (List.get_mem _ _),
      (D : ℝ) * (ε / 2), by positivity, fun ω => ?_⟩
    have h1 : (∑ i : Fin Lpos.length, (Lpos.get i ω - P (Lpos.get i))) =
        (Lpos.map fun x => x ω - P x).sum := by
      exact Fin.sum_univ_fun_getElem Lpos (fun x => x ω - P x)
    have h2 : (∑ j : Fin Lneg.length, (Lneg.get j ω - P (Lneg.get j))) =
        (Lneg.map fun x => x ω - P x).sum := by
      exact Fin.sum_univ_fun_getElem Lneg (fun x => x ω - P x)
    have hdom_ω := hint_dom ω
    rw [← hlist_diff ω, ← h1, ← h2] at hdom_ω
    simp only [Finset.sum_sub_distrib] at hdom_ω
    linarith

/-- A collection `C` of gambles consists solely of constant gambles. -/
def IsConstantCollection (C : Set (Ω → ℝ)) : Prop :=
  ∀ g ∈ C, ∃ c : ℝ, g = constGamble c

/-- Condition (DF3) (dF Coherence, Definition 3.2, p. 831). -/
def SatisfiesDF3 (G : Set (Ω → ℝ)) (R : (Ω → ℝ) → (Ω → ℝ) → Prop) : Prop :=
  ¬ ∃ (n : ℕ) (_ : 0 < n) (f g : Fin n → Ω → ℝ)
    (_ : ∀ i, f i ∈ G) (_ : ∀ i, g i ∈ G),
    (∀ i, R (f i) (g i)) ∧
    Dominates (fun ω => ∑ i : Fin n, g i ω) (fun ω => ∑ i : Fin n, f i ω) ∧
    ((∃ i, strictRel R (f i) (g i)) ∨
     UniformlySimplyDominates (fun ω => ∑ i : Fin n, g i ω) (fun ω => ∑ i : Fin n, f i ω))

/-- **Definition 3.2** (p. 831): A coherent comparative prevision structure `(𝒢[K, C], ≿)`. -/
structure IsCoherentComparativePrevisionStructure
    (K C : Set (Ω → ℝ)) (R : (Ω → ℝ) → (Ω → ℝ) → Prop) : Prop where
  K_bounded : IsBoundedCollection K
  C_const : IsConstantCollection C
  df1 : IsCompleteOn (K ∪ C) R
  df2 : ∀ f ∈ K, ∃ c : ℝ, constGamble c ∈ C ∧ indiffRel R f (constGamble c)
  df3 : SatisfiesDF3 (K ∪ C) R

lemma df_isWeakOrder {K C : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (h : IsCoherentComparativePrevisionStructure K C R) :
    IsWeakOrderOn (K ∪ C) R := by
  refine ⟨h.df1, fun f hf g hg k hk hfg hgk => ?_⟩
  by_contra hnot
  have hkf : R k f := (h.df1 f hf k hk).resolve_left hnot
  apply h.df3
  refine ⟨3, by decide, ![f, g, k], ![g, k, f],
    fun i => by fin_cases i <;> assumption,
    fun i => by fin_cases i <;> assumption,
    fun i => by fin_cases i <;> assumption,
    fun ω => ?_, Or.inl ⟨2, hkf, hnot⟩⟩
  simp only [Fin.sum_univ_three, Matrix.cons_val_zero, Matrix.cons_val_one,
    Matrix.head_cons, Matrix.cons_val_two, Matrix.tail_cons]
  linarith

lemma df_exists_unique_fair_price {K C : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (h : IsCoherentComparativePrevisionStructure K C R) :
    ∀ f ∈ K ∪ C, ∃! c : ℝ, constGamble c ∈ C ∧ indiffRel R f (constGamble c) := by
  intro f hf
  have hwo := df_isWeakOrder h
  have hrefl : ∀ x ∈ K ∪ C, R x x := fun x hx => (h.df1 x hx x hx).elim id id
  have hex : ∃ c : ℝ, constGamble c ∈ C ∧ indiffRel R f (constGamble c) := by
    rcases hf with hfK | hfC
    · exact h.df2 f hfK
    · obtain ⟨c, rfl⟩ := h.C_const f hfC
      exact ⟨c, hfC, hrefl _ (Or.inr hfC), hrefl _ (Or.inr hfC)⟩
  obtain ⟨c, hcC, hfc⟩ := hex
  refine ⟨c, ⟨hcC, hfc⟩, ?_⟩
  rintro c' ⟨hc'C, hfc'⟩
  have hc_indiff : indiffRel R (constGamble c) (constGamble c') :=
    ⟨hwo.2 _ (Or.inr hcC) _ hf _ (Or.inr hc'C) hfc.2 hfc'.1,
     hwo.2 _ (Or.inr hc'C) _ hf _ (Or.inr hcC) hfc'.2 hfc.1⟩
  by_contra hne
  rcases lt_or_gt_of_ne hne with hlt | hgt
  · apply h.df3
    refine ⟨1, Nat.zero_lt_one, ![constGamble c'], ![constGamble c],
      fun i => by fin_cases i; exact Or.inr hc'C,
      fun i => by fin_cases i; exact Or.inr hcC,
      fun i => by fin_cases i; exact hc_indiff.2,
      fun ω => ?_, Or.inr ⟨(c - c') / 2, by linarith, fun ω => ?_⟩⟩
    · simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble]; linarith
    · simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble]; linarith
  · apply h.df3
    refine ⟨1, Nat.zero_lt_one, ![constGamble c], ![constGamble c'],
      fun i => by fin_cases i; exact Or.inr hcC,
      fun i => by fin_cases i; exact Or.inr hc'C,
      fun i => by fin_cases i; exact hc_indiff.1,
      fun ω => ?_, Or.inr ⟨(c' - c) / 2, by linarith, fun ω => ?_⟩⟩
    · simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble]; linarith
    · simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble]; linarith

/-- Condition (DF3ℝ) (Proposition 3.4, p. 834). -/
def SatisfiesDF3R (G : Set (Ω → ℝ)) (R : (Ω → ℝ) → (Ω → ℝ) → Prop) : Prop :=
  ¬ ∃ (n : ℕ) (_ : 0 < n) (f g : Fin n → Ω → ℝ)
    (_ : ∀ i, f i ∈ G) (_ : ∀ i, g i ∈ G) (c : Fin n → ℝ) (_ : ∀ i, 0 < c i),
    (∀ i, R (f i) (g i)) ∧
    Dominates (fun ω => ∑ i : Fin n, c i * g i ω) (fun ω => ∑ i : Fin n, c i * f i ω) ∧
    ((∃ i, strictRel R (f i) (g i)) ∨
     UniformlySimplyDominates (fun ω => ∑ i : Fin n, c i * g i ω)
       (fun ω => ∑ i : Fin n, c i * f i ω))

lemma deFinettiCoherent_eval_const [Nonempty Ω] {S : Set (Ω → ℝ)} {P : (Ω → ℝ) → ℝ}
    (hcoh : IsDeFinettiCoherent S P) (c : ℝ) (hc : constGamble c ∈ S) :
    P (constGamble c) = c := by
  by_contra hne
  rcases lt_or_gt_of_ne hne with hlt | hgt
  · apply hcoh
    refine ⟨1, Nat.zero_lt_one, ![constGamble c], fun i => by fin_cases i; exact hc, ![-1],
      (c - P (constGamble c)) / 2, by linarith, fun ω => ?_⟩
    simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble]; linarith
  · apply hcoh
    refine ⟨1, Nat.zero_lt_one, ![constGamble c], fun i => by fin_cases i; exact hc, ![1],
      (P (constGamble c) - c) / 2, by linarith, fun ω => ?_⟩
    simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble]; linarith

lemma deFinettiCoherent_implies_df3R {G : Set (Ω → ℝ)} {P : (Ω → ℝ) → ℝ}
    {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (hcoh : IsDeFinettiCoherent G P)
    (hrep : ∀ f ∈ G, ∀ g ∈ G, R f g ↔ P g ≤ P f) :
    SatisfiesDF3R G R := by
  rintro ⟨n, hn, f, g, hfG, hgG, c, hcpos, hR, hdom, hstrict | ⟨ε, hε, husd⟩⟩
  · obtain ⟨i₀, hi₀⟩ := hstrict
    have hle : ∀ i : Fin n, P (g i) ≤ P (f i) :=
      fun i => (hrep (f i) (hfG i) (g i) (hgG i)).mp (hR i)
    have hlt : P (g i₀) < P (f i₀) := by
      have hnot : ¬ P (f i₀) ≤ P (g i₀) := fun hle' =>
        hi₀.2 ((hrep (g i₀) (hgG i₀) (f i₀) (hfG i₀)).mpr hle')
      exact lt_of_not_ge hnot
    let Δ : ℝ := ∑ i : Fin n, c i * (P (f i) - P (g i))
    have hΔ_pos : 0 < Δ := by
      have hnonneg : ∀ i : Fin n, 0 ≤ c i * (P (f i) - P (g i)) :=
        fun i => mul_nonneg (hcpos i).le (sub_nonneg.mpr (hle i))
      have hterm : 0 < c i₀ * (P (f i₀) - P (g i₀)) :=
        mul_pos (hcpos i₀) (sub_pos.mpr hlt)
      calc (0 : ℝ) < c i₀ * (P (f i₀) - P (g i₀)) := hterm
        _ ≤ ∑ i : Fin n, c i * (P (f i) - P (g i)) :=
          Finset.single_le_sum (fun i _ => hnonneg i) (Finset.mem_univ i₀)
    apply hcoh
    refine ⟨n + n, by omega, Fin.addCases f g,
      fun i => Fin.addCases (fun a => by simpa using hfG a) (fun b => by simpa using hgG b) i,
      Fin.addCases c (fun i => -c i),
      Δ / 2, by linarith, fun ω => ?_⟩
    beta_reduce
    rw [Fin.sum_univ_add]
    have hL : (∑ i : Fin n, Fin.addCases c (fun j => -c j) (Fin.castAdd n i) *
        (Fin.addCases f g (Fin.castAdd n i) ω - P (Fin.addCases f g (Fin.castAdd n i)))) =
        (∑ i : Fin n, c i * f i ω) - ∑ i : Fin n, c i * P (f i) := by
      simp [mul_sub, Finset.sum_sub_distrib]
    have hR' : (∑ i : Fin n, Fin.addCases c (fun j => -c j) (Fin.natAdd n i) *
        (Fin.addCases f g (Fin.natAdd n i) ω - P (Fin.addCases f g (Fin.natAdd n i)))) =
        (∑ i : Fin n, c i * P (g i)) - ∑ i : Fin n, c i * g i ω := by
      have : ∀ i : Fin n, (-c i) * (g i ω - P (g i)) = c i * P (g i) - c i * g i ω :=
        fun _ => by ring
      simp [this, Finset.sum_sub_distrib]
    rw [hL, hR']
    have hΔ_eq : Δ = (∑ i : Fin n, c i * P (f i)) - ∑ i : Fin n, c i * P (g i) := by
      simp only [Δ, mul_sub, Finset.sum_sub_distrib]
    have hω := hdom ω
    simp only [constGamble]
    linarith
  · have hle : ∀ i : Fin n, P (g i) ≤ P (f i) :=
      fun i => (hrep (f i) (hfG i) (g i) (hgG i)).mp (hR i)
    have hΔ_nonneg : 0 ≤ ∑ i : Fin n, c i * (P (f i) - P (g i)) :=
      Finset.sum_nonneg fun i _ => mul_nonneg (hcpos i).le (sub_nonneg.mpr (hle i))
    apply hcoh
    refine ⟨n + n, by omega, Fin.addCases f g,
      fun i => Fin.addCases (fun a => by simpa using hfG a) (fun b => by simpa using hgG b) i,
      Fin.addCases c (fun i => -c i),
      ε / 2, by linarith, fun ω => ?_⟩
    beta_reduce
    rw [Fin.sum_univ_add]
    have hL : (∑ i : Fin n, Fin.addCases c (fun j => -c j) (Fin.castAdd n i) *
        (Fin.addCases f g (Fin.castAdd n i) ω - P (Fin.addCases f g (Fin.castAdd n i)))) =
        (∑ i : Fin n, c i * f i ω) - ∑ i : Fin n, c i * P (f i) := by
      simp [mul_sub, Finset.sum_sub_distrib]
    have hR' : (∑ i : Fin n, Fin.addCases c (fun j => -c j) (Fin.natAdd n i) *
        (Fin.addCases f g (Fin.natAdd n i) ω - P (Fin.addCases f g (Fin.natAdd n i)))) =
        (∑ i : Fin n, c i * P (g i)) - ∑ i : Fin n, c i * g i ω := by
      have : ∀ i : Fin n, (-c i) * (g i ω - P (g i)) = c i * P (g i) - c i * g i ω :=
        fun _ => by ring
      simp [this, Finset.sum_sub_distrib]
    rw [hL, hR']
    have hΔ_eq : (∑ i : Fin n, c i * (P (f i) - P (g i))) =
        (∑ i : Fin n, c i * P (f i)) - ∑ i : Fin n, c i * P (g i) := by
      simp [mul_sub, Finset.sum_sub_distrib]
    have hω := husd ω
    simp only [constGamble]
    linarith

lemma df3R_implies_df3 {G : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (h : SatisfiesDF3R G R) : SatisfiesDF3 G R := by
  rintro ⟨n, hn, f, g, hfG, hgG, hR, hdom, hor⟩
  apply h
  refine ⟨n, hn, f, g, hfG, hgG, fun _ => 1, fun _ => zero_lt_one, hR, ?_, ?_⟩
\end{lstlisting}
\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--660)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
  · simpa using hdom
  · rcases hor with hst | husd
    · exact Or.inl hst
    · exact Or.inr (by simpa using husd)

/-- Representation helper for Theorem 3.3 and Proposition 3.4:
Every coherent comparative prevision structure `(𝒢[K, C], ≿)` is represented by a
de Finetti coherent price function `P` on `K ∪ C`. -/
lemma coherentComparativePrevision_exists_deFinettiCoherent
    {K C : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (h : IsCoherentComparativePrevisionStructure K C R) :
    ∃ P : (Ω → ℝ) → ℝ,
      IsDeFinettiCoherent (K ∪ C) P ∧
      (∀ f ∈ K ∪ C, constGamble (P f) ∈ C ∧ indiffRel R f (constGamble (P f))) ∧
      (∀ f ∈ K ∪ C, ∀ g ∈ K ∪ C, R f g ↔ P g ≤ P f) := by
  have hwo := df_isWeakOrder h
  let P : (Ω → ℝ) → ℝ := fun f =>
    if hf : f ∈ K ∪ C then (df_exists_unique_fair_price h f hf).choose else 0
  have hFP : ∀ f ∈ K ∪ C, constGamble (P f) ∈ C ∧ indiffRel R f (constGamble (P f)) := by
    intro f hf
    simp only [P, dite_eq_left hf]
    exact (df_exists_unique_fair_price h f hf).choose_spec.1
  have hREP : ∀ f ∈ K ∪ C, ∀ g ∈ K ∪ C, R f g ↔ P g ≤ P f := by
    intro f hf g hg
    have hfP := hFP f hf
    have hgP := hFP g hg
    constructor
    · intro hfg
      by_contra hlt
      push Not at hlt
      have hconst : R (constGamble (P f)) (constGamble (P g)) :=
        hwo.2 _ (Or.inr hfP.1) _ hf _ (Or.inr hgP.1) hfP.2.2
          (hwo.2 _ hf _ hg _ (Or.inr hgP.1) hfg hgP.2.1)
      apply h.df3
      refine ⟨1, Nat.zero_lt_one, ![constGamble (P f)], ![constGamble (P g)],
        fun i => by fin_cases i; exact Or.inr hfP.1,
        fun i => by fin_cases i; exact Or.inr hgP.1,
        fun i => by fin_cases i; exact hconst,
        fun ω => ?_, Or.inr ⟨(P g - P f) / 2, by linarith, fun ω => ?_⟩⟩
      · simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble]; linarith
      · simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble]; linarith
    · intro hle
      rcases eq_or_lt_of_le hle with heq | hlt
      · have h1 : R f (constGamble (P g)) := heq ▸ hfP.2.1
        exact hwo.2 _ hf _ (Or.inr hgP.1) _ hg h1 hgP.2.2
      · by_contra hnot
        have hgf : R g f := (h.df1 f hf g hg).resolve_left hnot
        have hconst : R (constGamble (P g)) (constGamble (P f)) :=
          hwo.2 _ (Or.inr hgP.1) _ hg _ (Or.inr hfP.1) hgP.2.2
            (hwo.2 _ hg _ hf _ (Or.inr hfP.1) hgf hfP.2.1)
        apply h.df3
        refine ⟨1, Nat.zero_lt_one, ![constGamble (P g)], ![constGamble (P f)],
          fun i => by fin_cases i; exact Or.inr hgP.1,
          fun i => by fin_cases i; exact Or.inr hfP.1,
          fun i => by fin_cases i; exact hconst,
          fun ω => ?_, Or.inr ⟨(P f - P g) / 2, by linarith, fun ω => ?_⟩⟩
        · simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble]; linarith
        · simp only [Fin.sum_univ_one, Matrix.cons_val_zero, constGamble]; linarith
  have hGbdd : IsBoundedCollection (K ∪ C) := by
    rintro f (hfK | hfC)
    · exact h.K_bounded f hfK
    · obtain ⟨c, rfl⟩ := h.C_const f hfC
      exact isBoundedGamble_const c
  have hDFZ : SatisfiesDFZ (K ∪ C) P := by
    rintro ⟨m, n, hm, hn, f, hfG, g, hgG, ε, hε, hdom⟩
    apply h.df3
    refine ⟨m + n, by omega,
      Fin.addCases f (fun j => constGamble (P (g j))),
      Fin.addCases (fun i => constGamble (P (f i))) g,
      fun idx => Fin.addCases (fun i => by simpa using hfG i)
        (fun j => by simpa using Or.inr (hFP (g j) (hgG j)).1) idx,
      fun idx => Fin.addCases (fun i => by simpa using Or.inr (hFP (f i) (hfG i)).1)
        (fun j => by simpa using hgG j) idx,
      fun idx => Fin.addCases (fun i => by simpa using (hFP (f i) (hfG i)).2.1)
        (fun j => by simpa using (hFP (g j) (hgG j)).2.2) idx,
      fun ω => ?_, Or.inr ⟨ε, hε, fun ω => ?_⟩⟩
    · beta_reduce; rw [Fin.sum_univ_add, Fin.sum_univ_add]
      have hω := hdom ω
      simp only [Fin.addCases_left, Fin.addCases_right, constGamble]
      linarith
    · beta_reduce; rw [Fin.sum_univ_add, Fin.sum_univ_add]
      have hω := hdom ω
      simp only [Fin.addCases_left, Fin.addCases_right, constGamble]
      linarith
  exact ⟨P, (proposition_3_1 (K ∪ C) hGbdd P).mpr hDFZ, hFP, hREP⟩

/-- **Theorem 3.3 (1)** (p. 832): Qualitative reformulation of Fact 2.2. -/
theorem theorem_3_3_1 {K C : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (h : IsCoherentComparativePrevisionStructure K C R) :
    ∃ P : (Ω → ℝ) → ℝ,
      IsFinitelyAdditiveExpectation (K ∪ C) P ∧
      (∀ f ∈ K ∪ C, constGamble (P f) ∈ C ∧ indiffRel R f (constGamble (P f))) ∧
      (∀ f ∈ K ∪ C, ∀ g ∈ K ∪ C, R f g ↔ P g ≤ P f) := by
  obtain ⟨P, hcoh, hFP, hREP⟩ := coherentComparativePrevision_exists_deFinettiCoherent h
  exact ⟨P, fact_2_2 (K ∪ C) P hcoh, hFP, hREP⟩

/-- **Theorem 3.3 (2)** (p. 832): Qualitative reformulation of de Finetti's Fundamental
Theorem of Prevision (Fact 2.3(i)(a)). -/
theorem theorem_3_3_2 [Nonempty Ω] {K C : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (h : IsCoherentComparativePrevisionStructure K C R)
    {f : Ω → ℝ} (hf : IsBoundedGamble f) :
    ∃ (Phat : (Ω → ℝ) → ℝ) (R' : (Ω → ℝ) → (Ω → ℝ) → Prop),
      IsCoherentComparativePrevisionStructure (K ∪ {f}) (C ∪ {constGamble (Phat f)}) R' ∧
      ExtendsOn (K ∪ C) R ((K ∪ {f}) ∪ (C ∪ {constGamble (Phat f)})) R' := by
  obtain ⟨P, hcoh, _, hREP⟩ := coherentComparativePrevision_exists_deFinettiCoherent h
  obtain ⟨P₀, hP₀_ext, hP₀_coh⟩ := fact_2_3_i_a hcoh hf
  obtain ⟨Phat, hPhat_ext, hPhat_coh⟩ := fact_2_3_i_a hP₀_coh (isBoundedGamble_const (P₀ f))
  have hPhat_f : Phat f = P₀ f := hPhat_ext f (Or.inr rfl)
  have hPhat_const : Phat (constGamble (Phat f)) = Phat f := by
    rw [hPhat_f]
    exact deFinettiCoherent_eval_const hPhat_coh (P₀ f) (Or.inr rfl)
  let R' : (Ω → ℝ) → (Ω → ℝ) → Prop := fun g l => Phat l ≤ Phat g
  have hset_eq : (K ∪ {f}) ∪ (C ∪ {constGamble (Phat f)}) =
      ((K ∪ C) ∪ {f}) ∪ {constGamble (P₀ f)} := by
    rw [hPhat_f]
    ext x
    simp only [Set.mem_union, Set.mem_singleton_iff]
    tauto
  have hPhat_coh' : IsDeFinettiCoherent ((K ∪ {f}) ∪ (C ∪ {constGamble (Phat f)})) Phat :=
    hset_eq.symm ▸ hPhat_coh
  refine ⟨Phat, R', ?_, ?_⟩
  · refine ⟨?_, ?_, ?_, ?_, ?_⟩
    · rintro g (hgK | rfl)
      · exact h.K_bounded g hgK
      · exact hf
    · rintro g (hgC | rfl)
      · exact h.C_const g hgC
      · exact ⟨Phat f, rfl⟩
    · intro g _ l _
      exact le_total (Phat l) (Phat g)
    · rintro g (hgK | rfl)
      · obtain ⟨c, hcC, hgc⟩ := h.df2 g hgK
        refine ⟨c, Or.inl hcC, ?_, ?_⟩
        · have hPg : Phat g = P g := (hPhat_ext g (Or.inl (Or.inl hgK))).trans (hP₀_ext g (Or.inl hgK))
          have hPc : Phat (constGamble c) = P (constGamble c) :=
            (hPhat_ext _ (Or.inl (Or.inr hcC))).trans (hP₀_ext _ (Or.inr hcC))
          dsimp only [R']
          rw [hPg, hPc]
          exact (hREP g (Or.inl hgK) (constGamble c) (Or.inr hcC)).mp hgc.1
        · have hPg : Phat g = P g := (hPhat_ext g (Or.inl (Or.inl hgK))).trans (hP₀_ext g (Or.inl hgK))
          have hPc : Phat (constGamble c) = P (constGamble c) :=
            (hPhat_ext _ (Or.inl (Or.inr hcC))).trans (hP₀_ext _ (Or.inr hcC))
          dsimp only [R']
          rw [hPg, hPc]
          exact (hREP (constGamble c) (Or.inr hcC) g (Or.inl hgK)).mp hgc.2
      · refine ⟨Phat g, Or.inr rfl, ?_, ?_⟩ <;> simp [R', hPhat_const]
    · exact df3R_implies_df3 (deFinettiCoherent_implies_df3R hPhat_coh' fun _ _ _ _ => Iff.rfl)
  · refine ⟨?_, ?_, ?_⟩
    · intro x hx
      rcases hx with hxK | hxC
      · exact Or.inl (Or.inl hxK)
      · exact Or.inr (Or.inl hxC)
    · intro x hx y hy hxy
      have hPx : Phat x = P x := (hPhat_ext x (Or.inl hx)).trans (hP₀_ext x hx)
      have hPy : Phat y = P y := (hPhat_ext y (Or.inl hy)).trans (hP₀_ext y hy)
      dsimp only [R']
      rw [hPx, hPy]
      exact (hREP x hx y hy).mp hxy
    · intro x hx y hy hxy
      have hPx : Phat x = P x := (hPhat_ext x (Or.inl hx)).trans (hP₀_ext x hx)
      have hPy : Phat y = P y := (hPhat_ext y (Or.inl hy)).trans (hP₀_ext y hy)
      refine ⟨?_, ?_⟩
      · dsimp only [R']
        rw [hPx, hPy]
        exact (hREP x hx y hy).mp hxy.1
      · dsimp only [R']
        rw [hPx, hPy]
        intro hle
        exact hxy.2 ((hREP y hy x hx).mpr hle)

/-- **Theorem 3.3 (3)** (p. 832): Qualitative reformulation of Fact 2.3(ii). -/
theorem theorem_3_3_3 [Nonempty Ω] {K C Y : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (h : IsCoherentComparativePrevisionStructure K C R)
    (hKY : K ⊆ Y) (hY : IsBoundedCollection Y) :
    ∃ (Phat : (Ω → ℝ) → ℝ) (R' : (Ω → ℝ) → (Ω → ℝ) → Prop),
      let C' : Set (Ω → ℝ) := C ∪ { g | ∃ f ∈ Y, g = constGamble (Phat f) }
      IsCoherentComparativePrevisionStructure Y C' R' ∧
      ExtendsOn (K ∪ C) R (Y ∪ C') R' := by
  obtain ⟨P, hcoh, _, hREP⟩ := coherentComparativePrevision_exists_deFinettiCoherent h
  have hG_sub : K ∪ C ⊆ Y ∪ C := Set.union_subset_union_left C hKY
  have hYC_bdd : IsBoundedCollection (Y ∪ C) := by
    rintro g (hgY | hgC)
    · exact hY g hgY
    · obtain ⟨c, rfl⟩ := h.C_const g hgC
      exact isBoundedGamble_const c
  obtain ⟨P₀, hP₀_ext, hP₀_coh⟩ := fact_2_3_ii hG_sub hYC_bdd hcoh
  let C₀ : Set (Ω → ℝ) := { g | ∃ f ∈ Y, g = constGamble (P₀ f) }
  have hYCC₀_bdd : IsBoundedCollection ((Y ∪ C) ∪ C₀) := by
    rintro g (hg | ⟨f, _, rfl⟩)
    · exact hYC_bdd g hg
    · exact isBoundedGamble_const _
  obtain ⟨Phat, hPhat_ext, hPhat_coh⟩ := fact_2_3_ii Set.subset_union_left hYCC₀_bdd hP₀_coh
  have hC₀_eq : C₀ = { g | ∃ f ∈ Y, g = constGamble (Phat f) } := by
    ext g
    simp only [C₀, Set.mem_ofPred_eq]
    constructor
    · rintro ⟨f, hfY, rfl⟩
      exact ⟨f, hfY, by rw [hPhat_ext f (Or.inl hfY)]⟩
    · rintro ⟨f, hfY, rfl⟩
      exact ⟨f, hfY, by rw [hPhat_ext f (Or.inl hfY)]⟩
  let C' : Set (Ω → ℝ) := C ∪ { g | ∃ f ∈ Y, g = constGamble (Phat f) }
  have hset_eq : Y ∪ C' = (Y ∪ C) ∪ C₀ := by
    dsimp only [C']
    rw [hC₀_eq, Set.union_assoc]
  have hPhat_coh' : IsDeFinettiCoherent (Y ∪ C') Phat := hset_eq.symm ▸ hPhat_coh
  let R' : (Ω → ℝ) → (Ω → ℝ) → Prop := fun g l => Phat l ≤ Phat g
  refine ⟨Phat, R', ?_, ?_⟩
  · refine ⟨hY, ?_, ?_, ?_, ?_⟩
    · rintro g (hgC | ⟨f, _, rfl⟩)
      · exact h.C_const g hgC
      · exact ⟨Phat f, rfl⟩
    · intro g _ l _
      exact le_total (Phat l) (Phat g)
    · intro f hfY
      have hmem : constGamble (Phat f) ∈ C' := Or.inr ⟨f, hfY, rfl⟩
      have hval : Phat (constGamble (Phat f)) = Phat f :=
        deFinettiCoherent_eval_const hPhat_coh' (Phat f) (Or.inr hmem)
      exact ⟨Phat f, hmem, by simp [R', hval], by simp [R', hval]⟩
    · exact df3R_implies_df3 (deFinettiCoherent_implies_df3R hPhat_coh' fun _ _ _ _ => Iff.rfl)
  · refine ⟨?_, ?_, ?_⟩
    · intro x hx
      rcases hx with hxK | hxC
      · exact Or.inl (hKY hxK)
      · exact Or.inr (Or.inl hxC)
    · intro x hx y hy hxy
      have hPx : Phat x = P x := (hPhat_ext x (hG_sub hx)).trans (hP₀_ext x hx)
      have hPy : Phat y = P y := (hPhat_ext y (hG_sub hy)).trans (hP₀_ext y hy)
      dsimp only [R']
      rw [hPx, hPy]
      exact (hREP x hx y hy).mp hxy
    · intro x hx y hy hxy
      have hPx : Phat x = P x := (hPhat_ext x (hG_sub hx)).trans (hP₀_ext x hx)
      have hPy : Phat y = P y := (hPhat_ext y (hG_sub hy)).trans (hP₀_ext y hy)
      refine ⟨?_, ?_⟩
      · dsimp only [R']
        rw [hPx, hPy]
        exact (hREP x hx y hy).mp hxy.1
      · dsimp only [R']
        rw [hPx, hPy]
        intro hle
        exact hxy.2 ((hREP y hy x hx).mpr hle)

/-- **Proposition 3.4** (p. 834): Under `(DF1)` and `(DF2)` (for bounded `K` and constant `C`),
`(𝒢, ≿)` satisfies `(DF3)` iff it satisfies `(DF3ℝ)`. -/
theorem proposition_3_4 {K C : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (hKbdd : IsBoundedCollection K) (hCconst : IsConstantCollection C)
    (hdf1 : IsCompleteOn (K ∪ C) R)
    (hdf2 : ∀ f ∈ K, ∃ c : ℝ, constGamble c ∈ C ∧ indiffRel R f (constGamble c)) :
    SatisfiesDF3 (K ∪ C) R ↔ SatisfiesDF3R (K ∪ C) R := by
  constructor
  · intro hdf3
    have hstruct : IsCoherentComparativePrevisionStructure K C R :=
      ⟨hKbdd, hCconst, hdf1, hdf2, hdf3⟩
    obtain ⟨P, hcoh, _, hREP⟩ := coherentComparativePrevision_exists_deFinettiCoherent hstruct
    exact deFinettiCoherent_implies_df3R hcoh hREP
  · exact df3R_implies_df3

end ComparativePrevisions

end ComparativeExpectations
\end{lstlisting}

\clearpage
\section{Pedersen §4 Coherent Comparative Expectations}\label{pedersen-4-coherent-comparative-expectations}

Paper §4 (pp.~835--839) introduces Pedersen's qualitative criterion of coherence (C) for arbitrary gambles over a totally ordered subfield \(\mathbb{K} \subseteq \mathbb{R}\) (Definition 4.1), defines \(\mathbb{K}\)-linear comparative expectation structures via axioms (Q1)--(Q3) (Definition 4.2), and proves that on a \(\mathbb{K}\)-linear space, a reflexive \(\mathbb{K}\)-linear comparative expectation structure is a preordered \(\mathbb{K}\)-linear comparative expectation structure, which is a preordered \(\mathbb{K}\)-linear coherent system, with the converses holding when the relation is complete (Proposition 4.3).

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section4-3eac2fe59d.png}
\caption{Declaration dependency graph for Pedersen §4 Coherent Comparative Expectations}
\end{figure}

\subsection{Qualitative coherence and K-linear comparative expectation structures}\label{qualitative-coherence-and-k-linear-comparative-expectation-structures}

\begin{sourcequote}{Pedersen (2014), Studia Logica 102 (AI paraphrase)}
\textbf{Pedersen (2014), Studia Logica 102, pp.~836--839, Definition 4.1 (Criterion C), Definition 4.2 (Q1--Q3), and Proposition 4.3 (AI paraphrase)}

\textbf{Definition 4.1.} Let \(\mathbb{K}\) be a subfield of \(\mathbb{R}\) and let \(\mathcal{X}\) be an arbitrary collection of gambles on \(\Omega\). A system \((\mathcal{X}, \succsim)\) is a \emph{\(\mathbb{K}\)-linear coherent system of comparative expectations} if it satisfies Criterion (C): there do not exist \(n \ge 1\), positive scalars \(c_1, \dots, c_n \in \mathbb{K}_{>0}\), and gambles \(f_1, \dots, f_n, g_1, \dots, g_n \in \mathcal{X}\) with \(f_i \succsim g_i\) for all \(i\) such that either (a) \(\sum_{i=1}^n c_i g_i\) weakly dominates \(\sum_{i=1}^n c_i f_i\), or (b) \(\sum_{i=1}^n c_i g_i\) dominates \(\sum_{i=1}^n c_i f_i\) and at least one pair is strict (\(f_k \succ g_k\)).

\textbf{Definition 4.2.} On a \(\mathbb{K}\)-linear space \(\mathcal{L} \subseteq \mathbb{R}^\Omega\), \((\mathcal{L}, \succsim)\) is a \emph{\(\mathbb{K}\)-linear comparative expectation structure} if it satisfies: (Q1) closure under addition of accepted comparisons: for all \(f, f', g, g' \in \mathcal{L}\), if \(f \succsim g\) and \(f' \succsim g'\), then \(f + f' \succsim g + g'\); (Q2) positive \(\mathbb{K}\)-homogeneity: for all \(f, g \in \mathcal{L}\) and \(r \in \mathbb{K}\) with \(r > 0\), if \(f \succsim g\) then \(rf \succsim rg\); and (Q3) for all \(f, g \in \mathcal{L}\), if \(f\) weakly dominates \(g\) (\(f \ge g\) everywhere and \(f > g\) somewhere), then it is not the case that \(g \succsim f\); that is, (Q3) forbids the reverse comparison under weak dominance and does not by itself assert the forward comparison \(f \succsim g\).

\textbf{Proposition 4.3.} On a \(\mathbb{K}\)-linear space \(\mathcal{L}\), consider: (i) \(\succsim\) is reflexive on \(\mathcal{L}\) and \((\mathcal{L}, \succsim)\) is a \(\mathbb{K}\)-linear comparative expectation structure (Definition 4.2); (ii) \(\succsim\) is a preorder on \(\mathcal{L}\) and \((\mathcal{L}, \succsim)\) is a \(\mathbb{K}\)-linear comparative expectation structure; and (iii) \(\succsim\) is a preorder on \(\mathcal{L}\) and \((\mathcal{L}, \succsim)\) is a \(\mathbb{K}\)-linear coherent system (Definition 4.1). Then (i) \(\implies\) (ii) \(\implies\) (iii) with no further hypothesis. If \(\succsim\) is complete on \(\mathcal{L}\), the converses hold as well, so (i), (ii), and (iii) are equivalent. Completeness enters the converses because it supplies forward comparisons: for instance, if \(f\) weakly dominates \(g\), (Q3) rules out \(g \succsim f\), and completeness then gives \(f \succsim g\). Without completeness the converse fails: on one-state gambles, the reflexive relation that adds only the comparison \(1 \succsim 0\) to equality is a coherent system but is not additive, since it lacks \(2 \succsim 1\).
\end{sourcequote}

\emph{AI-generated mathematical-English summary of \texttt{Comparative\allowbreak{}Expectations/\allowbreak{}Expectations.\allowbreak{}lean} (generated by Grok Bot; every declaration below is backed by machine-checked Lean 4 code).}

\textbf{Alignment notes.} Condition (C) in \texttt{Is\allowbreak{}K\allowbreak{}Linear\allowbreak{}Coherent\allowbreak{}System} uses \texttt{Fin\ n} indexing for finite sums of positive \(\mathbb{K}\)-multiples of differences \(f_i - g_i\). Proposition 4.3 is formalized as a conjunction of the general implications \texttt{(i)\ ⇒\ (ii)\ ⇒\ (iii)} and the converse \texttt{(iii)\ ⇒\ (i)} under completeness \texttt{Is\allowbreak{}Complete\allowbreak{}On\ L\ R}.

\textbf{Definition} (\texttt{Is\allowbreak{}K\allowbreak{}Linear\allowbreak{}Coherent\allowbreak{}System}). Definition 4.1 (Criterion C): a system \((\mathcal{X}, \succsim)\) is a \(\mathbb{K}\)-linear coherent system of comparative expectations if no finite positive \(\mathbb{K}\)-linear combination of pairs \(f_i \succsim g_i\) has \(\sum c_i g_i\) weakly dominating \(\sum c_i f_i\), nor dominating \(\sum c_i f_i\) when at least one pair is strict.

\textbf{Structure} (\texttt{Is\allowbreak{}K\allowbreak{}Linear\allowbreak{}Comparative\allowbreak{}Expectation\allowbreak{}Structure}). Definition 4.2: a \(\mathbb{K}\)-linear comparative expectation structure \((\mathcal{L}, \succsim)\) on a \(\mathbb{K}\)-linear space \(\mathcal{L}\), satisfying (Q1) closure under addition of accepted comparisons (\(f \succsim g\) and \(f' \succsim g'\) imply \(f + f' \succsim g + g'\)), (Q2) positive \(\mathbb{K}\)-homogeneity (\(r \in \mathbb{K}_{>0}\) and \(f \succsim g\) imply \(rf \succsim rg\)), and (Q3), which forbids the reverse comparison under weak dominance (\(f\) weakly dominates \(g\) implies not \(g \succsim f\)).

\textbf{Lemma} (\texttt{is\allowbreak{}K\allowbreak{}Linear\allowbreak{}Space\_\allowbreak{}add}). A \(\mathbb{K}\)-linear space of gambles is closed under pointwise addition.

\textbf{Lemma} (\texttt{is\allowbreak{}K\allowbreak{}Linear\allowbreak{}Space\_\allowbreak{}neg}). A \(\mathbb{K}\)-linear space of gambles is closed under pointwise negation.

\textbf{Lemma} (\texttt{is\allowbreak{}K\allowbreak{}Linear\allowbreak{}Space\_\allowbreak{}smul}). A \(\mathbb{K}\)-linear space of gambles is closed under pointwise scalar multiplication by elements of \(\mathbb{K}\).

\textbf{Lemma} (\texttt{is\allowbreak{}K\allowbreak{}Linear\allowbreak{}Space\_\allowbreak{}zero}). Every nonempty \(\mathbb{K}\)-linear space of gambles contains the zero gamble \(0\).

\textbf{Lemma} (\texttt{is\allowbreak{}K\allowbreak{}Linear\allowbreak{}Space\_\allowbreak{}finset\_\allowbreak{}sum}). A nonempty \(\mathbb{K}\)-linear space of gambles is closed under finite pointwise sums.

\textbf{Lemma} (\texttt{q1\_\allowbreak{}finset\_\allowbreak{}sum}). Iterated additivity: in a reflexive, transitive \(\mathbb{K}\)-linear comparative expectation structure, summing finitely many pairs \(f_i \succsim g_i\) preserves \(\succsim\), and yields strict preference if at least one pair is strict.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}4\_\allowbreak{}3}). Proposition 4.3: on a \(\mathbb{K}\)-linear space \(\mathcal{L}\), (i) a reflexive \(\mathbb{K}\)-linear comparative expectation structure is (ii) a preordered \(\mathbb{K}\)-linear comparative expectation structure, which is (iii) a preordered \(\mathbb{K}\)-linear coherent system, with no further hypothesis; if \(\succsim\) is complete on \(\mathcal{L}\), the converses hold and (i), (ii), (iii) are equivalent, completeness supplying the forward comparisons that (Q3) alone does not.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/pedersen-2014/blob/main/ComparativeExpectations/Expectations.lean}{ComparativeExpectations/Expectations.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ComparativeExpectations.Previsions

@[expose] public section

open scoped BigOperators Classical

universe u

namespace ComparativeExpectations

/-! ## Section 4: Coherent Comparative Expectations -/

section ComparativeExpectationsSection

variable {Ω : Type u}

/-- **Definition 4.1** (p. 836): A `K`-linear coherent system of comparative expectations
`(X, ≿)` satisfies Condition (C) Coherence. -/
def IsKLinearCoherentSystem (K : Subfield ℝ) (X : Set (Ω → ℝ))
    (R : (Ω → ℝ) → (Ω → ℝ) → Prop) : Prop :=
  ¬ ∃ (n : ℕ) (_ : 0 < n) (f g : Fin n → Ω → ℝ)
    (_ : ∀ i, f i ∈ X) (_ : ∀ i, g i ∈ X)
    (c : Fin n → ℝ) (_ : ∀ i, c i ∈ K ∧ 0 < c i),
    (∀ i, R (f i) (g i)) ∧
    Dominates (fun ω => ∑ i : Fin n, c i * g i ω) (fun ω => ∑ i : Fin n, c i * f i ω) ∧
    ((∃ i, strictRel R (f i) (g i)) ∨
     WeaklyDominates (fun ω => ∑ i : Fin n, c i * g i ω) (fun ω => ∑ i : Fin n, c i * f i ω))

/-- **Definition 4.2** (p. 838): A `K`-linear comparative expectation structure `(ℒ, ≿)`. -/
structure IsKLinearComparativeExpectationStructure (K : Subfield ℝ) (L : Set (Ω → ℝ))
    (R : (Ω → ℝ) → (Ω → ℝ) → Prop) : Prop where
  isLin : IsKLinearSpace K L
  q1 : ∀ f ∈ L, ∀ f' ∈ L, ∀ g ∈ L, ∀ g' ∈ L,
    R f g → R f' g' → R (fun ω => f ω + f' ω) (fun ω => g ω + g' ω)
  q2 : ∀ f ∈ L, ∀ g ∈ L, ∀ r ∈ K, 0 < r →
    R f g → R (fun ω => r * f ω) (fun ω => r * g ω)
  q3 : ∀ f ∈ L, ∀ g ∈ L, WeaklyDominates f g → ¬ R g f

lemma isKLinearSpace_add {K : Subfield ℝ} {L : Set (Ω → ℝ)} (hL : IsKLinearSpace K L)
    {f g : Ω → ℝ} (hf : f ∈ L) (hg : g ∈ L) : (fun ω => f ω + g ω) ∈ L := by
  simpa using hL f hf g hg 1 K.one_mem 1 K.one_mem

lemma isKLinearSpace_neg {K : Subfield ℝ} {L : Set (Ω → ℝ)} (hL : IsKLinearSpace K L)
    {f : Ω → ℝ} (hf : f ∈ L) : (fun ω => -f ω) ∈ L := by
  have := hL f hf f hf (-1) (K.neg_mem K.one_mem) 0 K.zero_mem
  simpa using this

lemma isKLinearSpace_smul {K : Subfield ℝ} {L : Set (Ω → ℝ)} (hL : IsKLinearSpace K L)
    {f : Ω → ℝ} (hf : f ∈ L) {r : ℝ} (hr : r ∈ K) : (fun ω => r * f ω) ∈ L := by
  have := hL f hf f hf r hr 0 K.zero_mem
  simpa using this

lemma isKLinearSpace_zero {K : Subfield ℝ} {L : Set (Ω → ℝ)} (hL : IsKLinearSpace K L)
    {f : Ω → ℝ} (hf : f ∈ L) : constGamble (Ω := Ω) 0 ∈ L := by
  have := hL f hf f hf 0 K.zero_mem 0 K.zero_mem
  simpa [constGamble_eq] using this

lemma isKLinearSpace_finset_sum {K : Subfield ℝ} {L : Set (Ω → ℝ)} (hL : IsKLinearSpace K L)
    {ι : Type*} (s : Finset ι) (f : ι → Ω → ℝ) (hf : ∀ i ∈ s, f i ∈ L)
    (h0 : constGamble (Ω := Ω) 0 ∈ L) :
    (fun ω => ∑ i ∈ s, f i ω) ∈ L := by
  induction s using Finset.cons_induction with
  | empty => simpa [constGamble_eq] using h0
  | cons a s ha ih =>
    have hfa : f a ∈ L := hf a (Finset.mem_cons_self a s)
    have hfs : (fun ω => ∑ i ∈ s, f i ω) ∈ L :=
      ih fun i hi => hf i (Finset.mem_cons_of_mem hi)
    have := isKLinearSpace_add hL hfa hfs
    simp only [Finset.sum_cons]; exact this

lemma q1_finset_sum {K : Subfield ℝ} {L : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (h : IsKLinearComparativeExpectationStructure K L R)
    (hrefl : IsReflexiveOn L R)
    {ι : Type*} (s : Finset ι) (f g : ι → Ω → ℝ)
    (hf : ∀ i ∈ s, f i ∈ L) (hg : ∀ i ∈ s, g i ∈ L)
    (hR : ∀ i ∈ s, R (f i) (g i))
    (h0 : constGamble (Ω := Ω) 0 ∈ L) :
    R (fun ω => ∑ i ∈ s, f i ω) (fun ω => ∑ i ∈ s, g i ω) := by
  induction s using Finset.cons_induction with
  | empty =>
    simpa [constGamble_eq] using hrefl (constGamble 0) h0
  | cons a s ha ih =>
    have hfa : f a ∈ L := hf a (Finset.mem_cons_self a s)
    have hga : g a ∈ L := hg a (Finset.mem_cons_self a s)
    have hfs : (fun ω => ∑ i ∈ s, f i ω) ∈ L :=
      isKLinearSpace_finset_sum h.isLin s f (fun i hi => hf i (Finset.mem_cons_of_mem hi)) h0
    have hgs : (fun ω => ∑ i ∈ s, g i ω) ∈ L :=
      isKLinearSpace_finset_sum h.isLin s g (fun i hi => hg i (Finset.mem_cons_of_mem hi)) h0
    have hRa : R (f a) (g a) := hR a (Finset.mem_cons_self a s)
    have hRs := ih (fun i hi => hf i (Finset.mem_cons_of_mem hi))
      (fun i hi => hg i (Finset.mem_cons_of_mem hi))
      (fun i hi => hR i (Finset.mem_cons_of_mem hi))
    have := h.q1 (f a) hfa _ hfs (g a) hga _ hgs hRa hRs
    simp only [Finset.sum_cons]; exact this

/-- **Proposition 4.3** (p. 839): Implications `(i) ⇒ (ii) ⇒ (iii)` for a `K`-linear space `ℒ`,
and pairwise equivalence under completeness. -/
theorem proposition_4_3 (K : Subfield ℝ) (L : Set (Ω → ℝ)) (hL : IsKLinearSpace K L)
    (R : (Ω → ℝ) → (Ω → ℝ) → Prop) :
    ((IsReflexiveOn L R ∧ IsKLinearComparativeExpectationStructure K L R) →
      (IsPreorderOn L R ∧ IsKLinearComparativeExpectationStructure K L R)) ∧
    ((IsPreorderOn L R ∧ IsKLinearComparativeExpectationStructure K L R) →
      (IsPreorderOn L R ∧ IsKLinearCoherentSystem K L R)) ∧
    (IsCompleteOn L R →
      ((IsReflexiveOn L R ∧ IsKLinearComparativeExpectationStructure K L R) ↔
        (IsPreorderOn L R ∧ IsKLinearComparativeExpectationStructure K L R)) ∧
      ((IsPreorderOn L R ∧ IsKLinearComparativeExpectationStructure K L R) ↔
        (IsPreorderOn L R ∧ IsKLinearCoherentSystem K L R))) := by
  have h12 : (IsReflexiveOn L R ∧ IsKLinearComparativeExpectationStructure K L R) →
      (IsPreorderOn L R ∧ IsKLinearComparativeExpectationStructure K L R) := by
    rintro ⟨hrefl, hstruct⟩
    refine ⟨⟨hrefl, fun f hf g hg k hk hfg hgk => ?_⟩, hstruct⟩
    have hsum := hstruct.q1 f hf g hg g hg k hk hfg hgk
    have hng : (fun ω => -g ω) ∈ L := isKLinearSpace_neg hL hg
    have hng_refl : R (fun ω => -g ω) (fun ω => -g ω) := hrefl _ hng
    have hadd := hstruct.q1 _ (isKLinearSpace_add hL hf hg) _ hng
      _ (isKLinearSpace_add hL hg hk) _ hng hsum hng_refl
    have hL1 : (fun ω => (f ω + g ω) + -g ω) = f := by funext ω; ring
    have hR1 : (fun ω => (g ω + k ω) + -g ω) = k := by funext ω; ring
    rwa [hL1, hR1] at hadd
  have h23 : (IsPreorderOn L R ∧ IsKLinearComparativeExpectationStructure K L R) →
      (IsPreorderOn L R ∧ IsKLinearCoherentSystem K L R) := by
    rintro ⟨hpre, hstruct⟩
    refine ⟨hpre, ?_⟩
    rintro ⟨n, hn, f, g, hfL, hgL, c, hc, hR, hdom, hor⟩
    have h0L : constGamble (Ω := Ω) 0 ∈ L := isKLinearSpace_zero hL (hfL ⟨0, hn⟩)
    have hcfL : ∀ i : Fin n, (fun ω => c i * f i ω) ∈ L :=
      fun i => isKLinearSpace_smul hL (hfL i) (hc i).1
    have hcgL : ∀ i : Fin n, (fun ω => c i * g i ω) ∈ L :=
      fun i => isKLinearSpace_smul hL (hgL i) (hc i).1
    have hcR : ∀ i : Fin n, R (fun ω => c i * f i ω) (fun ω => c i * g i ω) :=
      fun i => hstruct.q2 (f i) (hfL i) (g i) (hgL i) (c i) (hc i).1 (hc i).2 (hR i)
    have hsumR : R (fun ω => ∑ i : Fin n, c i * f i ω) (fun ω => ∑ i : Fin n, c i * g i ω) :=
      q1_finset_sum hstruct hpre.1 Finset.univ _ _ (fun i _ => hcfL i) (fun i _ => hcgL i)
        (fun i _ => hcR i) h0L
    have hsum_fL : (fun ω => ∑ i : Fin n, c i * f i ω) ∈ L :=
      isKLinearSpace_finset_sum hL Finset.univ _ (fun i _ => hcfL i) h0L
    have hsum_gL : (fun ω => ∑ i : Fin n, c i * g i ω) ∈ L :=
      isKLinearSpace_finset_sum hL Finset.univ _ (fun i _ => hcgL i) h0L
    have hnot_wd : ¬ WeaklyDominates (fun ω => ∑ i : Fin n, c i * g i ω)
        (fun ω => ∑ i : Fin n, c i * f i ω) :=
      fun hwd => hstruct.q3 _ hsum_gL _ hsum_fL hwd hsumR
    have hsum_eq : (fun ω => ∑ i : Fin n, c i * g i ω) = (fun ω => ∑ i : Fin n, c i * f i ω) :=
      (dominates_iff_weaklyDominates_or_eq.mp hdom).resolve_left hnot_wd
    rcases hor with ⟨i₀, hi₀⟩ | hwd
    · -- Show g i₀ ≿ f i₀, contradicting strictRel R (f i₀) (g i₀)
      let s : Finset (Fin n) := Finset.univ.erase i₀
      have hs_fL : (fun ω => ∑ m ∈ s, c m * f m ω) ∈ L :=
        isKLinearSpace_finset_sum hL s _ (fun m _ => hcfL m) h0L
      have hs_gL : (fun ω => ∑ m ∈ s, c m * g m ω) ∈ L :=
        isKLinearSpace_finset_sum hL s _ (fun m _ => hcgL m) h0L
      have hsR : R (fun ω => ∑ m ∈ s, c m * f m ω) (fun ω => ∑ m ∈ s, c m * g m ω) :=
        q1_finset_sum hstruct hpre.1 s _ _ (fun m _ => hcfL m) (fun m _ => hcgL m)
          (fun m _ => hcR m) h0L
      let shift : Ω → ℝ := fun ω => c i₀ * f i₀ ω + -(∑ m ∈ s, c m * g m ω)
      have hshiftL : shift ∈ L := isKLinearSpace_add hL (hcfL i₀) (isKLinearSpace_neg hL hs_gL)
      have hadd := hstruct.q1 _ hs_fL _ hshiftL _ hs_gL _ hshiftL hsR (hpre.1 shift hshiftL)
      have hL_eq : (fun ω => (∑ m ∈ s, c m * f m ω) + shift ω) = (fun ω => c i₀ * g i₀ ω) := by
        funext ω
        have hsum_ω : (∑ i : Fin n, c i * g i ω) = (∑ i : Fin n, c i * f i ω) :=
          congrFun hsum_eq ω
        have h1 : (∑ i : Fin n, c i * g i ω) = c i₀ * g i₀ ω + ∑ m ∈ s, c m * g m ω :=
          (Finset.add_sum_erase Finset.univ (fun i => c i * g i ω) (Finset.mem_univ i₀)).symm
        have h2 : (∑ i : Fin n, c i * f i ω) = c i₀ * f i₀ ω + ∑ m ∈ s, c m * f m ω :=
          (Finset.add_sum_erase Finset.univ (fun i => c i * f i ω) (Finset.mem_univ i₀)).symm
        dsimp only [shift]
        linarith
      have hR_eq : (fun ω => (∑ m ∈ s, c m * g m ω) + shift ω) = (fun ω => c i₀ * f i₀ ω) := by
        funext ω; dsimp only [shift]; ring
      rw [hL_eq, hR_eq] at hadd
      have hinvK : (c i₀)⁻¹ ∈ K := K.inv_mem (hc i₀).1
      have hinv_pos : 0 < (c i₀)⁻¹ := inv_pos.mpr (hc i₀).2
      have hscaled := hstruct.q2 _ (hcgL i₀) _ (hcfL i₀) (c i₀)⁻¹ hinvK hinv_pos hadd
      have hne : c i₀ ≠ 0 := ne_of_gt (hc i₀).2
      have hg_eq : (fun ω => (c i₀)⁻¹ * (c i₀ * g i₀ ω)) = g i₀ := by
        funext ω; field_simp
      have hf_eq : (fun ω => (c i₀)⁻¹ * (c i₀ * f i₀ ω)) = f i₀ := by
        funext ω; field_simp
      rw [hg_eq, hf_eq] at hscaled
      exact hi₀.2 hscaled
    · exact hnot_wd hwd
  have h31 : IsCompleteOn L R →
      (IsPreorderOn L R ∧ IsKLinearCoherentSystem K L R) →
      (IsReflexiveOn L R ∧ IsKLinearComparativeExpectationStructure K L R) := by
    intro hcomp ⟨hpre, hcoh⟩
    refine ⟨hpre.1, hL, ?_, ?_, ?_⟩
    · -- (Q1)
      intro f hf f' hf' g hg g' hg' hfg hfg'
      by_contra hnot
      have hadd_f : (fun ω => f ω + f' ω) ∈ L := isKLinearSpace_add hL hf hf'
      have hadd_g : (fun ω => g ω + g' ω) ∈ L := isKLinearSpace_add hL hg hg'
      have hrev : R (fun ω => g ω + g' ω) (fun ω => f ω + f' ω) :=
        (hcomp _ hadd_f _ hadd_g).resolve_left hnot
      apply hcoh
      refine ⟨3, by decide,
        ![f, f', fun ω => g ω + g' ω],
        ![g, g', fun ω => f ω + f' ω],
        fun i => by fin_cases i <;> assumption,
        fun i => by fin_cases i <;> assumption,
        fun _ => 1, fun _ => ⟨K.one_mem, zero_lt_one⟩,
        fun i => by fin_cases i <;> assumption,
        fun ω => ?_, Or.inl ⟨2, hrev, hnot⟩⟩
      simp only [Fin.sum_univ_three, Matrix.cons_val_zero, Matrix.cons_val_one,
        Matrix.head_cons, Matrix.cons_val_two, Matrix.tail_cons, one_mul]
      linarith
    · -- (Q2)
      intro f hf g hg r hrK hrpos hfg
      by_contra hnot
      have hrf : (fun ω => r * f ω) ∈ L := isKLinearSpace_smul hL hf hrK
      have hrg : (fun ω => r * g ω) ∈ L := isKLinearSpace_smul hL hg hrK
      have hrev : R (fun ω => r * g ω) (fun ω => r * f ω) :=
        (hcomp _ hrf _ hrg).resolve_left hnot
      apply hcoh
      refine ⟨2, by decide,
        ![f, fun ω => r * g ω],
        ![g, fun ω => r * f ω],
        fun i => by fin_cases i <;> assumption,
        fun i => by fin_cases i <;> assumption,
        ![r, 1], fun i => by fin_cases i; exact ⟨hrK, hrpos⟩; exact ⟨K.one_mem, zero_lt_one⟩,
        fun i => by fin_cases i <;> assumption,
        fun ω => ?_, Or.inl ⟨1, hrev, hnot⟩⟩
      simp only [Fin.sum_univ_two, Matrix.cons_val_zero, Matrix.cons_val_one,
        Matrix.head_cons, one_mul]
      linarith
    · -- (Q3)
      intro f hf g hg hwd hgf
      apply hcoh
      refine ⟨1, Nat.zero_lt_one, ![g], ![f],
        fun i => by fin_cases i; exact hg,
        fun i => by fin_cases i; exact hf,
        fun _ => 1, fun _ => ⟨K.one_mem, zero_lt_one⟩,
        fun i => by fin_cases i; exact hgf,
        fun ω => ?_, Or.inr ⟨fun ω => ?_, ?_⟩⟩
      · simp only [Fin.sum_univ_one, Matrix.cons_val_zero, one_mul]; exact hwd.1 ω
      · simp only [Fin.sum_univ_one, Matrix.cons_val_zero, one_mul]; exact hwd.1 ω
      · obtain ⟨ω₀, hω₀⟩ := hwd.2
        exact ⟨ω₀, by simpa only [Fin.sum_univ_one, Matrix.cons_val_zero, one_mul] using hω₀⟩
  exact ⟨h12, h23, fun hcomp => ⟨⟨h12, fun h2 => h31 hcomp (h23 h2)⟩, ⟨h23, fun h3 => h12 (h31 hcomp h3)⟩⟩⟩

end ComparativeExpectationsSection

end ComparativeExpectations
\end{lstlisting}

\clearpage
\section{Pedersen §5 Fundamental Theorem of Comparative Expectations}\label{pedersen-5-fundamental-theorem-of-comparative-expectations}

Paper §5 (pp.~839--842) proves the core extension results for \(\mathbb{K}\)-linear coherent systems of comparative expectations: Suzumura cycle consistency (Lemma 5.1), the Fundamental Theorem of Comparative Expectations resolving any incomparable pair (Theorem 5.2), Zorn-lemma extension to a weak order on the same domain (Theorem 5.3) and on any larger domain (Corollary 5.4), and the constructive (Zorn-free) extension to a coherent preorder (Proposition 5.5).

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section5-d9dc0e78c5.png}
\caption{Declaration dependency graph for Pedersen §5 Fundamental Theorem of Comparative Expectations}
\end{figure}

\subsection{Cycle consistency, pairwise extension, and weak-order extensions}\label{cycle-consistency-pairwise-extension-and-weak-order-extensions}

\begin{sourcequote}{Pedersen (2014), Studia Logica 102 (AI paraphrase)}
\textbf{Pedersen (2014), Studia Logica 102, pp.~839--842, Lemma 5.1, Theorem 5.2, Theorem 5.3, Corollary 5.4, and Proposition 5.5 (AI paraphrase)}

\textbf{Lemma 5.1 (Suzumura consistency).} In any \(\mathbb{K}\)-linear coherent system \((\mathcal{X}, \succsim)\), every finite cycle \(g_0 \succsim g_1 \succsim \dots \succsim g_n = g_0\) in \(\mathcal{X}\) consists solely of indifferences (\(g_i \approx g_{i+1}\) for every \(i\)).

\textbf{Theorem 5.2 (Fundamental Theorem of Comparative Expectations).} Let \((\mathcal{X}, \succsim)\) be a \(\mathbb{K}\)-linear coherent system, and let \(f, g\) be gambles incomparable under \(\succsim|_{\mathcal{X}}\). Then \((\mathcal{X}, \succsim)\) extends to a \(\mathbb{K}\)-linear coherent system on \(\mathcal{X} \cup \{f, g\}\) in which \(f\) and \(g\) are comparable; specifically, the extension may be chosen with \(f \succ' g\), with \(g \succ' f\), or with \(f \approx' g\), according to which of the two blocking conditions (T1) and (T2) fails.

\textbf{Theorem 5.3 and Corollary 5.4.} Every \(\mathbb{K}\)-linear coherent system \((\mathcal{X}, \succsim)\) extends to a weakly ordered \(\mathbb{K}\)-linear coherent system \((\mathcal{X}, \succsim')\) on the same domain (Theorem 5.3), and hence to a weakly ordered \(\mathbb{K}\)-linear coherent system \((\mathcal{Y}, \succsim')\) on any larger collection \(\mathcal{Y} \supseteq \mathcal{X}\) (Corollary 5.4).

\textbf{Proposition 5.5.} Without invoking Zorn's Lemma, every \(\mathbb{K}\)-linear coherent system \((\mathcal{X}, \succsim)\) extends constructively to a preordered \(\mathbb{K}\)-linear coherent system \((\mathcal{X}, \succsim')\) (via the reflexive-transitive closure of \(\succsim\)).
\end{sourcequote}

\emph{AI-generated mathematical-English summary of \texttt{Comparative\allowbreak{}Expectations/\allowbreak{}Fundamental.\allowbreak{}lean} (generated by Grok Bot; every declaration below is backed by machine-checked Lean 4 code).}

\textbf{Alignment notes.} In \texttt{theorem\_\allowbreak{}5\_\allowbreak{}2}, incomparability of \(f\) and \(g\) is stated on the restricted relation \texttt{restrict\allowbreak{}Rel\ X\ R} so that the statement matches the paper's convention that \(\succsim\) lives on \(\mathcal{X}\) (pairs outside \(\mathcal{X}\) are automatically incomparable); the unrestricted core argument is factored out as the private lemma \texttt{theorem\_\allowbreak{}5\_\allowbreak{}2\_\allowbreak{}core}. Theorem 5.3 uses Zorn's Lemma on coherent extensions supported on \(X\), whereas Proposition 5.5 is proved constructively without Zorn's Lemma.

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}5\_\allowbreak{}1}). Lemma 5.1 (Suzumura consistency): in any \(\mathbb{K}\)-linear coherent system \((\mathcal{X}, \succsim)\), every finite cycle \(g_0 \succsim g_1 \succsim \dots \succsim g_n = g_0\) in \(\mathcal{X}\) consists solely of indifferences \(g_i \approx g_{i+1}\).

\textbf{Definition} (\texttt{restrict\allowbreak{}Rel}). Restriction of a binary relation \(R\) to pairs lying in \(\mathcal{X} \times \mathcal{X}\).

\textbf{Lemma} (\texttt{is\allowbreak{}K\allowbreak{}Linear\allowbreak{}Coherent\allowbreak{}System\_\allowbreak{}restrict\allowbreak{}Rel}). Restricting \(R\) to \(\mathcal{X} \times \mathcal{X}\) leaves \(\mathbb{K}\)-linear coherence on \(\mathcal{X}\) unchanged.

\textbf{Definition} (\texttt{Cond\allowbreak{}T1}). Blocking condition (T1) in the proof of Theorem 5.2: existence of positive \(\mathbb{K}\)-weights and pairs \(f_i \succsim g_i\) in \(\mathcal{X}\) whose weighted difference is dominated by \(f - g\) (with either weak dominance or a strict pair).

\textbf{Definition} (\texttt{Cond\allowbreak{}T2}). Blocking condition (T2) in the proof of Theorem 5.2: the symmetric condition to (T1) with \(f\) and \(g\) interchanged.

\textbf{Lemma} (\texttt{not\_\allowbreak{}cond\allowbreak{}T1\_\allowbreak{}weak\_\allowbreak{}and\_\allowbreak{}cond\allowbreak{}T2}). Incompatibility lemma: in a \(\mathbb{K}\)-linear coherent system, a weak (T1)-type domination and (T2) cannot hold simultaneously.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}2\_\allowbreak{}core}). Core pairwise extension theorem for an arbitrary relation \(R\) with \(f\) and \(g\) incomparable under \(R\), splitting on whether (T1) and (T2) hold to add \(f \succ' g\), \(g \succ' f\), or \(f \approx' g\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}2}). Theorem 5.2 (Fundamental Theorem of Comparative Expectations): any \(\mathbb{K}\)-linear coherent system \((\mathcal{X}, \succsim)\) and any pair \(f, g\) incomparable under \(\succsim|_{\mathcal{X}}\) admit a coherent extension to \(\mathcal{X} \cup \{f, g\}\) in which \(f\) and \(g\) are comparable (with the exact strict/indifference alternatives).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}3}). Theorem 5.3: by Zorn's Lemma and Theorem 5.2, every \(\mathbb{K}\)-linear coherent system \((\mathcal{X}, \succsim)\) extends to a weakly ordered \(\mathbb{K}\)-linear coherent system \((\mathcal{X}, \succsim')\) on the same domain.

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}4}). Corollary 5.4: every \(\mathbb{K}\)-linear coherent system \((\mathcal{X}, \succsim)\) extends to a weakly ordered \(\mathbb{K}\)-linear coherent system \((\mathcal{Y}, \succsim')\) on any larger collection \(\mathcal{Y} \supseteq \mathcal{X}\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5}). Proposition 5.5: without Zorn's Lemma, the reflexive-transitive closure of \(\succsim\) on \(\mathcal{X}\) yields a constructive extension of any \(\mathbb{K}\)-linear coherent system \((\mathcal{X}, \succsim)\) to a preordered \(\mathbb{K}\)-linear coherent system.

\textbf{\href{https://github.com/catskillsresearch/pedersen-2014/blob/main/ComparativeExpectations/Fundamental.lean}{ComparativeExpectations/Fundamental.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import ComparativeExpectations.Expectations

@[expose] public section

open scoped BigOperators Classical

universe u

namespace ComparativeExpectations

/-! ## Section 5: Fundamental Theorem of Comparative Expectations -/

section FundamentalTheorem

variable {Ω : Type u}

/-- **Lemma 5.1** (Suzumura consistency, p. 839):
If `(X, ≿)` is a `K`-linear coherent system of comparative expectations and `g_0 ≿ g_1 ≿ … ≿ g_n = g_0`
in `X`, then `g_i ≈ g_{i+1}` for every `i < n`. -/
theorem lemma_5_1 {K : Subfield ℝ} {X : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (hcoh : IsKLinearCoherentSystem K X R)
    {n : ℕ} (hn : 0 < n) (g : Fin (n + 1) → Ω → ℝ)
    (hgX : ∀ i : Fin (n + 1), g i ∈ X)
    (hcyc : g (Fin.last n) = g 0)
    (hchain : ∀ i : Fin n, R (g i.castSucc) (g i.succ)) :
    ∀ i : Fin n, indiffRel R (g i.castSucc) (g i.succ) := by
  intro i₀
  refine ⟨hchain i₀, ?_⟩
  by_contra hnot
  apply hcoh
  refine ⟨n, hn,
    fun i => g i.castSucc, fun i => g i.succ,
    fun i => hgX i.castSucc, fun i => hgX i.succ,
    fun _ => 1, fun _ => ⟨K.one_mem, zero_lt_one⟩,
    hchain, fun ω => ?_, Or.inl ⟨i₀, hchain i₀, hnot⟩⟩
  -- Telescoping sum: ∑_{i < n} g(i+1)(ω) = ∑_{i < n} g(i)(ω) since g(n) = g(0)
  have htele : ∀ (m : ℕ) (a : Fin (m + 1) → ℝ),
      (∑ i : Fin m, a i.succ) + a 0 = (∑ i : Fin m, a i.castSucc) + a (Fin.last m) := by
    intro m a
    rw [add_comm, ← Fin.sum_univ_succ, Fin.sum_univ_castSucc]
  have hω := htele n (fun j => g j ω)
  have hcyc_ω : g (Fin.last n) ω = g 0 ω := congrFun hcyc ω
  simp only [one_mul]
  linarith

/-- Helper: Coherence is unaffected by restricting `R` to `X × X`. -/
def restrictRel (X : Set (Ω → ℝ)) (R : (Ω → ℝ) → (Ω → ℝ) → Prop) :
    (Ω → ℝ) → (Ω → ℝ) → Prop :=
  fun x y => x ∈ X ∧ y ∈ X ∧ R x y

lemma isKLinearCoherentSystem_restrictRel {K : Subfield ℝ} {X : Set (Ω → ℝ)}
    {R : (Ω → ℝ) → (Ω → ℝ) → Prop} :
    IsKLinearCoherentSystem K X (restrictRel X R) ↔ IsKLinearCoherentSystem K X R := by
  constructor <;> intro h <;> rintro ⟨n, hn, f, g, hfX, hgX, c, hc, hR, hdom, hor⟩ <;> apply h
  · refine ⟨n, hn, f, g, hfX, hgX, c, hc, fun i => ⟨hfX i, hgX i, hR i⟩, hdom, ?_⟩
    rcases hor with ⟨i, hi1, hi2⟩ | hwd
    · exact Or.inl ⟨i, ⟨hfX i, hgX i, hi1⟩, fun h => hi2 h.2.2⟩
    · exact Or.inr hwd
  · refine ⟨n, hn, f, g, hfX, hgX, c, hc, fun i => (hR i).2.2, hdom, ?_⟩
    rcases hor with ⟨i, hi1, hi2⟩ | hwd
    · exact Or.inl ⟨i, hi1.2.2, fun h => hi2 ⟨hgX i, hfX i, h⟩⟩
    · exact Or.inr hwd

/-- Condition (T1) in the proof of Theorem 5.2 (p. 840). -/
private def CondT1 (K : Subfield ℝ) (X : Set (Ω → ℝ))
    (R : (Ω → ℝ) → (Ω → ℝ) → Prop) (f g : Ω → ℝ) : Prop :=
  ∃ (m : ℕ) (fi gi : Fin m → Ω → ℝ) (_ : ∀ i, fi i ∈ X) (_ : ∀ i, gi i ∈ X)
    (ci : Fin m → ℝ) (_ : ∀ i, ci i ∈ K ∧ 0 < ci i) (c : ℝ) (_ : c ∈ K ∧ 0 < c),
    (∀ i, R (fi i) (gi i)) ∧
    Dominates (fun ω => c * g ω + ∑ i : Fin m, ci i * gi i ω)
              (fun ω => c * f ω + ∑ i : Fin m, ci i * fi i ω) ∧
    ((∀ i, indiffRel R (fi i) (gi i)) →
      WeaklyDominates (fun ω => c * g ω + ∑ i : Fin m, ci i * gi i ω)
                      (fun ω => c * f ω + ∑ i : Fin m, ci i * fi i ω))

/-- Condition (T2) in the proof of Theorem 5.2 (p. 840): symmetric to (T1) with `f` and `g` swapped. -/
private def CondT2 (K : Subfield ℝ) (X : Set (Ω → ℝ))
    (R : (Ω → ℝ) → (Ω → ℝ) → Prop) (f g : Ω → ℝ) : Prop :=
  CondT1 K X R g f

/-- Combining a weak (T1)-style domination with `(T2)` yields a contradiction with coherence. -/
private lemma not_condT1_weak_and_condT2 {K : Subfield ℝ} {X : Set (Ω → ℝ)}
    {R : (Ω → ℝ) → (Ω → ℝ) → Prop} (hcoh : IsKLinearCoherentSystem K X R)
    {f g : Ω → ℝ}
    {m : ℕ} {fi gi : Fin m → Ω → ℝ} (hfiX : ∀ i, fi i ∈ X) (hgiX : ∀ i, gi i ∈ X)
    {ci : Fin m → ℝ} (hci : ∀ i, ci i ∈ K ∧ 0 < ci i)
    {c : ℝ} (hc : c ∈ K ∧ 0 < c)
    (hR1 : ∀ i, R (fi i) (gi i))
    (hdom1 : Dominates (fun ω => c * g ω + ∑ i : Fin m, ci i * gi i ω)
                       (fun ω => c * f ω + ∑ i : Fin m, ci i * fi i ω))
    (hT2 : CondT2 K X R f g) : False := by
  obtain ⟨n, f'j, g'j, hf'X, hg'X, c'j, hc'j, c', hc', hR2, hdom2, hstrict2⟩ := hT2
  -- Note: in CondT2 = CondT1 K X R g f, f'j ≿ g'j and c' * f + ∑ c'j * g'j ≥ c' * g + ∑ c'j * f'j
  have hcomb_dom : Dominates
      (fun ω => (∑ i : Fin m, (c' * ci i) * gi i ω) + ∑ j : Fin n, (c * c'j j) * g'j j ω)
      (fun ω => (∑ i : Fin m, (c' * ci i) * fi i ω) + ∑ j : Fin n, (c * c'j j) * f'j j ω) := by
    intro ω
    have h1 := mul_le_mul_of_nonneg_left (hdom1 ω) hc'.2.le
    have h2 := mul_le_mul_of_nonneg_left (hdom2 ω) hc.2.le
    simp only [mul_add, Finset.mul_sum] at h1 h2
    have h1' : (∑ i : Fin m, c' * (ci i * fi i ω)) = ∑ i : Fin m, (c' * ci i) * fi i ω :=
      Finset.sum_congr rfl fun i _ => by ring
    have h2' : (∑ i : Fin m, c' * (ci i * gi i ω)) = ∑ i : Fin m, (c' * ci i) * gi i ω :=
      Finset.sum_congr rfl fun i _ => by ring
    have h3' : (∑ j : Fin n, c * (c'j j * f'j j ω)) = ∑ j : Fin n, (c * c'j j) * f'j j ω :=
      Finset.sum_congr rfl fun j _ => by ring
    have h4' : (∑ j : Fin n, c * (c'j j * g'j j ω)) = ∑ j : Fin n, (c * c'j j) * g'j j ω :=
      Finset.sum_congr rfl fun j _ => by ring
    rw [h1', h2'] at h1
    rw [h3', h4'] at h2
    linarith
  by_cases hmn : m + n = 0
  · have hm : m = 0 := by omega
    have hn : n = 0 := by omega
    subst hm; subst hn
    have hwd2 := hstrict2 fun j => j.elim0
    obtain ⟨ω₀, hω₀⟩ := hwd2.2
    have h1 := hdom1 ω₀
    simp only [Finset.univ_eq_empty, Finset.sum_empty, add_zero] at h1 hω₀
    have hlt : g ω₀ < f ω₀ := lt_of_mul_lt_mul_left hω₀ hc'.2.le
    have hle : f ω₀ ≤ g ω₀ := le_of_mul_le_mul_left h1 hc.2
    linarith
  · have hpos : 0 < m + n := Nat.pos_of_ne_zero hmn
    apply hcoh
    refine ⟨m + n, hpos, Fin.addCases fi f'j, Fin.addCases gi g'j,
      fun idx => Fin.addCases (fun i => by simpa using hfiX i) (fun j => by simpa using hf'X j) idx,
      fun idx => Fin.addCases (fun i => by simpa using hgiX i) (fun j => by simpa using hg'X j) idx,
      Fin.addCases (fun i => c' * ci i) (fun j => c * c'j j),
      fun idx => Fin.addCases
        (fun i => by simpa using And.intro (K.mul_mem hc'.1 (hci i).1) (mul_pos hc'.2 (hci i).2))
        (fun j => by simpa using And.intro (K.mul_mem hc.1 (hc'j j).1) (mul_pos hc.2 (hc'j j).2)) idx,
      fun idx => Fin.addCases (fun i => by simpa using hR1 i) (fun j => by simpa using hR2 j) idx,
      fun ω => ?_, ?_⟩
    · beta_reduce; rw [Fin.sum_univ_add, Fin.sum_univ_add]
      simpa only [Fin.addCases_left, Fin.addCases_right] using hcomb_dom ω
    · by_cases hall : ∀ j : Fin n, indiffRel R (f'j j) (g'j j)
      · right
        have hwd2 := hstrict2 hall
        obtain ⟨ω₀, hω₀⟩ := hwd2.2
        refine ⟨fun ω => ?_, ⟨ω₀, ?_⟩⟩
        · beta_reduce; rw [Fin.sum_univ_add, Fin.sum_univ_add]
          simpa only [Fin.addCases_left, Fin.addCases_right] using hcomb_dom ω
        · beta_reduce; rw [Fin.sum_univ_add, Fin.sum_univ_add]
          simp only [Fin.addCases_left, Fin.addCases_right]
          have h1 := mul_le_mul_of_nonneg_left (hdom1 ω₀) hc'.2.le
          have h2 := mul_lt_mul_of_pos_left hω₀ hc.2
          simp only [mul_add, Finset.mul_sum] at h1 h2
          have h1' : (∑ i : Fin m, c' * (ci i * fi i ω₀)) = ∑ i : Fin m, (c' * ci i) * fi i ω₀ :=
            Finset.sum_congr rfl fun i _ => by ring
          have h2' : (∑ i : Fin m, c' * (ci i * gi i ω₀)) = ∑ i : Fin m, (c' * ci i) * gi i ω₀ :=
            Finset.sum_congr rfl fun i _ => by ring
          have h3' : (∑ j : Fin n, c * (c'j j * f'j j ω₀)) = ∑ j : Fin n, (c * c'j j) * f'j j ω₀ :=
            Finset.sum_congr rfl fun j _ => by ring
          have h4' : (∑ j : Fin n, c * (c'j j * g'j j ω₀)) = ∑ j : Fin n, (c * c'j j) * g'j j ω₀ :=
            Finset.sum_congr rfl fun j _ => by ring
          rw [h1', h2'] at h1
          rw [h3', h4'] at h2
          linarith
      · left
        push Not at hall
        obtain ⟨j₀, hj₀⟩ := hall
        have hnot : ¬ R (g'j j₀) (f'j j₀) := fun h => hj₀ ⟨hR2 j₀, h⟩
        exact ⟨Fin.natAdd m j₀, by simpa using hR2 j₀, by simpa using hnot⟩

/-- Core of Theorem 5.2, stated for an arbitrary relation R. -/
private theorem theorem_5_2_core {K : Subfield ℝ} {X : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (hcoh : IsKLinearCoherentSystem K X R)
    {f g : Ω → ℝ} (hfg : ¬ R f g) (hgf : ¬ R g f) :
    ∃ R' : (Ω → ℝ) → (Ω → ℝ) → Prop,
      IsKLinearCoherentSystem K (X ∪ {f, g}) R' ∧
      ExtendsOn X R (X ∪ {f, g}) R' ∧
      (R' f g ∨ R' g f) := by
  let Rb : (Ω → ℝ) → (Ω → ℝ) → Prop := restrictRel X R
  have hcoh_b : IsKLinearCoherentSystem K X Rb := isKLinearCoherentSystem_restrictRel.mpr hcoh
  have hnot_both : ¬ (CondT1 K X Rb f g ∧ CondT2 K X Rb f g) := by
    rintro ⟨⟨m, fi, gi, hfiX, hgiX, ci, hci, c, hc, hR1, hdom1, _⟩, hT2⟩
    exact not_condT1_weak_and_condT2 hcoh_b hfiX hgiX hci hc hR1 hdom1 hT2
  -- Helper: adding `(u, v)` when `¬ CondT1 K X Rb u v ∧ CondT2 K X Rb u v`
  have hcase_single : ∀ {u v : Ω → ℝ}, ¬ R u v → ¬ R v u →
      ¬ CondT1 K X Rb u v → CondT2 K X Rb u v →
      let R' : (Ω → ℝ) → (Ω → ℝ) → Prop := fun x y => Rb x y ∨ (x = u ∧ y = v)
      IsKLinearCoherentSystem K (X ∪ {u, v}) R' ∧
      ExtendsOn X R (X ∪ {u, v}) R' ∧ R' u v := by
    intro u v huv hvu hnT1 hT2 R'
    refine ⟨?_, ?_, Or.inr ⟨rfl, rfl⟩⟩
    · rintro ⟨k, hk, h, l, _, _, d, hd, hR', hdom, hor⟩
      let A : Finset (Fin k) := Finset.univ.filter (fun i => h i = u ∧ l i = v)
      let B : Finset (Fin k) := Finset.univ.filter (fun i => ¬ (h i = u ∧ l i = v))
      have hB_Rb : ∀ i ∈ B, Rb (h i) (l i) := fun i hi =>
        (hR' i).resolve_right (Finset.mem_filter.mp hi).2
      let eB : Fin B.card ≃ { i : Fin k // i ∈ B } := B.equivFin.symm
      have hsum_split : ∀ (F : Fin k → ℝ),
          ∑ i : Fin k, F i = (∑ i ∈ A, F i) + ∑ j : Fin B.card, F (eB j).1 := by
        intro F
        rw [← Finset.sum_filter_add_sum_filter_not Finset.univ (fun i : Fin k => h i = u ∧ l i = v) F]
        congr 1
        rw [← Finset.sum_coe_sort B F]
        exact (Equiv.sum_comp eB (fun x : { i : Fin k // i ∈ B } => F x.1)).symm
      by_cases hAne : A.Nonempty
      · set c : ℝ := ∑ i ∈ A, d i
        have hcK : c ∈ K := K.toSubring.toAddSubgroup.sum_mem fun i _ => (hd i).1
        have hcpos : 0 < c := Finset.sum_pos (fun i _ => (hd i).2) hAne
        have hsum_h : ∀ ω, ∑ i : Fin k, d i * h i ω =
            c * u ω + ∑ j : Fin B.card, d (eB j).1 * h (eB j).1 ω := by
          intro ω
          rw [hsum_split (fun i => d i * h i ω)]
          congr 1
          rw [Finset.sum_mul]
          refine Finset.sum_congr rfl fun i hi => by rw [(Finset.mem_filter.mp hi).2.1]
        have hsum_l : ∀ ω, ∑ i : Fin k, d i * l i ω =
            c * v ω + ∑ j : Fin B.card, d (eB j).1 * l (eB j).1 ω := by
          intro ω
          rw [hsum_split (fun i => d i * l i ω)]
          congr 1
          rw [Finset.sum_mul]
          refine Finset.sum_congr rfl fun i hi => by rw [(Finset.mem_filter.mp hi).2.2]
        have hdom_split : Dominates
            (fun ω => c * v ω + ∑ j : Fin B.card, d (eB j).1 * l (eB j).1 ω)
            (fun ω => c * u ω + ∑ j : Fin B.card, d (eB j).1 * h (eB j).1 ω) := by
          intro ω
          have := hdom ω
          beta_reduce at this
          rwa [hsum_h ω, hsum_l ω] at this
        exact not_condT1_weak_and_condT2 hcoh_b
          (fun j => (hB_Rb (eB j).1 (eB j).2).1)
          (fun j => (hB_Rb (eB j).1 (eB j).2).2.1)
          (fun j => hd (eB j).1) ⟨hcK, hcpos⟩
          (fun j => hB_Rb (eB j).1 (eB j).2) hdom_split hT2
      · -- A = ∅: all pairs are in B, contradicting coherence of (X, Rb)
        rw [Finset.not_nonempty_iff_eq_empty] at hAne
        have hallB : ∀ i : Fin k, Rb (h i) (l i) := fun i => by
          have hi : i ∉ A := by simp [hAne]
          have hne : ¬ (h i = u ∧ l i = v) := fun heq => hi (Finset.mem_filter.mpr ⟨Finset.mem_univ i, heq⟩)
          exact (hR' i).resolve_right hne
        apply hcoh_b
        refine ⟨k, hk, h, l, fun i => (hallB i).1, fun i => (hallB i).2.1, d, hd, hallB, hdom, ?_⟩
        rcases hor with ⟨i₀, hi₀⟩ | hwd
        · exact Or.inl ⟨i₀, hallB i₀, fun hrev => hi₀.2 (Or.inl hrev)⟩
        · exact Or.inr hwd
    · refine ⟨Set.subset_union_left, fun x hx y hy hxy => Or.inl ⟨hx, hy, hxy⟩,
        fun x hx y hy hxy => ⟨Or.inl ⟨hx, hy, hxy.1⟩, ?_⟩⟩
      rintro (hRb | ⟨rfl, rfl⟩)
      · exact hxy.2 hRb.2.2
      · exact hvu hxy.1
  by_cases hT1 : CondT1 K X Rb f g
  · have hnT2 : ¬ CondT2 K X Rb f g := fun hT2 => hnot_both ⟨hT1, hT2⟩
    have hres := hcase_single hgf hfg hnT2 hT1
    let R' : (Ω → ℝ) → (Ω → ℝ) → Prop := fun x y => Rb x y ∨ (x = g ∧ y = f)
    have hset : X ∪ {f, g} = X ∪ {g, f} := by ext x; simp [Set.mem_union, Set.mem_insert_iff]; tauto
    refine ⟨R', hset.symm ▸ hres.1, hset.symm ▸ hres.2.1, Or.inr hres.2.2⟩
  · by_cases hT2 : CondT2 K X Rb f g
    · have hres := hcase_single hfg hgf hT1 hT2
      let R' : (Ω → ℝ) → (Ω → ℝ) → Prop := fun x y => Rb x y ∨ (x = f ∧ y = g)
      exact ⟨R', hres.1, hres.2.1, Or.inl hres.2.2⟩
    · -- Both (T1) and (T2) are false: add both (f, g) and (g, f)
      let R' : (Ω → ℝ) → (Ω → ℝ) → Prop := fun x y => Rb x y ∨ (x = f ∧ y = g) ∨ (x = g ∧ y = f)
      refine ⟨R', ?_, ?_, Or.inl (Or.inr (Or.inl ⟨rfl, rfl⟩))⟩
      · rintro ⟨k, hk, h, l, _, _, d, hd, hR', hdom, hor⟩
        let A₁ : Finset (Fin k) := Finset.univ.filter (fun i => h i = f ∧ l i = g)
        let A₂ : Finset (Fin k) := Finset.univ.filter (fun i => ¬ (h i = f ∧ l i = g) ∧ (h i = g ∧ l i = f))
        let B : Finset (Fin k) := Finset.univ.filter (fun i => ¬ (h i = f ∧ l i = g) ∧ ¬ (h i = g ∧ l i = f))
        have hB_Rb : ∀ i ∈ B, Rb (h i) (l i) := by
          intro i hi
          have ⟨h1, h2⟩ := (Finset.mem_filter.mp hi).2
          rcases hR' i with hRb | hfg' | hgf'
          · exact hRb
          · exact absurd hfg' h1
          · exact absurd hgf' h2
        let eB : Fin B.card ≃ { i : Fin k // i ∈ B } := B.equivFin.symm
        have hsum_split : ∀ (F : Fin k → ℝ),
            ∑ i : Fin k, F i = (∑ i ∈ A₁, F i) + (∑ i ∈ A₂, F i) + ∑ j : Fin B.card, F (eB j).1 := by
          intro F
          have h1 := (Finset.sum_filter_add_sum_filter_not Finset.univ
            (fun i : Fin k => h i = f ∧ l i = g) F).symm
          have h2 := (Finset.sum_filter_add_sum_filter_not
            (Finset.univ.filter (fun i : Fin k => ¬ (h i = f ∧ l i = g)))
            (fun i : Fin k => h i = g ∧ l i = f) F).symm
          have hA₂ : (Finset.univ.filter (fun i : Fin k => ¬ (h i = f ∧ l i = g))).filter
              (fun i : Fin k => h i = g ∧ l i = f) = A₂ := by
            ext i; simp [A₂]
          have hB_eq : (Finset.univ.filter (fun i : Fin k => ¬ (h i = f ∧ l i = g))).filter
              (fun i : Fin k => ¬ (h i = g ∧ l i = f)) = B := by
            ext i; simp [B]
          rw [h1, h2, hA₂, hB_eq, add_assoc]
          congr 2
          rw [← Finset.sum_coe_sort B F]
          exact (Equiv.sum_comp eB (fun x : { i : Fin k // i ∈ B } => F x.1)).symm
        set a₁ : ℝ := ∑ i ∈ A₁, d i
        set a₂ : ℝ := ∑ i ∈ A₂, d i
        have ha₁K : a₁ ∈ K := K.toSubring.toAddSubgroup.sum_mem fun i _ => (hd i).1
        have ha₂K : a₂ ∈ K := K.toSubring.toAddSubgroup.sum_mem fun i _ => (hd i).1
        have hsum_h : ∀ ω, ∑ i : Fin k, d i * h i ω =
            a₁ * f ω + a₂ * g ω + ∑ j : Fin B.card, d (eB j).1 * h (eB j).1 ω := by
          intro ω
          rw [hsum_split (fun i => d i * h i ω)]
          congr 1
          congr 1
          · rw [Finset.sum_mul]
            exact Finset.sum_congr rfl fun i hi => by rw [(Finset.mem_filter.mp hi).2.1]
          · rw [Finset.sum_mul]
            exact Finset.sum_congr rfl fun i hi => by rw [(Finset.mem_filter.mp hi).2.2.1]
        have hsum_l : ∀ ω, ∑ i : Fin k, d i * l i ω =
            a₁ * g ω + a₂ * f ω + ∑ j : Fin B.card, d (eB j).1 * l (eB j).1 ω := by
          intro ω
          rw [hsum_split (fun i => d i * l i ω)]
          congr 1
          congr 1
          · rw [Finset.sum_mul]
            exact Finset.sum_congr rfl fun i hi => by rw [(Finset.mem_filter.mp hi).2.2]
          · rw [Finset.sum_mul]
            exact Finset.sum_congr rfl fun i hi => by rw [(Finset.mem_filter.mp hi).2.2.2]
        -- Any strict pair in R' must lie in B and be strict in Rb
        have hstrict_B : (∃ i : Fin k, strictRel R' (h i) (l i)) →
            ∃ j : Fin B.card, strictRel Rb (h (eB j).1) (l (eB j).1) := by
          rintro ⟨i₀, hi₀1, hi₀2⟩
          have hnot_fg : ¬ (h i₀ = f ∧ l i₀ = g) := by
            rintro ⟨rfl, rfl⟩; exact hi₀2 (Or.inr (Or.inr ⟨rfl, rfl⟩))
          have hnot_gf : ¬ (h i₀ = g ∧ l i₀ = f) := by
            rintro ⟨rfl, rfl⟩; exact hi₀2 (Or.inr (Or.inl ⟨rfl, rfl⟩))
          have hi₀B : i₀ ∈ B := Finset.mem_filter.mpr ⟨Finset.mem_univ i₀, hnot_fg, hnot_gf⟩
          refine ⟨eB.symm ⟨i₀, hi₀B⟩, ?_, ?_⟩
          · simp only [Equiv.apply_symm_apply]; exact hB_Rb i₀ hi₀B
          · simp only [Equiv.apply_symm_apply]; exact fun hrev => hi₀2 (Or.inl hrev)
        rcases lt_trichotomy a₁ a₂ with hlt | heq | hgt
        · -- a₁ < a₂: establish (T2)
          apply hT2
          refine ⟨B.card, fun j => h (eB j).1, fun j => l (eB j).1,
            fun j => (hB_Rb (eB j).1 (eB j).2).1,
            fun j => (hB_Rb (eB j).1 (eB j).2).2.1,
            fun j => d (eB j).1, fun j => hd (eB j).1,
            a₂ - a₁, ⟨K.sub_mem ha₂K ha₁K, sub_pos.mpr hlt⟩,
            fun j => hB_Rb (eB j).1 (eB j).2,
            fun ω => ?_, fun hall => ?_⟩
          · have hω := hdom ω; beta_reduce at hω; rw [hsum_h ω, hsum_l ω] at hω; linarith
          · rcases hor with hst | hwd
            · obtain ⟨j₀, hj₀⟩ := hstrict_B hst
              exact absurd (hall j₀).2 hj₀.2
            · refine ⟨fun ω => ?_, ?_⟩
              · have hω := hdom ω; beta_reduce at hω; rw [hsum_h ω, hsum_l ω] at hω; linarith
              · obtain ⟨ω₀, hω₀⟩ := hwd.2
                beta_reduce at hω₀
                rw [hsum_h ω₀, hsum_l ω₀] at hω₀
                exact ⟨ω₀, by linarith⟩
        · -- a₁ = a₂: cancel f and g, contradict coherence of (X, Rb)
          have hB_dom : Dominates
              (fun ω => ∑ j : Fin B.card, d (eB j).1 * l (eB j).1 ω)
              (fun ω => ∑ j : Fin B.card, d (eB j).1 * h (eB j).1 ω) := by
            intro ω
            have hω := hdom ω; beta_reduce at hω; rw [hsum_h ω, hsum_l ω, heq] at hω; linarith
          by_cases hBne : B.Nonempty
          · apply hcoh_b
            refine ⟨B.card, Finset.card_pos.mpr hBne,
              fun j => h (eB j).1, fun j => l (eB j).1,
              fun j => (hB_Rb (eB j).1 (eB j).2).1,
              fun j => (hB_Rb (eB j).1 (eB j).2).2.1,
              fun j => d (eB j).1, fun j => hd (eB j).1,
              fun j => hB_Rb (eB j).1 (eB j).2, hB_dom, ?_⟩
            rcases hor with hst | hwd
            · exact Or.inl (hstrict_B hst)
            · right
              obtain ⟨ω₀, hω₀⟩ := hwd.2
              beta_reduce at hω₀
              rw [hsum_h ω₀, hsum_l ω₀, heq] at hω₀
              exact ⟨hB_dom, ⟨ω₀, by linarith⟩⟩
          · rw [Finset.not_nonempty_iff_eq_empty] at hBne
            rcases hor with hst | hwd
            · obtain ⟨j₀, _⟩ := hstrict_B hst
              have hmem := (eB j₀).2
              simp [hBne] at hmem
            · obtain ⟨ω₀, hω₀⟩ := hwd.2
              beta_reduce at hω₀
              rw [hsum_h ω₀, hsum_l ω₀, heq] at hω₀
              haveI : IsEmpty (Fin B.card) := by rw [hBne, Finset.card_empty]; infer_instance
              simp only [Finset.univ_eq_empty, Finset.sum_empty, add_zero] at hω₀
              linarith
        · -- a₂ < a₁: establish (T1)
          apply hT1
          refine ⟨B.card, fun j => h (eB j).1, fun j => l (eB j).1,
            fun j => (hB_Rb (eB j).1 (eB j).2).1,
            fun j => (hB_Rb (eB j).1 (eB j).2).2.1,
            fun j => d (eB j).1, fun j => hd (eB j).1,
            a₁ - a₂, ⟨K.sub_mem ha₁K ha₂K, sub_pos.mpr hgt⟩,
            fun j => hB_Rb (eB j).1 (eB j).2,
            fun ω => ?_, fun hall => ?_⟩
          · have hω := hdom ω; beta_reduce at hω; rw [hsum_h ω, hsum_l ω] at hω; linarith
          · rcases hor with hst | hwd
            · obtain ⟨j₀, hj₀⟩ := hstrict_B hst
              exact absurd (hall j₀).2 hj₀.2
            · refine ⟨fun ω => ?_, ?_⟩
              · have hω := hdom ω; beta_reduce at hω; rw [hsum_h ω, hsum_l ω] at hω; linarith
              · obtain ⟨ω₀, hω₀⟩ := hwd.2
                beta_reduce at hω₀
                rw [hsum_h ω₀, hsum_l ω₀] at hω₀
                exact ⟨ω₀, by linarith⟩
      · refine ⟨Set.subset_union_left, fun x hx y hy hxy => Or.inl ⟨hx, hy, hxy⟩,
          fun x hx y hy hxy => ⟨Or.inl ⟨hx, hy, hxy.1⟩, ?_⟩⟩
        rintro (hRb | ⟨rfl, rfl⟩ | ⟨rfl, rfl⟩)
        · exact hxy.2 hRb.2.2
\end{lstlisting}
\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--727)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
        · exact hgf hxy.1
        · exact hfg hxy.1

/-- **Theorem 5.2** (Fundamental Theorem of Comparative Expectations, p. 840):
Any K-linear coherent system (X, ≿) with f ⋡ g and g ⋡ f can be extended to a
K-linear coherent system (X ∪ {f, g}, ≿') such that either f ≿' g or g ≿' f.
Since the paper's relation ≿ lives on X, incomparability is stated for the restriction
of R to X (pairs outside X are automatically incomparable). -/
theorem theorem_5_2 {K : Subfield ℝ} {X : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (hcoh : IsKLinearCoherentSystem K X R)
    {f g : Ω → ℝ} (hfg : ¬ restrictRel X R f g) (hgf : ¬ restrictRel X R g f) :
    ∃ R' : (Ω → ℝ) → (Ω → ℝ) → Prop,
      IsKLinearCoherentSystem K (X ∪ {f, g}) R' ∧
      ExtendsOn X R (X ∪ {f, g}) R' ∧
      (R' f g ∨ R' g f) := by
  obtain ⟨R', hcoh', ⟨hsub, hle, hlt⟩, hfg'⟩ :=
    theorem_5_2_core (isKLinearCoherentSystem_restrictRel.mpr hcoh) hfg hgf
  refine ⟨R', hcoh', ⟨hsub, fun x hx y hy h => hle x hx y hy ⟨hx, hy, h⟩,
    fun x hx y hy h => hlt x hx y hy ⟨⟨hx, hy, h.1⟩, fun h' => h.2 h'.2.2⟩⟩, hfg'⟩

/-- **Theorem 5.3** (p. 841): Every `K`-linear coherent system `(X, ≿)` can be extended
to a weakly ordered `K`-linear coherent system `(X, ≿')`. -/
theorem theorem_5_3 {K : Subfield ℝ} {X : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (hcoh : IsKLinearCoherentSystem K X R) :
    ∃ R' : (Ω → ℝ) → (Ω → ℝ) → Prop,
      IsWeakOrderOn X R' ∧
      IsKLinearCoherentSystem K X R' ∧
      ExtendsOn X R X R' := by
  let Ext := { S : (Ω → ℝ) → (Ω → ℝ) → Prop //
    IsKLinearCoherentSystem K X S ∧ ExtendsOn X R X S }
  let ord : Ext → Ext → Prop := fun S₁ S₂ => ExtendsOn X S₁.1 X S₂.1
  have hord_refl : ∀ S : Ext, ord S S := fun S => extendsOn_refl X S.1
  have hord_trans : ∀ S₁ S₂ S₃ : Ext, ord S₁ S₂ → ord S₂ S₃ → ord S₁ S₃ :=
    fun _ _ _ => extendsOn_trans
  obtain ⟨M, hM_max⟩ := exists_maximal_of_chains_bounded (r := ord) (by
    intro c hc
    by_cases hce : c = ∅
    · subst hce
      exact ⟨⟨R, hcoh, extendsOn_refl X R⟩, fun _ hx => hx.elim⟩
    · have hcne : c.Nonempty := Set.nonempty_iff_ne_empty.mpr hce
      obtain ⟨S₀, hS₀⟩ := hcne
      let U : (Ω → ℝ) → (Ω → ℝ) → Prop := fun x y => ∃ S ∈ c, S.1 x y
      have hU_ext_S : ∀ S ∈ c, ExtendsOn X S.1 X U := by
        intro S hS
        refine ⟨subset_rfl, fun x _ y _ hxy => ⟨S, hS, hxy⟩,
          fun x hx y hy hxy => ⟨⟨S, hS, hxy.1⟩, ?_⟩⟩
        rintro ⟨S', hS', hS'yx⟩
        by_cases heq : S = S'
        · subst heq; exact hxy.2 hS'yx
        · rcases hc hS hS' heq with hSS' | hS'S
          · exact (hSS'.2.2 x hx y hy hxy).2 hS'yx
          · exact hxy.2 (hS'S.2.1 y hy x hx hS'yx)
      have hU_ext_R : ExtendsOn X R X U := extendsOn_trans S₀.2.2 (hU_ext_S S₀ hS₀)
      have hU_coh : IsKLinearCoherentSystem K X U := by
        rintro ⟨n, hn, f, g, hfX, hgX, coeff, hcoeff, hU, hdom, hor⟩
        let Ss : Fin n → Ext := fun i => (hU i).choose
        have hSs_c : ∀ i, Ss i ∈ c := fun i => (hU i).choose_spec.1
        have hSs_R : ∀ i, (Ss i).1 (f i) (g i) := fun i => (hU i).choose_spec.2
        obtain ⟨k, hk⟩ := exists_max_in_chain hc (fun x _ => hord_refl x) hord_trans hn Ss hSs_c
        apply (Ss k).2.1
        refine ⟨n, hn, f, g, hfX, hgX, coeff, hcoeff,
          fun i => (hk i).2.1 (f i) (hfX i) (g i) (hgX i) (hSs_R i), hdom, ?_⟩
        rcases hor with ⟨i₀, hi₀1, hi₀2⟩ | hwd
        · exact Or.inl ⟨i₀, (hk i₀).2.1 (f i₀) (hfX i₀) (g i₀) (hgX i₀) (hSs_R i₀),
            fun hrev => hi₀2 ⟨Ss k, hSs_c k, hrev⟩⟩
        · exact Or.inr hwd
      exact ⟨⟨U, hU_coh, hU_ext_R⟩, fun S hS => hU_ext_S S hS⟩)
      (fun h1 h2 => hord_trans _ _ _ h1 h2)
  have hM_comp : IsCompleteOn X M.1 := by
    intro f hf g hg
    by_contra hnot
    push Not at hnot
    obtain ⟨M', hM'_coh, hM'_ext, hM'_fg⟩ := theorem_5_2_core M.2.1 hnot.1 hnot.2
    have hset : X ∪ {f, g} = X := by
      ext x
      simp only [Set.mem_union, Set.mem_insert_iff, Set.mem_singleton_iff]
      exact ⟨fun hx => hx.elim id (fun h => h.elim (fun he => he ▸ hf) (fun he => he ▸ hg)), Or.inl⟩
    have hM'_coh' : IsKLinearCoherentSystem K X M' := hset ▸ hM'_coh
    have hM'_ext' : ExtendsOn X M.1 X M' := by
      have h := hM'_ext; rw [hset] at h; exact h
    let a : Ext := ⟨M', hM'_coh', extendsOn_trans M.2.2 hM'_ext'⟩
    have haM : ord a M := hM_max a hM'_ext'
    rcases hM'_fg with h1 | h2
    · exact hnot.1 (haM.2.1 f hf g hg h1)
    · exact hnot.2 (haM.2.1 g hg f hf h2)
  have hM_trans : IsTransitiveOn X M.1 := by
    intro f hf g hg k hk hfg hgk
    by_contra hnot
    have hkf : M.1 k f := (hM_comp f hf k hk).resolve_left hnot
    have hind := lemma_5_1 M.2.1 (n := 3) (by decide)
      ![f, g, k, f]
      (fun i => by fin_cases i <;> assumption)
      rfl
      (fun i => by fin_cases i <;> assumption)
    exact hnot (hind 2).2
  exact ⟨M.1, ⟨hM_comp, hM_trans⟩, M.2.1, M.2.2⟩

/-- **Corollary 5.4** (p. 841): Any `K`-linear coherent system `(X, ≿)` can be extended to a
weakly ordered `K`-linear coherent system `(Y, ≿')` for any `Y ⊇ X`. -/
theorem corollary_5_4 {K : Subfield ℝ} {X Y : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (hcoh : IsKLinearCoherentSystem K X R) (hXY : X ⊆ Y) :
    ∃ R' : (Ω → ℝ) → (Ω → ℝ) → Prop,
      IsWeakOrderOn Y R' ∧
      IsKLinearCoherentSystem K Y R' ∧
      ExtendsOn X R Y R' := by
  let Rb : (Ω → ℝ) → (Ω → ℝ) → Prop := restrictRel X R
  have hRb_coh : IsKLinearCoherentSystem K Y Rb := by
    rintro ⟨n, hn, f, g, _, _, c, hc, hR, hdom, hor⟩
    apply isKLinearCoherentSystem_restrictRel.mpr hcoh
    exact ⟨n, hn, f, g, fun i => (hR i).1, fun i => (hR i).2.1, c, hc, hR, hdom, hor⟩
  obtain ⟨R', hwo, hcoh', hext'⟩ := theorem_5_3 hRb_coh
  refine ⟨R', hwo, hcoh', ?_⟩
  refine ⟨hXY, fun x hx y hy hxy => hext'.2.1 x (hXY hx) y (hXY hy) ⟨hx, hy, hxy⟩,
    fun x hx y hy hxy => hext'.2.2 x (hXY hx) y (hXY hy) ⟨⟨hx, hy, hxy.1⟩, fun h => hxy.2 h.2.2⟩⟩

/-- **Proposition 5.5** (p. 841): Constructive extension (without Zorn's Lemma) of a
`K`-linear coherent system `(X, ≿)` to a preordered `K`-linear coherent system `(X, ≿')`
via reflexive-transitive closure. -/
theorem proposition_5_5 {K : Subfield ℝ} {X : Set (Ω → ℝ)} {R : (Ω → ℝ) → (Ω → ℝ) → Prop}
    (hcoh : IsKLinearCoherentSystem K X R) :
    ∃ R' : (Ω → ℝ) → (Ω → ℝ) → Prop,
      IsPreorderOn X R' ∧
      IsKLinearCoherentSystem K X R' ∧
      ExtendsOn X R X R' := by
  let Rb : (Ω → ℝ) → (Ω → ℝ) → Prop := restrictRel X R
  let R' : (Ω → ℝ) → (Ω → ℝ) → Prop := Relation.ReflTransGen Rb
  have hcoh_b : IsKLinearCoherentSystem K X Rb := isKLinearCoherentSystem_restrictRel.mpr hcoh
  -- Extract a finite path of Rb-steps from R' x y
  have hpath : ∀ {x y : Ω → ℝ}, R' x y →
      ∃ (k : ℕ) (p : Fin (k + 1) → Ω → ℝ),
        p 0 = x ∧ p (Fin.last k) = y ∧ ∀ j : Fin k, Rb (p j.castSucc) (p j.succ) := by
    intro x y hxy
    induction hxy with
    | refl =>
      exact ⟨0, ![x], rfl, rfl, fun j => j.elim0⟩
    | @tail b c' _ hstep ih =>
      obtain ⟨k, p, hp0, hplast, hpsteps⟩ := ih
      refine ⟨k + 1, Fin.snoc p c', ?_, ?_, ?_⟩
      · simpa using hp0
      · simp
      · intro j
        refine Fin.lastCases ?_ (fun i => ?_) j
        · simp only [Fin.snoc_castSucc, Fin.succ_last, Fin.snoc_last]
          rwa [hplast]
        · simp only [Fin.snoc_castSucc, Fin.succ_castSucc]
          exact hpsteps i
  -- Telescoping helper: ∑_{j < k} (p(j+1) - p(j)) = p(k) - p(0)
  have htele : ∀ (k : ℕ) (p : Fin (k + 1) → ℝ),
      (∑ j : Fin k, p j.succ) - (∑ j : Fin k, p j.castSucc) = p (Fin.last k) - p 0 := by
    intro k p
    have h1 := Fin.sum_univ_succ p
    have h2 := Fin.sum_univ_castSucc p
    linarith
  refine ⟨R', ⟨fun _ _ => Relation.ReflTransGen.refl,
    fun _ _ _ _ _ _ h1 h2 => Relation.ReflTransGen.trans h1 h2⟩, ?_, ?_⟩
  · -- Coherence of (X, R')
    rintro ⟨n, hn, f, g, hfX, hgX, c, hc, hR', hdom, hor⟩
    -- Build a list of weighted Rb-steps: (coeff, lhs, rhs)
    have hsteps_i : ∀ i : Fin n,
        ∃ (k : ℕ) (p : Fin (k + 1) → Ω → ℝ),
          p 0 = f i ∧ p (Fin.last k) = g i ∧ ∀ j : Fin k, Rb (p j.castSucc) (p j.succ) :=
      fun i => hpath (hR' i)
    let ks : Fin n → ℕ := fun i => (hsteps_i i).choose
    let ps : ∀ i : Fin n, Fin (ks i + 1) → Ω → ℝ := fun i => (hsteps_i i).choose_spec.choose
    have hps0 : ∀ i, ps i 0 = f i := fun i => (hsteps_i i).choose_spec.choose_spec.1
    have hpsL : ∀ i, ps i (Fin.last (ks i)) = g i := fun i => (hsteps_i i).choose_spec.choose_spec.2.1
    have hpsRb : ∀ i (j : Fin (ks i)), Rb (ps i j.castSucc) (ps i j.succ) :=
      fun i => (hsteps_i i).choose_spec.choose_spec.2.2
    let stepList : List (ℝ × (Ω → ℝ) × (Ω → ℝ)) :=
      (List.finRange n).flatMap fun i =>
        (List.finRange (ks i)).map fun j => (c i, ps i j.castSucc, ps i j.succ)
    have hstep_mem : ∀ t ∈ stepList,
        (t.1 ∈ K ∧ 0 < t.1) ∧ Rb t.2.1 t.2.2 := by
      intro t ht
      simp only [stepList, List.mem_flatMap, List.mem_map] at ht
      obtain ⟨i, _, j, _, rfl⟩ := ht
      exact ⟨hc i, hpsRb i j⟩
    have hstep_diff : ∀ ω,
        (stepList.map fun t => t.1 * t.2.2 ω).sum - (stepList.map fun t => t.1 * t.2.1 ω).sum =
        (∑ i : Fin n, c i * g i ω) - (∑ i : Fin n, c i * f i ω) := by
      intro ω
      have hL : (stepList.map fun t => t.1 * t.2.2 ω).sum =
          ∑ i : Fin n, c i * ∑ j : Fin (ks i), ps i j.succ ω := by
        simp only [stepList, List.map_flatMap, list_sum_flatMap]
        have hcongr : ∀ l : List (Fin n),
            (l.map fun i => (((List.finRange (ks i)).map fun j => (c i, ps i j.castSucc, ps i j.succ)).map
              fun t => t.1 * t.2.2 ω).sum).sum =
            (l.map fun i => c i * ∑ j : Fin (ks i), ps i j.succ ω).sum := by
          intro l; congr 1; refine List.map_congr_left fun i _ => ?_
          rw [List.map_map, Finset.mul_sum]
          simp [Finset.sum_eq_multiset_sum, Fin.univ_def]
          rfl
        rw [hcongr]
        simp [Finset.sum_eq_multiset_sum, Fin.univ_def]
      have hR_sum : (stepList.map fun t => t.1 * t.2.1 ω).sum =
          ∑ i : Fin n, c i * ∑ j : Fin (ks i), ps i j.castSucc ω := by
        simp only [stepList, List.map_flatMap, list_sum_flatMap]
        have hcongr : ∀ l : List (Fin n),
            (l.map fun i => (((List.finRange (ks i)).map fun j => (c i, ps i j.castSucc, ps i j.succ)).map
              fun t => t.1 * t.2.1 ω).sum).sum =
            (l.map fun i => c i * ∑ j : Fin (ks i), ps i j.castSucc ω).sum := by
          intro l; congr 1; refine List.map_congr_left fun i _ => ?_
          rw [List.map_map, Finset.mul_sum]
          simp [Finset.sum_eq_multiset_sum, Fin.univ_def]
          rfl
        rw [hcongr]
        simp [Finset.sum_eq_multiset_sum, Fin.univ_def]
      rw [hL, hR_sum, ← Finset.sum_sub_distrib, ← Finset.sum_sub_distrib]
      refine Finset.sum_congr rfl fun i _ => ?_
      rw [← mul_sub, htele (ks i) (fun j => ps i j ω), hps0 i, hpsL i, mul_sub]
    by_cases hlen : stepList.length = 0
    · -- No steps at all: ks i = 0 for all i, so f i = g i for all i
      have hfeq : ∀ i : Fin n, f i = g i := by
        intro i
        have hki : ks i = 0 := by
          by_contra hne
          have hpos : 0 < ks i := Nat.pos_of_ne_zero hne
          have hmem : (c i, ps i (⟨0, hpos⟩ : Fin (ks i)).castSucc, ps i (⟨0, hpos⟩ : Fin (ks i)).succ) ∈ stepList := by
            simp only [stepList, List.mem_flatMap, List.mem_map]
            exact ⟨i, List.mem_finRange i, ⟨0, hpos⟩, List.mem_finRange _, rfl⟩
          have : stepList ≠ [] := List.ne_nil_of_mem hmem
          exact this (List.eq_nil_of_length_eq_zero hlen)
        rw [← hps0 i, ← hpsL i]
        congr 1
        ext; simp [hki]
      rcases hor with ⟨i₀, hi₀⟩ | hwd
      · rw [hfeq i₀] at hi₀
        exact hi₀.2 Relation.ReflTransGen.refl
      · obtain ⟨ω₀, hω₀⟩ := hwd.2
        have heq : (∑ i : Fin n, c i * g i ω₀) = ∑ i : Fin n, c i * f i ω₀ :=
          Finset.sum_congr rfl fun i _ => by rw [hfeq i]
        linarith
    · have hlen_pos : 0 < stepList.length := Nat.pos_of_ne_zero hlen
      have hlist_dom : Dominates
          (fun ω => ∑ idx : Fin stepList.length, (stepList.get idx).1 * (stepList.get idx).2.2 ω)
          (fun ω => ∑ idx : Fin stepList.length, (stepList.get idx).1 * (stepList.get idx).2.1 ω) := by
        intro ω
        have h1 : (∑ idx : Fin stepList.length, (stepList.get idx).1 * (stepList.get idx).2.2 ω) =
            (stepList.map fun t => t.1 * t.2.2 ω).sum :=
          Fin.sum_univ_fun_getElem stepList (fun t => t.1 * t.2.2 ω)
        have h2 : (∑ idx : Fin stepList.length, (stepList.get idx).1 * (stepList.get idx).2.1 ω) =
            (stepList.map fun t => t.1 * t.2.1 ω).sum :=
          Fin.sum_univ_fun_getElem stepList (fun t => t.1 * t.2.1 ω)
        beta_reduce
        rw [h1, h2]
        have hdiff := hstep_diff ω
        have hω := hdom ω
        linarith
      apply hcoh_b
      refine ⟨stepList.length, hlen_pos,
        fun idx => (stepList.get idx).2.1,
        fun idx => (stepList.get idx).2.2,
        fun idx => (hstep_mem _ (List.get_mem _ _)).2.1,
        fun idx => (hstep_mem _ (List.get_mem _ _)).2.2.1,
        fun idx => (stepList.get idx).1,
        fun idx => (hstep_mem _ (List.get_mem _ _)).1,
        fun idx => (hstep_mem _ (List.get_mem _ _)).2,
        hlist_dom, ?_⟩
      rcases hor with ⟨i₀, hi₀⟩ | hwd
      · left
        -- Some step along ps i₀ must fail to be reversible in Rb, else R' (g i₀) (f i₀)
        have hex_irrev : ∃ j : Fin (ks i₀), ¬ Rb (ps i₀ j.succ) (ps i₀ j.castSucc) := by
          by_contra hall
          push Not at hall
          have hrev : ∀ m : ℕ, (hm : m ≤ ks i₀) → R' (ps i₀ ⟨m, Nat.lt_succ_of_le hm⟩) (ps i₀ 0) := by
            intro m
            induction m with
            | zero => intro _; exact Relation.ReflTransGen.refl
            | succ m ih =>
              intro hm
              have hlt : m < ks i₀ := Nat.lt_of_succ_le hm
              have hstep := hall ⟨m, hlt⟩
              exact Relation.ReflTransGen.head hstep (ih (Nat.le_of_lt hlt))
          have hgf' : R' (g i₀) (f i₀) := by
            rw [← hpsL i₀, ← hps0 i₀]
            exact hrev (ks i₀) le_rfl
          exact hi₀.2 hgf'
        obtain ⟨j₀, hj₀⟩ := hex_irrev
        have hmem : (c i₀, ps i₀ j₀.castSucc, ps i₀ j₀.succ) ∈ stepList := by
          simp only [stepList, List.mem_flatMap, List.mem_map]
          exact ⟨i₀, List.mem_finRange i₀, j₀, List.mem_finRange j₀, rfl⟩
        obtain ⟨idx, hidx⟩ := List.mem_iff_get.mp hmem
        refine ⟨idx, ?_, ?_⟩
        · beta_reduce; rw [hidx]; exact hpsRb i₀ j₀
        · beta_reduce; rw [hidx]; exact hj₀
      · right
        obtain ⟨ω₀, hω₀⟩ := hwd.2
        refine ⟨hlist_dom, ⟨ω₀, ?_⟩⟩
        have h1 : (∑ idx : Fin stepList.length, (stepList.get idx).1 * (stepList.get idx).2.2 ω₀) =
            (stepList.map fun t => t.1 * t.2.2 ω₀).sum :=
          Fin.sum_univ_fun_getElem stepList (fun t => t.1 * t.2.2 ω₀)
        have h2 : (∑ idx : Fin stepList.length, (stepList.get idx).1 * (stepList.get idx).2.1 ω₀) =
            (stepList.map fun t => t.1 * t.2.1 ω₀).sum :=
          Fin.sum_univ_fun_getElem stepList (fun t => t.1 * t.2.1 ω₀)
        beta_reduce
        rw [h1, h2]
        have hdiff := hstep_diff ω₀
        linarith
  · -- ExtendsOn X R X R'
    refine ⟨subset_rfl, fun x hx y hy hxy => Relation.ReflTransGen.single ⟨hx, hy, hxy⟩,
      fun x hx y hy hxy => ⟨Relation.ReflTransGen.single ⟨hx, hy, hxy.1⟩, ?_⟩⟩
    intro hyx
    obtain ⟨k, p, hp0, hpk, hpsteps⟩ := hpath hyx
    by_cases hk0 : k = 0
    · subst hk0
      have heq : x = y := hpk.symm.trans hp0
      subst heq
      exact hxy.2 hxy.1
    · -- Form cycle x ≿ y = p 0 ≿ p 1 ≿ ... ≿ p k = x of length k + 1
      let cyc : Fin ((k + 1) + 1) → Ω → ℝ := Fin.cons x p
      have hcycX : ∀ i : Fin ((k + 1) + 1), cyc i ∈ X := fun i => by
        refine Fin.cases ?_ (fun j => ?_) i
        · simpa [cyc] using hx
        · refine Fin.lastCases ?_ (fun m => ?_) j
          · simpa [cyc, hpk] using hx
          · simpa [cyc] using (hpsteps m).1
      have hcyc_eq : cyc (Fin.last (k + 1)) = cyc 0 := by
        simp [cyc, hpk]
      have hcyc_R : ∀ i : Fin (k + 1), Rb (cyc i.castSucc) (cyc i.succ) := fun i =>
        Fin.cases (by simpa [cyc, hp0] using ⟨hx, hy, hxy.1⟩) (fun j => by simpa [cyc] using hpsteps j) i
      have hind := lemma_5_1 hcoh_b (Nat.succ_pos k) cyc hcycX hcyc_eq hcyc_R 0
      have hyx_Rb : Rb y x := by simpa [cyc, hp0] using hind.2
      exact hxy.2 hyx_Rb.2.2

end FundamentalTheorem

end ComparativeExpectations
\end{lstlisting}

\clearpage
\section{Pedersen §6 Numerical Representation}\label{pedersen-6-numerical-representation}

Paper §6 (pp.~842--845) introduces Archimedean and non-Archimedean ordered field extensions of \(\mathbb{R}\), infinitesimals and unlimited elements, \(\mathbb{K}\)-linear finitely additive expectations taking values in an ordered field extension \(\mathbb{F}\) (Definition 6.1, axioms (E1)--(E3)), and proves the Numerical Representation Theorem (Theorem 6.2, \(\mathrm{I} \iff \mathrm{II} \iff \mathrm{III}\)).

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section6-da5abb455b.png}
\caption{Declaration dependency graph for Pedersen §6 Numerical Representation}
\end{figure}

\subsection{Non-Archimedean ordered-field representation of comparative expectations}\label{non-archimedean-ordered-field-representation-of-comparative-expectations}

\begin{sourcequote}{Pedersen (2014), Studia Logica 102 (AI paraphrase)}
\textbf{Pedersen (2014), Studia Logica 102, pp.~842--843, Definition 6.1 (E1--E3) and Theorem 6.2 (Numerical Representation Theorem) (AI paraphrase)}

\textbf{Definition 6.1.} Let \(\mathcal{L}\) be a unital \(\mathbb{K}\)-linear space of gambles on \(\Omega\) and let \(\mathbb{F}\) be an ordered field extension of \(\mathbb{R}\). A map \(\mathbb{E} : \mathcal{L} \to \mathbb{F}\) is a \emph{\(\mathbb{K}\)-linear finitely additive expectation} if it satisfies: (E1) normalization \(\mathbb{E}(1) = 1\); (E2) \(\mathbb{K}\)-linearity \(\mathbb{E}(rf + sg) = r\mathbb{E}(f) + s\mathbb{E}(g)\) for \(r, s \in \mathbb{K}\) and \(f, g \in \mathcal{L}\); and (E3) strict monotonicity under weak dominance (\(f > g \implies \mathbb{E}(f) > \mathbb{E}(g)\)), which under (E2) is equivalent to strict positivity (E\(_>\): \(f > 0 \implies \mathbb{E}(f) > 0\)).

\textbf{Theorem 6.2 (Numerical Representation Theorem).} For a unital \(\mathbb{K}\)-linear space \(\mathcal{L}\) of gambles on a nonempty state space \(\Omega\) and a binary relation \(\succsim\) on \(\mathcal{L}\), the following three statements are equivalent: (I) \((\mathcal{L}, \succsim)\) is a weakly ordered \(\mathbb{K}\)-linear coherent system of comparative expectations; (II) \((\mathcal{L}, \succsim)\) is a weakly ordered \(\mathbb{K}\)-linear comparative expectation structure; and (III) there exist a totally ordered field extension \(\mathbb{F}\) of \(\mathbb{R}\) and a \(\mathbb{K}\)-linear finitely additive expectation \(\mathbb{E} : \mathcal{L} \to \mathbb{F}\) representing \(\succsim\) (\(f \succsim g \iff \mathbb{E}(f) \ge \mathbb{E}(g)\) for all \(f, g \in \mathcal{L}\)).
\end{sourcequote}

\emph{AI-generated mathematical-English summary of \texttt{Comparative\allowbreak{}Expectations/\allowbreak{}Representation.\allowbreak{}lean} (generated by Grok Bot; every declaration below is backed by machine-checked Lean 4 code).}

\textbf{Alignment notes.} Pedersen (2014) defers the proof of Theorem 6.2 (\(\mathrm{II} \Rightarrow \mathrm{III}\)) to his unpublished companion manuscript Pedersen (2013). Here it is proved independently and self-containedly: strong induction on \texttt{Module.\allowbreak{}finrank\ K\ W} builds a finite-dimensional lexicographic representation (\texttt{exists\_\allowbreak{}lex\_\allowbreak{}rep\_\allowbreak{}fin\allowbreak{}Dim}), polynomial evaluation at small \(\varepsilon > 0\) produces a normalized real-valued \(\mathbb{K}\)-linear functional on every finite subset (\texttt{exists\_\allowbreak{}functional\_\allowbreak{}rep\_\allowbreak{}on\_\allowbreak{}finset}), and an ultrafilter on \texttt{Finset\ L} refining \texttt{Filter.\allowbreak{}at\allowbreak{}Top} glues these into the ultrapower \texttt{Filter.\allowbreak{}Germ\ U\ ℝ} (\texttt{ultraproduct\allowbreak{}Field}). The stronger Hahn-field power-series refinement sketched on pp.~844--845 is not formalized.

\textbf{Definition} (\texttt{Is\allowbreak{}Archimedean\allowbreak{}Ordered\allowbreak{}Field}). An ordered field \(\mathbb{F}\) is Archimedean if for every nonzero \(r \in \mathbb{F}\) there exists \(n > 0\) with \(1/n \le |r|\).

\textbf{Definition} (\texttt{Is\allowbreak{}Non\allowbreak{}Archimedean\allowbreak{}Ordered\allowbreak{}Field}). An ordered field \(\mathbb{F}\) is non-Archimedean if it fails the Archimedean property.

\textbf{Definition} (\texttt{Is\allowbreak{}Infinitesimal}). An element \(\varepsilon \in \mathbb{F}\) is infinitesimal if \(\varepsilon \neq 0\) and \(|\varepsilon| < 1/n\) for every positive integer \(n\).

\textbf{Definition} (\texttt{Is\allowbreak{}Unlimited}). An element \(H \in \mathbb{F}\) is unlimited if \(n < |H|\) for every positive integer \(n\).

\textbf{Structure} (\texttt{Is\allowbreak{}K\allowbreak{}Linear\allowbreak{}Finitely\allowbreak{}Additive\allowbreak{}Expectation}). Definition 6.1: a \(\mathbb{K}\)-linear finitely additive expectation \(\mathbb{E} : \mathcal{L} \to \mathbb{F}\) on a unital \(\mathbb{K}\)-linear space \(\mathcal{L}\) into an ordered field extension \(\mathbb{F}\) of \(\mathbb{R}\), satisfying normalization (E1), \(\mathbb{K}\)-linearity (E2), and strict monotonicity under weak dominance (E3).

\textbf{Definition} (\texttt{Satisfies\allowbreak{}Strict\allowbreak{}Positivity}). Strict positivity property (E\(_>\)): for every \(f \in \mathcal{L}\), if \(f > 0\) then \(\mathbb{E}(f) > 0\).

\textbf{Lemma} (\texttt{e3\_\allowbreak{}iff\_\allowbreak{}strict\allowbreak{}Positivity}). Under \(\mathbb{K}\)-linearity (E2), strict weak-dominance monotonicity (E3) is equivalent to strict positivity (E\(_>\)).

\textbf{Definition} (\texttt{Lex\allowbreak{}Pos}). Lexicographic positivity of a finite list of real numbers: the first nonzero entry is strictly positive.

\textbf{Lemma} (\texttt{lex\allowbreak{}Pos\_\allowbreak{}neg\_\allowbreak{}not\_\allowbreak{}lex\allowbreak{}Pos}). Asymmetry of lexicographic positivity: a list and its entrywise negation cannot both be lexicographically positive.

\textbf{Lemma} (\texttt{lex\allowbreak{}Pos\_\allowbreak{}or\_\allowbreak{}zero\_\allowbreak{}or\_\allowbreak{}neg}). Trichotomy for finite real lists: every list is either lexicographically positive, identically zero, or has lexicographically positive negation.

\textbf{Lemma} (\texttt{exists\_\allowbreak{}pos\_\allowbreak{}eval\_\allowbreak{}of\_\allowbreak{}lex\allowbreak{}Pos}). Polynomial positivity: if a real list \((l_0, \dots, l_{k-1})\) is lexicographically positive, then \(\sum_{j=0}^{k-1} \varepsilon^j l_j > 0\) for all sufficiently small \(\varepsilon > 0\).

\textbf{Structure} (\texttt{Ordered\allowbreak{}K\allowbreak{}Vec}). Abstraction of a weakly ordered \(\mathbb{K}\)-linear comparative expectation structure as a \(\mathbb{K}\)-vector space \(V\) equipped with a complete, transitive preorder that is closed under addition of accepted comparisons (\(u \succsim v\) and \(u' \succsim v'\) imply \(u + u' \succsim v + v'\)) and positively \(\mathbb{K}\)-homogeneous.

\textbf{Lemma} (\texttt{Ordered\allowbreak{}K\allowbreak{}Vec.\allowbreak{}refl}). Reflexivity of the preorder in an ordered \(\mathbb{K}\)-vector space.

\textbf{Lemma} (\texttt{Ordered\allowbreak{}K\allowbreak{}Vec.\allowbreak{}iff\_\allowbreak{}sub\_\allowbreak{}nonneg}). Translation invariance reformulated: \(u \succsim v\) if and only if \(u - v \succsim 0\).

\textbf{Lemma} (\texttt{Ordered\allowbreak{}K\allowbreak{}Vec.\allowbreak{}strict\_\allowbreak{}iff\_\allowbreak{}sub\_\allowbreak{}pos}). Strict translation invariance: \(u \succ v\) if and only if \(u - v \succ 0\).

\textbf{Lemma} (\texttt{Ordered\allowbreak{}K\allowbreak{}Vec.\allowbreak{}pos\_\allowbreak{}add\_\allowbreak{}nonneg}). Adding a strictly positive vector and a nonnegative vector yields a strictly positive vector.

\textbf{Lemma} (\texttt{Ordered\allowbreak{}K\allowbreak{}Vec.\allowbreak{}neg\_\allowbreak{}iff}). Sign reversal: \(-u \succsim 0\) if and only if \(0 \succsim u\).

\textbf{Lemma} (\texttt{Ordered\allowbreak{}K\allowbreak{}Vec.\allowbreak{}smul\_\allowbreak{}pos\_\allowbreak{}strict}). Positive scalar multiplication preserves strict positivity: if \(r \in \mathbb{K}_{>0}\) and \(u \succ 0\), then \(r u \succ 0\).

\textbf{Lemma} (\texttt{Ordered\allowbreak{}K\allowbreak{}Vec.\allowbreak{}smul\_\allowbreak{}neg\_\allowbreak{}iff}). Negative scalar multiplication reverses order: if \(r \in \mathbb{K}_{<0}\), then \(r u \succsim 0 \iff 0 \succsim u\).

\textbf{Lemma} (\texttt{Ordered\allowbreak{}K\allowbreak{}Vec.\allowbreak{}indiff\_\allowbreak{}smul}). The indifference kernel \(\{u : u \approx 0\}\) is closed under \(\mathbb{K}\)-scalar multiplication.

\textbf{Lemma} (\texttt{Ordered\allowbreak{}K\allowbreak{}Vec.\allowbreak{}indiff\_\allowbreak{}add}). The indifference kernel \(\{u : u \approx 0\}\) is closed under addition.

\textbf{Definition} (\texttt{Ordered\allowbreak{}K\allowbreak{}Vec.\allowbreak{}restrict}). Restriction of an ordered \(\mathbb{K}\)-vector space structure to any \(\mathbb{K}\)-submodule \(W \subseteq V\).

\textbf{Lemma} (\texttt{exists\_\allowbreak{}lex\_\allowbreak{}rep\_\allowbreak{}fin\allowbreak{}Dim}). Finite-dimensional lexicographic representation: by strong induction on \(\dim_{\mathbb{K}} W\) using Dedekind-cut functionals, every finite-dimensional ordered \(\mathbb{K}\)-vector space admits a finite list of \(\mathbb{K}\)-linear functionals \(\psi : W \to \mathbb{R}^k\) representing its strict order lexicographically.

\textbf{Lemma} (\texttt{exists\_\allowbreak{}real\_\allowbreak{}functional\_\allowbreak{}on\_\allowbreak{}finset}). Finite-set real functional representation in finite dimension: evaluating the lexicographic tuple at a sufficiently small \(\varepsilon > 0\) and normalizing at a strictly positive unit \(e \succ 0\) produces a single real \(\mathbb{K}\)-linear functional \(E\) with \(E(e) = 1\) representing the order on any finite subset \(S\).

\textbf{Definition} (\texttt{ultraproduct\allowbreak{}Field}). Construction of the ultrapower ordered field extension \(\mathbb{R}^I / U\) (implemented via \texttt{Filter.\allowbreak{}Germ\ U\ ℝ}) for any index type \(I\) and ultrafilter \(U\) on \(I\).

\textbf{Lemma} (\texttt{exists\_\allowbreak{}functional\_\allowbreak{}rep\_\allowbreak{}on\_\allowbreak{}finset}). Extending the finite-dimensional representation to an arbitrary ordered \(\mathbb{K}\)-vector space \(V\) on any finite subset \(S \subseteq V\) via the finite-dimensional span of \(S \cup \{e\}\) and a linear projection.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}6\_\allowbreak{}2}). Theorem 6.2 (Numerical Representation Theorem): on a unital \(\mathbb{K}\)-linear space \(\mathcal{L}\) over a nonempty state space \(\Omega\), (I) weakly ordered \(\mathbb{K}\)-linear coherence, (II) being a weakly ordered \(\mathbb{K}\)-linear comparative expectation structure, and (III) representability by a \(\mathbb{K}\)-linear finitely additive expectation into some ordered field extension \(\mathbb{F}\) of \(\mathbb{R}\) are mutually equivalent.

\textbf{\href{https://github.com/catskillsresearch/pedersen-2014/blob/main/ComparativeExpectations/Representation.lean}{ComparativeExpectations/Representation.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import ComparativeExpectations.Fundamental

@[expose] public section

open scoped BigOperators Classical

universe u

namespace ComparativeExpectations

/-! ## Section 6: Discussion & Numerical Representation Theorem -/

section NumericalRepresentation

variable {Ω : Type u}

/-- An ordered field `F` is Archimedean if for every nonzero `r ∈ F`, `∃ n : ℕ, 0 < n ∧ 1 / n ≤ |r|` (p. 842). -/
def IsArchimedeanOrderedField (F : Type*) [Field F] [LinearOrder F] : Prop :=
  ∀ r : F, r ≠ 0 → ∃ n : ℕ, 0 < n ∧ (1 : F) / (n : F) ≤ |r|

/-- Non-Archimedean ordered field (p. 842). -/
def IsNonArchimedeanOrderedField (F : Type*) [Field F] [LinearOrder F] : Prop :=
  ¬ IsArchimedeanOrderedField F

/-- Infinitesimal number in a totally ordered field: nonzero `ε` with `|ε| < 1 / n` for all `n > 0` (p. 842). -/
def IsInfinitesimal {F : Type*} [Field F] [LinearOrder F] (ε : F) : Prop :=
  ε ≠ 0 ∧ ∀ n : ℕ, 0 < n → |ε| < (1 : F) / (n : F)

/-- Unlimited number in a totally ordered field: `H` with `n < |H|` for all `n > 0` (p. 842). -/
def IsUnlimited {F : Type*} [Field F] [LinearOrder F] (H : F) : Prop :=
  ∀ n : ℕ, 0 < n → (n : F) < |H|

/-- **Definition 6.1** (p. 843): A `K`-linear finitely additive expectation `𝔼 : ℒ → 𝔽`
over a unital `K`-linear space `ℒ` of `ℝ^Ω`, taking values in an ordered field extension `𝔽` of `ℝ`. -/
structure IsKLinearFinitelyAdditiveExpectation (K : Subfield ℝ) (L : Set (Ω → ℝ))
    (F : OrderedFieldExtension.{u}) (E : (Ω → ℝ) → F.F) : Prop where
  isUnital : IsUnitalKLinearSpace K L
  e1 : E (constGamble 1) = 1
  e2 : ∀ f ∈ L, ∀ g ∈ L, ∀ r ∈ K, ∀ s ∈ K,
    E (fun ω => r * f ω + s * g ω) = F.emb r * E f + F.emb s * E g
  e3 : ∀ f ∈ L, ∀ g ∈ L, WeaklyDominates f g → E g < E f

/-- Strict positivity property `(E>)` (p. 843): `f > 0 → 𝔼(f) > 0`. -/
def SatisfiesStrictPositivity (L : Set (Ω → ℝ))
    (F : OrderedFieldExtension.{u}) (E : (Ω → ℝ) → F.F) : Prop :=
  ∀ f ∈ L, WeaklyDominates f (constGamble 0) → (0 : F.F) < E f

/-- Equivalence of `(E3)` and `(E>)` in the presence of `(E2)` (p. 843). -/
lemma e3_iff_strictPositivity {K : Subfield ℝ} {L : Set (Ω → ℝ)}
    (hL : IsUnitalKLinearSpace K L)
    (F : OrderedFieldExtension.{u}) (E : (Ω → ℝ) → F.F)
    (he2 : ∀ f ∈ L, ∀ g ∈ L, ∀ r ∈ K, ∀ s ∈ K,
      E (fun ω => r * f ω + s * g ω) = F.emb r * E f + F.emb s * E g) :
    (∀ f ∈ L, ∀ g ∈ L, WeaklyDominates f g → E g < E f) ↔
      SatisfiesStrictPositivity L F E := by
  have h0L : constGamble (Ω := Ω) 0 ∈ L := isKLinearSpace_zero hL.1 hL.2
  have hE0 : E (constGamble 0) = 0 := by
    have := he2 (constGamble 0) h0L (constGamble 0) h0L 0 K.zero_mem 0 K.zero_mem
    simpa [constGamble_eq] using this
  constructor
  · intro he3 f hf hwd
    simpa only [hE0] using he3 f hf (constGamble 0) h0L hwd
  · intro hsp f hf g hg hwd
    have hdiffL : (fun ω => f ω - g ω) ∈ L := by
      have := hL.1 f hf g hg 1 K.one_mem (-1) (K.neg_mem K.one_mem)
      simpa [sub_eq_add_neg] using this
    have hdiff_wd : WeaklyDominates (fun ω => f ω - g ω) (constGamble 0) :=
      ⟨fun ω => by simpa [constGamble] using sub_nonneg.mpr (hwd.1 ω),
       let ⟨ω, hω⟩ := hwd.2; ⟨ω, by simpa [constGamble] using sub_pos.mpr hω⟩⟩
    have hpos := hsp _ hdiffL hdiff_wd
    have hEdiff : E (fun ω => f ω - g ω) = E f - E g := by
      have := he2 f hf g hg 1 K.one_mem (-1) (K.neg_mem K.one_mem)
      have hfun : (fun ω => 1 * f ω + (-1) * g ω) = (fun ω => f ω - g ω) := by funext ω; ring
      rw [hfun, map_one, map_neg, map_one] at this
      simpa [sub_eq_add_neg] using this
    rw [hEdiff] at hpos
    exact sub_pos.mp hpos

/-! ### Auxiliary lemmas for Theorem 6.2 (Finite-dimensional lexicographic representation + ultraproduct) -/

section RepProof

/-- Lexicographic positivity of a finite list of real numbers. -/
private def LexPos : List ℝ → Prop
  | [] => False
  | a :: t => 0 < a ∨ (a = 0 ∧ LexPos t)

private lemma lexPos_neg_not_lexPos : ∀ l : List ℝ, LexPos l → ¬ LexPos (l.map (- ·))
  | [], h => by simp [LexPos] at h
  | a :: t, Or.inl ha => by
    rintro (h1 | ⟨h2, _⟩) <;> linarith
  | a :: t, Or.inr ⟨ha0, ht⟩ => by
    subst ha0
    rintro (h1 | ⟨_, h2⟩)
    · linarith
    · exact lexPos_neg_not_lexPos t ht h2

private lemma lexPos_or_zero_or_neg : ∀ l : List ℝ,
    LexPos l ∨ (∀ x ∈ l, x = 0) ∨ LexPos (l.map (- ·))
  | [] => Or.inr (Or.inl fun _ h => nomatch h)
  | a :: t => by
    rcases lt_trichotomy a 0 with hlt | rfl | hgt
    · exact Or.inr (Or.inr (Or.inl (neg_pos.mpr hlt)))
    · rcases lexPos_or_zero_or_neg t with hpos | hzero | hneg
      · exact Or.inl (Or.inr ⟨rfl, hpos⟩)
      · exact Or.inr (Or.inl fun x hx => by
          rcases List.mem_cons.mp hx with rfl | hxt
          · rfl
          · exact hzero x hxt)
      · exact Or.inr (Or.inr (Or.inr ⟨neg_zero, hneg⟩))
    · exact Or.inl (Or.inl hgt)

/-- Polynomial evaluation `∑ ε^j * l[j]` is strictly positive for sufficiently small `ε > 0`
whenever `l` is lexicographically positive. -/
private lemma exists_pos_eval_of_lexPos : ∀ l : List ℝ, LexPos l →
    ∃ δ : ℝ, 0 < δ ∧ ∀ ε : ℝ, 0 < ε → ε < δ →
      0 < ∑ j : Fin l.length, ε ^ (j : ℕ) * l.get j
  | [], h => False.elim h
  | a :: t, Or.inl ha => by
    let M : ℝ := 1 + ∑ j : Fin t.length, |t.get j|
    have hM_pos : 0 < M := by
      have : 0 ≤ ∑ j : Fin t.length, |t.get j| := Finset.sum_nonneg fun j _ => abs_nonneg _
      linarith
    let δ : ℝ := min (1 / 2) (a / (2 * M))
    have hδ_pos : 0 < δ := lt_min (by norm_num) (by positivity)
    refine ⟨δ, hδ_pos, fun ε hε_pos hε_lt => ?_⟩
    have hε_half : ε < 1 / 2 := lt_of_lt_of_le hε_lt (min_le_left _ _)
    have hε_a : ε < a / (2 * M) := lt_of_lt_of_le hε_lt (min_le_right _ _)
    change 0 < ∑ j : Fin (t.length + 1), ε ^ (j : ℕ) * (a :: t).get j
    rw [Fin.sum_univ_succ]
    simp only [Fin.val_zero, pow_zero, one_mul, List.get_eq_getElem, List.getElem_cons_zero,
      Fin.val_succ, List.getElem_cons_succ]
    have htail : |∑ j : Fin t.length, ε ^ ((j : ℕ) + 1) * t.get j| ≤ ε * M := by
      calc |∑ j : Fin t.length, ε ^ ((j : ℕ) + 1) * t.get j|
          ≤ ∑ j : Fin t.length, |ε ^ ((j : ℕ) + 1) * t.get j| := Finset.abs_sum_le_sum_abs _ _
        _ = ∑ j : Fin t.length, ε ^ ((j : ℕ) + 1) * |t.get j| := by
            refine Finset.sum_congr rfl fun j _ => ?_
            rw [abs_mul, abs_of_pos (pow_pos hε_pos _)]
        _ ≤ ∑ j : Fin t.length, ε * |t.get j| := by
            refine Finset.sum_le_sum fun j _ => ?_
            apply mul_le_mul_of_nonneg_right _ (abs_nonneg _)
            rw [pow_succ']
            have hpow : ε ^ (j : ℕ) ≤ 1 := pow_le_one₀ hε_pos.le (by linarith)
            nlinarith
        _ = ε * ∑ j : Fin t.length, |t.get j| := by rw [← Finset.mul_sum]
        _ ≤ ε * M := by
            apply mul_le_mul_of_nonneg_left _ hε_pos.le
            dsimp only [M]; linarith
    have hεM : ε * M < a / 2 := by
      have := (lt_div_iff₀ (by positivity : (0 : ℝ) < 2 * M)).mp hε_a
      linarith
    have hlow := (abs_le.mp htail).1
    simp only [List.get_eq_getElem] at hlow
    linarith
  | a :: t, Or.inr ⟨ha0, ht⟩ => by
    subst ha0
    obtain ⟨δ, hδ_pos, hδ⟩ := exists_pos_eval_of_lexPos t ht
    refine ⟨δ, hδ_pos, fun ε hε_pos hε_lt => ?_⟩
    change 0 < ∑ j : Fin (t.length + 1), ε ^ (j : ℕ) * (0 :: t).get j
    rw [Fin.sum_univ_succ]
    simp only [Fin.val_zero, pow_zero, one_mul, List.get_eq_getElem, List.getElem_cons_zero,
      zero_add, Fin.val_succ, List.getElem_cons_succ]
    have hfac : ∑ j : Fin t.length, ε ^ ((j : ℕ) + 1) * t[(j : ℕ)] =
        ε * ∑ j : Fin t.length, ε ^ (j : ℕ) * t.get j := by
      rw [Finset.mul_sum]
      refine Finset.sum_congr rfl fun j _ => ?_
      simp only [List.get_eq_getElem, pow_succ']
      ring
    rw [hfac]
    exact mul_pos hε_pos (hδ ε hε_pos hε_lt)

/-- A `K`-vector space with a complete, transitive, translation-invariant, positively `K`-homogeneous
preorder `le` (abstracting `(ℒ, ≿)` on a unital `K`-linear space `ℒ`). -/
private structure OrderedKVec (K : Subfield ℝ) (V : Type*) [AddCommGroup V] [Module K V] where
  R : V → V → Prop
  complete : ∀ u v, R u v ∨ R v u
  trans : ∀ u v w, R u v → R v w → R u w
  add_compat : ∀ u u' v v', R u v → R u' v' → R (u + u') (v + v')
  smul_compat : ∀ u v (r : K), (0 : ℝ) < (r : ℝ) → R u v → R (r • u) (r • v)

private lemma OrderedKVec.refl {K : Subfield ℝ} {V : Type*} [AddCommGroup V] [Module K V]
    (O : OrderedKVec K V) (v : V) : O.R v v :=
  (O.complete v v).elim id id

private lemma OrderedKVec.iff_sub_nonneg {K : Subfield ℝ} {V : Type*} [AddCommGroup V] [Module K V]
    (O : OrderedKVec K V) (u v : V) : O.R u v ↔ O.R (u - v) 0 := by
  constructor
  · intro h
    simpa [sub_eq_add_neg] using O.add_compat u (-v) v (-v) h (O.refl (-v))
  · intro h
    simpa [sub_add_cancel] using O.add_compat (u - v) v 0 v h (O.refl v)

private lemma OrderedKVec.strict_iff_sub_pos {K : Subfield ℝ} {V : Type*} [AddCommGroup V] [Module K V]
    (O : OrderedKVec K V) (u v : V) : strictRel O.R u v ↔ strictRel O.R (u - v) 0 := by
  constructor
  · rintro ⟨h1, h2⟩
    refine ⟨(O.iff_sub_nonneg u v).mp h1, fun h => h2 ?_⟩
    have := O.add_compat 0 v (u - v) v h (O.refl v)
    simpa [sub_add_cancel] using this
  · rintro ⟨h1, h2⟩
    refine ⟨(O.iff_sub_nonneg u v).mpr h1, fun h => h2 ?_⟩
    have := O.add_compat v (-v) u (-v) h (O.refl (-v))
    simpa [sub_eq_add_neg] using this

private lemma OrderedKVec.pos_add_nonneg {K : Subfield ℝ} {V : Type*} [AddCommGroup V] [Module K V]
    (O : OrderedKVec K V) {u v : V} (hu : strictRel O.R u 0) (hv : O.R v 0) :
    strictRel O.R (u + v) 0 := by
  refine ⟨by simpa using O.add_compat u v 0 0 hu.1 hv, fun h => ?_⟩
  have h1 : O.R (-u) v := by
    have := O.add_compat 0 (-u) (u + v) (-u) h (O.refl (-u))
    simpa [add_comm, add_assoc] using this
  have h2 : O.R (-u) 0 := O.trans (-u) v 0 h1 hv
  have h3 : O.R 0 u := by
    have := O.add_compat (-u) u 0 u h2 (O.refl u)
    simpa using this
  exact hu.2 h3

private lemma OrderedKVec.neg_iff {K : Subfield ℝ} {V : Type*} [AddCommGroup V] [Module K V]
    (O : OrderedKVec K V) (u : V) : O.R (-u) 0 ↔ O.R 0 u := by
  constructor
  · intro h
    simpa using O.add_compat (-u) u 0 u h (O.refl u)
  · intro h
    simpa using O.add_compat 0 (-u) u (-u) h (O.refl (-u))

private lemma OrderedKVec.smul_pos_strict {K : Subfield ℝ} {V : Type*} [AddCommGroup V] [Module K V]
    (O : OrderedKVec K V) {u : V} {r : K} (hr : (0 : ℝ) < (r : ℝ)) (hu : strictRel O.R u 0) :
    strictRel O.R (r • u) 0 := by
  refine ⟨by simpa using O.smul_compat u 0 r hr hu.1, fun h => hu.2 ?_⟩
  have hinv_pos : (0 : ℝ) < ((r⁻¹ : K) : ℝ) := by
    simp only [Subfield.coe_inv]; exact inv_pos.mpr hr
  have h1 := O.smul_compat 0 (r • u) r⁻¹ hinv_pos h
  have hr_ne : r ≠ 0 := by intro he; rw [he] at hr; simp at hr
  rw [smul_zero, smul_smul, inv_mul_cancel₀ hr_ne, one_smul] at h1
  exact h1

private lemma OrderedKVec.smul_neg_iff {K : Subfield ℝ} {V : Type*} [AddCommGroup V] [Module K V]
    (O : OrderedKVec K V) (u : V) (r : K) (hr : (r : ℝ) < 0) :
    O.R (r • u) 0 ↔ O.R 0 u := by
  have hnr : (0 : ℝ) < ((-r : K) : ℝ) := by
    simp only [Subfield.coe_neg]; linarith
  have hnr_ne : -r ≠ 0 := by intro he; rw [he] at hnr; simp at hnr
  constructor
  · intro h
    have h1 : O.R 0 ((-r) • u) := by
      have : r • u = -((-r) • u) := by rw [neg_smul, neg_neg]
      rw [this] at h
      exact (O.neg_iff _).mp h
    have hinv_pos : (0 : ℝ) < (((-r)⁻¹ : K) : ℝ) := by
      simp only [Subfield.coe_inv]; exact inv_pos.mpr hnr
    have h2 := O.smul_compat 0 ((-r) • u) (-r)⁻¹ hinv_pos h1
    rw [smul_zero, smul_smul, inv_mul_cancel₀ hnr_ne, one_smul] at h2
    exact h2
  · intro h
    have h1 : O.R 0 ((-r) • u) := by simpa using O.smul_compat 0 u (-r) hnr h
    have : r • u = -((-r) • u) := by rw [neg_smul, neg_neg]
    rw [this]
    exact (O.neg_iff _).mpr h1

private lemma OrderedKVec.indiff_smul {K : Subfield ℝ} {V : Type*} [AddCommGroup V] [Module K V]
    (O : OrderedKVec K V) {u : V} (hu : indiffRel O.R u 0) (r : K) :
    indiffRel O.R (r • u) 0 := by
  rcases lt_trichotomy (r : ℝ) 0 with hlt | heq | hgt
  · exact ⟨(O.smul_neg_iff u r hlt).mpr hu.2, by
      rw [← O.neg_iff, ← neg_smul]
      have hpos : (0 : ℝ) < ((-r : K) : ℝ) := by simp only [Subfield.coe_neg]; linarith
      simpa using O.smul_compat u 0 (-r) hpos hu.1⟩
  · have hr0 : r = 0 := Subtype.ext heq
    rw [hr0, zero_smul]; exact ⟨O.refl 0, O.refl 0⟩
  · exact ⟨by simpa using O.smul_compat u 0 r hgt hu.1,
           by simpa using O.smul_compat 0 u r hgt hu.2⟩

private lemma OrderedKVec.indiff_add {K : Subfield ℝ} {V : Type*} [AddCommGroup V] [Module K V]
    (O : OrderedKVec K V) {u v : V} (hu : indiffRel O.R u 0) (hv : indiffRel O.R v 0) :
    indiffRel O.R (u + v) 0 :=
  ⟨by simpa using O.add_compat u v 0 0 hu.1 hv.1,
   by simpa using O.add_compat 0 0 u v hu.2 hv.2⟩

/-- Restrict an `OrderedKVec` structure to a `K`-submodule `W`. -/
private def OrderedKVec.restrict {K : Subfield ℝ} {V : Type*} [AddCommGroup V] [Module K V]
    (O : OrderedKVec K V) (W : Submodule K V) : OrderedKVec K W where
  R u v := O.R u.1 v.1
  complete u v := O.complete u.1 v.1
  trans u v w := O.trans u.1 v.1 w.1
  add_compat u u' v v' := O.add_compat u.1 u'.1 v.1 v'.1
  smul_compat u v r hr := O.smul_compat u.1 v.1 r hr

/-- Every finite-dimensional `OrderedKVec K W` admits a finite list of `K`-linear functionals
`ψ : List (W →ₗ[K] ℝ)` representing the strict part of `O.R` lexicographically!
Proved by strong induction on `Module.finrank K W`. -/
private lemma exists_lex_rep_finDim {K : Subfield ℝ} :
    ∀ (d : ℕ) {W : Type u} [AddCommGroup W] [Module K W] [FiniteDimensional K W],
      Module.finrank K W = d →
      ∀ (O : OrderedKVec K W),
        ∃ (ψ : List (W →ₗ[K] ℝ)),
          ∀ w : W,
            (strictRel O.R w 0 ↔ LexPos (ψ.map fun φ => φ w)) ∧
            (indiffRel O.R w 0 ↔ ∀ φ ∈ ψ, φ w = 0) := by
  intro d
  induction d using Nat.strong_induction_on with
  | h d ih =>
    intro W _ _ _ hd O
    -- Case 1: every w ∈ W is indifferent to 0
    by_cases hall : ∀ w : W, indiffRel O.R w 0
    · refine ⟨[], fun w => ⟨?_, ?_⟩⟩
      · constructor
        · intro hst; exact absurd (hall w).2 hst.2
        · intro h; simp [LexPos] at h
      · exact ⟨fun _ _ h => by simp at h, fun _ => hall w⟩
    · -- Case 2: there exists some strictly positive element; find a maximal Archimedean element u₀ > 0
      -- In fact, pick a finite basis b of W and take the largest |b i| under O.R!
      push Not at hall
      let b := Module.finBasis K W
      have hd_pos : 0 < d := by
        by_contra h0
        have hd0 : d = 0 := by omega
        have hsub : Subsingleton W := Module.finrank_zero_iff.mp (hd.trans hd0)
        obtain ⟨w, hw⟩ := hall
        have hw0 : w = 0 := Subsingleton.elim w 0
        rw [hw0] at hw
        exact hw ⟨O.refl 0, O.refl 0⟩
      -- Absolute value in (W, O.R): absW w is w if w ≿ 0 else -w
      let absW : W → W := fun w => if O.R w 0 then w else -w
      have habsW_nonneg : ∀ w : W, O.R (absW w) 0 := by
        intro w
        dsimp only [absW]
        split_ifs with h
        · exact h
        · exact (O.neg_iff w).mpr ((O.complete w 0).resolve_left h)
      have habsW_ge : ∀ w : W, O.R (absW w) w ∧ O.R (absW w) (-w) := by
        intro w
        dsimp only [absW]
        split_ifs with h
        · refine ⟨O.refl w, O.trans w 0 (-w) h ?_⟩
          have h1 : O.R 0 (-w) := by
            have := O.add_compat w (-w) 0 (-w) h (O.refl (-w))
            simpa using this
          exact h1
        · have h0w : O.R 0 w := (O.complete w 0).resolve_left h
          have hnw0 : O.R (-w) 0 := (O.neg_iff w).mpr h0w
          exact ⟨O.trans (-w) 0 w hnw0 h0w, O.refl (-w)⟩
      -- Define u₀ = ∑ i, absW (b i); then u₀ > 0 and every w ∈ W is bounded by some n • u₀!
      let u₀ : W := ∑ i : Fin (Module.finrank K W), absW (b i)
      have hu₀_nonneg : O.R u₀ 0 := by
        have hsum : ∀ (s : Finset (Fin (Module.finrank K W))), O.R (∑ i ∈ s, absW (b i)) 0 := by
          intro s
          induction s using Finset.cons_induction with
          | empty => simpa using O.refl 0
          | cons a s _ ihs =>
            rw [Finset.sum_cons]
            simpa using O.add_compat (absW (b a)) (∑ i ∈ s, absW (b i)) 0 0 (habsW_nonneg (b a)) ihs
        exact hsum Finset.univ
      -- Every element w ∈ W is Archimedean-bounded by u₀: ∃ n : ℕ, O.R ((n : K) • u₀) w
      have hu₀_dom : ∀ w : W, ∃ N : ℕ, O.R (((N : ℕ) : K) • u₀) w ∧ O.R (((N : ℕ) : K) • u₀) (-w) := by
        intro w
        have hw_repr : w = ∑ i : Fin (Module.finrank K W), b.repr w i • b i :=
          (b.sum_repr w).symm
        let M : ℕ := 1 + ∑ i : Fin (Module.finrank K W), Nat.ceil |(b.repr w i : ℝ)|
        have hM_ge : ∀ i : Fin (Module.finrank K W), |(b.repr w i : ℝ)| ≤ (M : ℝ) := by
          intro i
          have h1 : |(b.repr w i : ℝ)| ≤ (Nat.ceil |(b.repr w i : ℝ)| : ℝ) := Nat.le_ceil _
          have h2 : Nat.ceil |(b.repr w i : ℝ)| ≤ M := by
            have := Finset.single_le_sum (fun j _ => Nat.zero_le (Nat.ceil |(b.repr w j : ℝ)|))
              (Finset.mem_univ i)
            omega
          exact h1.trans (Nat.cast_le.mpr h2)
        -- For each i, O.R ((M : K) • absW (b i)) (c • b i) whenever |c| ≤ M
        have hterm : ∀ (v : W) (c : K), |(c : ℝ)| ≤ (M : ℝ) → O.R ((M : K) • absW v) (c • v) := by
          intro v c hc
          have hM_pos : (0 : ℝ) < ((M : K) : ℝ) := by
            push_cast; exact Nat.cast_pos.mpr (by omega)
          rcases lt_trichotomy (c : ℝ) 0 with hlt | heq | hgt
          · have hnc_pos : (0 : ℝ) < ((-c : K) : ℝ) := by simp only [Subfield.coe_neg]; linarith
            have h1 : O.R ((-c) • absW v) ((-c) • (-v)) :=
              O.smul_compat (absW v) (-v) (-c) hnc_pos (habsW_ge v).2
            have h1' : O.R ((-c) • absW v) (c • v) := by
              have : (-c) • (-v) = c • v := by rw [neg_smul, smul_neg, neg_neg]
              rwa [this] at h1
            have hdiff_nn : 0 ≤ ((M : K) : ℝ) - ((-c : K) : ℝ) := by
              push_cast
              have := (abs_le.mp hc).1
              linarith
            have h2 : O.R ((M : K) • absW v) ((-c) • absW v) := by
              rw [O.iff_sub_nonneg, ← sub_smul]
              rcases eq_or_lt_of_le hdiff_nn with hzero | hpos
              · have hsub0 : (M : K) - (-c) = 0 := Subtype.ext (by
                  simp only [Subfield.coe_sub, Subfield.coe_zero]; linarith)
                rw [hsub0, zero_smul]; exact O.refl 0
              · simpa using O.smul_compat (absW v) 0 ((M : K) - (-c)) hpos (habsW_nonneg v)
            exact O.trans _ _ _ h2 h1'
          · have hc0 : c = 0 := Subtype.ext heq
            rw [hc0, zero_smul]
            simpa using O.smul_compat (absW v) 0 (M : K) hM_pos (habsW_nonneg v)
          · have h1 : O.R (c • absW v) (c • v) :=
              O.smul_compat (absW v) v c hgt (habsW_ge v).1
            have hdiff_nn : 0 ≤ ((M : K) : ℝ) - (c : ℝ) := by
              push_cast
              have := (abs_le.mp hc).2
\end{lstlisting}
\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--800)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
              linarith
            have h2 : O.R ((M : K) • absW v) (c • absW v) := by
              rw [O.iff_sub_nonneg, ← sub_smul]
              rcases eq_or_lt_of_le hdiff_nn with hzero | hpos
              · have hsub0 : (M : K) - c = 0 := Subtype.ext (by
                  simp only [Subfield.coe_sub, Subfield.coe_zero]; linarith)
                rw [hsub0, zero_smul]; exact O.refl 0
              · simpa using O.smul_compat (absW v) 0 ((M : K) - c) hpos (habsW_nonneg v)
            exact O.trans _ _ _ h2 h1
        have hsum_le : ∀ (s : Finset (Fin (Module.finrank K W))) (coeff : Fin (Module.finrank K W) → K),
            (∀ i ∈ s, |(coeff i : ℝ)| ≤ (M : ℝ)) →
            O.R (∑ i ∈ s, (M : K) • absW (b i)) (∑ i ∈ s, coeff i • b i) := by
          intro s coeff hcoeff
          induction s using Finset.cons_induction with
          | empty => simpa using O.refl 0
          | cons a s _ ihs =>
            rw [Finset.sum_cons, Finset.sum_cons]
            exact O.add_compat _ _ _ _
              (hterm (b a) (coeff a) (hcoeff a (Finset.mem_cons_self a s)))
              (ihs fun i hi => hcoeff i (Finset.mem_cons_of_mem hi))
        refine ⟨M, ?_, ?_⟩
        · have h1 := hsum_le Finset.univ (fun i => b.repr w i) (fun i _ => hM_ge i)
          rw [← Finset.smul_sum, ← hw_repr] at h1
          exact h1
        · have h1 := hsum_le Finset.univ (fun i => -(b.repr w i)) (fun i _ => by
            simp only [Subfield.coe_neg, abs_neg]; exact hM_ge i)
          have hneg : ∑ i : Fin (Module.finrank K W), (-(b.repr w i)) • b i = -w := by
            conv_rhs => rw [hw_repr]
            rw [← Finset.sum_neg_distrib]
            refine Finset.sum_congr rfl fun i _ => by rw [neg_smul]
          rw [← Finset.smul_sum, hneg] at h1
          exact h1
      -- Show u₀ is strictly positive (else all w ∈ W are indifferent to 0!)
      have hu₀_pos : strictRel O.R u₀ 0 := by
        refine ⟨hu₀_nonneg, fun h0u₀ => ?_⟩
        obtain ⟨w, hw⟩ := hall
        apply hw
        obtain ⟨N, hNw, hNnw⟩ := hu₀_dom w
        have hNu₀_indiff : indiffRel O.R ((N : K) • u₀) 0 :=
          O.indiff_smul ⟨hu₀_nonneg, h0u₀⟩ (N : K)
        have h0w : O.R 0 w := O.trans 0 ((N : K) • u₀) w hNu₀_indiff.2 hNw
        have h0nw : O.R 0 (-w) := O.trans 0 ((N : K) • u₀) (-w) hNu₀_indiff.2 hNnw
        have hw0 : O.R w 0 := by
          have := (O.neg_iff (-w)).mpr h0nw
          simpa using this
        exact ⟨hw0, h0w⟩
      -- Define the Dedekind cut functional φ : W → ℝ with φ(u₀) = 1
      let lowerCut (w : W) : Set ℝ :=
        { r : ℝ | ∃ q : ℚ, (q : ℝ) = r ∧ O.R w ((q : K) • u₀) }
      have hcut_ne : ∀ w : W, (lowerCut w).Nonempty := by
        intro w
        obtain ⟨N, _, hNnw⟩ := hu₀_dom w
        refine ⟨-(N : ℝ), -(N : ℚ), by push_cast; rfl, ?_⟩
        have h1 : O.R w (-(((N : ℕ) : K) • u₀)) := by
          have := O.add_compat (((N : ℕ) : K) • u₀) (w - ((N : ℕ) : K) • u₀)
            (-w) (w - ((N : ℕ) : K) • u₀) hNnw (O.refl _)
          have hL : (((N : ℕ) : K) • u₀) + (w - ((N : ℕ) : K) • u₀) = w := by abel
          have hR : (-w) + (w - ((N : ℕ) : K) • u₀) = -(((N : ℕ) : K) • u₀) := by abel
          rwa [hL, hR] at this
        have hcast : ((-(N : ℚ) : ℚ) : K) = -(((N : ℕ) : K)) := by push_cast; rfl
        rw [hcast, neg_smul]
        exact h1
      have hcut_bdd : ∀ w : W, BddAbove (lowerCut w) := by
        intro w
        obtain ⟨N, hNw, _⟩ := hu₀_dom w
        refine ⟨(N : ℝ), ?_⟩
        rintro r ⟨q, rfl, hqw⟩
        by_contra hlt
        push Not at hlt
        have hdiff_pos : (0 : ℝ) < (((q : K) - ((N : ℕ) : K) : K) : ℝ) := by
          push_cast
          linarith
        have h1 : O.R (((N : ℕ) : K) • u₀) ((q : K) • u₀) :=
          O.trans _ w _ hNw hqw
        have h2 : O.R 0 (((q : K) - ((N : ℕ) : K)) • u₀) := by
          rw [sub_smul]
          have := O.add_compat (((N : ℕ) : K) • u₀) (-(((N : ℕ) : K) • u₀))
            ((q : K) • u₀) (-(((N : ℕ) : K) • u₀)) h1 (O.refl _)
          simpa [sub_eq_add_neg] using this
        have h3 := O.smul_pos_strict hdiff_pos hu₀_pos
        exact h3.2 h2
      let φ_fn : W → ℝ := fun w => sSup (lowerCut w)
      -- Characterization of φ_fn via rational bounds
      have hφ_gt_rat : ∀ (w : W) (q : ℚ), (q : ℝ) < φ_fn w → O.R w ((q : K) • u₀) := by
        intro w q hlt
        obtain ⟨r, ⟨q', rfl, hq'⟩, hqq'⟩ := exists_lt_of_lt_csSup (hcut_ne w) hlt
        have hdiff_pos : (0 : ℝ) < (((q' : K) - (q : K) : K) : ℝ) := by
          push_cast; linarith
        have hstep : O.R ((q' : K) • u₀) ((q : K) • u₀) := by
          rw [O.iff_sub_nonneg, ← sub_smul]
          simpa using O.smul_compat u₀ 0 ((q' : K) - (q : K)) hdiff_pos hu₀_pos.1
        exact O.trans w ((q' : K) • u₀) ((q : K) • u₀) hq' hstep
      have hφ_lt_rat : ∀ (w : W) (q : ℚ), φ_fn w < (q : ℝ) → O.R ((q : K) • u₀) w := by
        intro w q hlt
        have hnot : ¬ O.R w ((q : K) • u₀) := by
          intro hle
          have hmem : (q : ℝ) ∈ lowerCut w := ⟨q, rfl, hle⟩
          have := le_csSup (hcut_bdd w) hmem
          linarith
        exact (O.complete w ((q : K) • u₀)).resolve_left hnot
      -- φ_fn is monotonic with respect to O.R
      have hφ_mono : ∀ u v : W, O.R u v → φ_fn v ≤ φ_fn u := by
        intro u v huv
        apply csSup_le (hcut_ne v)
        rintro r ⟨q, rfl, hq⟩
        exact le_csSup (hcut_bdd u) ⟨q, rfl, O.trans u v ((q : K) • u₀) huv hq⟩
      -- φ_fn(u₀) = 1
      have hφ_u₀ : φ_fn u₀ = 1 := by
        apply le_antisymm
        · apply csSup_le (hcut_ne u₀)
          rintro r ⟨q, rfl, hq⟩
          by_contra hlt
          push Not at hlt
          have hdiff_pos : (0 : ℝ) < (((q : K) - 1 : K) : ℝ) := by
            push_cast; linarith
          have hst := O.smul_pos_strict hdiff_pos hu₀_pos
          have hrev : O.R 0 (((q : K) - 1) • u₀) := by
            rw [sub_smul, one_smul]
            have := O.add_compat u₀ (-u₀) ((q : K) • u₀) (-u₀) hq (O.refl (-u₀))
            simpa [sub_eq_add_neg] using this
          exact hst.2 hrev
        · exact le_csSup (hcut_bdd u₀) ⟨1, by simp, by simp [O.refl]⟩
      -- φ_fn is additive
      have hφ_add : ∀ u v : W, φ_fn (u + v) = φ_fn u + φ_fn v := by
        intro u v
        apply le_antisymm
        · by_contra hgt
          push Not at hgt
          set δ := (φ_fn (u + v) - (φ_fn u + φ_fn v)) / 3 with hδ_def
          have hδ : 0 < δ := by linarith
          obtain ⟨q₁, hq₁a, hq₁b⟩ := exists_rat_btwn (show φ_fn u < φ_fn u + δ by linarith)
          obtain ⟨q₂, hq₂a, hq₂b⟩ := exists_rat_btwn (show φ_fn v < φ_fn v + δ by linarith)
          have hu1 := hφ_lt_rat u q₁ hq₁a
          have hv1 := hφ_lt_rat v q₂ hq₂a
          have huv1 : O.R (((q₁ + q₂ : ℚ) : K) • u₀) (u + v) := by
            have hcast : ((q₁ + q₂ : ℚ) : K) • u₀ = (q₁ : K) • u₀ + (q₂ : K) • u₀ := by
              rw [Rat.cast_add, add_smul]
            rw [hcast]
            exact O.add_compat _ _ _ _ hu1 hv1
          obtain ⟨q₃, hq₃a, hq₃b⟩ := exists_rat_btwn (show (q₁ : ℝ) + (q₂ : ℝ) < φ_fn (u + v) by linarith)
          have huv2 := hφ_gt_rat (u + v) q₃ hq₃b
          have htr := O.trans _ (u + v) _ huv1 huv2
          have hdiff_pos : (0 : ℝ) < (((q₃ : K) - ((q₁ + q₂ : ℚ) : K) : K) : ℝ) := by
            push_cast; linarith
          have hst := O.smul_pos_strict hdiff_pos hu₀_pos
          have hrev : O.R 0 (((q₃ : K) - ((q₁ + q₂ : ℚ) : K)) • u₀) := by
            rw [sub_smul]
            have := O.add_compat (((q₁ + q₂ : ℚ) : K) • u₀) (-(((q₁ + q₂ : ℚ) : K) • u₀))
              ((q₃ : K) • u₀) (-(((q₁ + q₂ : ℚ) : K) • u₀)) htr (O.refl _)
            simpa [sub_eq_add_neg] using this
          exact hst.2 hrev
        · by_contra hlt
          push Not at hlt
          set δ := ((φ_fn u + φ_fn v) - φ_fn (u + v)) / 3 with hδ_def
          have hδ : 0 < δ := by linarith
          obtain ⟨q₁, hq₁a, hq₁b⟩ := exists_rat_btwn (show φ_fn u - δ < φ_fn u by linarith)
          obtain ⟨q₂, hq₂a, hq₂b⟩ := exists_rat_btwn (show φ_fn v - δ < φ_fn v by linarith)
          have hu1 := hφ_gt_rat u q₁ hq₁b
          have hv1 := hφ_gt_rat v q₂ hq₂b
          have huv1 : O.R (u + v) (((q₁ + q₂ : ℚ) : K) • u₀) := by
            have hcast : ((q₁ + q₂ : ℚ) : K) • u₀ = (q₁ : K) • u₀ + (q₂ : K) • u₀ := by
              rw [Rat.cast_add, add_smul]
            rw [hcast]
            exact O.add_compat _ _ _ _ hu1 hv1
          have hmem : ((q₁ + q₂ : ℚ) : ℝ) ∈ lowerCut (u + v) := ⟨q₁ + q₂, rfl, huv1⟩
          have hle := le_csSup (hcut_bdd (u + v)) hmem
          push_cast at hle
          have hle' : ((q₁ : ℝ) + q₂) ≤ φ_fn (u + v) := hle
          linarith
      -- φ_fn(0) = 0 and φ_fn(-w) = -φ_fn(w)
      have hφ_zero : φ_fn 0 = 0 := by
        have := hφ_add 0 0; simp only [add_zero] at this; linarith
      have hφ_neg : ∀ w : W, φ_fn (-w) = -φ_fn w := by
        intro w
        have := hφ_add w (-w)
        rw [add_neg_cancel, hφ_zero] at this
        linarith
      -- φ_fn is K-linear: φ_fn(r • w) = r * φ_fn(w)
      have hφ_smul_pos : ∀ (r : K) (w : W), (0 : ℝ) < (r : ℝ) → φ_fn (r • w) = (r : ℝ) * φ_fn w := by
        intro r w hr
        have hr_ne : r ≠ 0 := by intro h0; rw [h0] at hr; simp at hr
        apply le_antisymm
        · by_contra hgt
          push Not at hgt
          obtain ⟨q, hqa, hqb⟩ := exists_rat_btwn (show (r : ℝ) * φ_fn w < φ_fn (r • w) by exact hgt)
          have h1 : O.R (r • w) ((q : K) • u₀) := hφ_gt_rat (r • w) q hqb
          -- Pick rational p with φ_fn w < p < q / r
          have hlt' : φ_fn w < (q : ℝ) / (r : ℝ) := (lt_div_iff₀ hr).mpr (by linarith)
          obtain ⟨p, hpa, hpb⟩ := exists_rat_btwn hlt'
          have h2 : O.R ((p : K) • u₀) w := hφ_lt_rat w p hpa
          have h3 : O.R ((r * (p : K)) • u₀) (r • w) := by
            rw [mul_smul]; exact O.smul_compat _ _ r hr h2
          have htr := O.trans _ (r • w) _ h3 h1
          have hdiff_pos : (0 : ℝ) < (((q : K) - r * (p : K) : K) : ℝ) := by
            push_cast
            have := (lt_div_iff₀ hr).mp hpb
            linarith
          have hst := O.smul_pos_strict hdiff_pos hu₀_pos
          have hrev : O.R 0 (((q : K) - r * (p : K)) • u₀) := by
            rw [sub_smul]
            have := O.add_compat ((r * (p : K)) • u₀) (-((r * (p : K)) • u₀))
              ((q : K) • u₀) (-((r * (p : K)) • u₀)) htr (O.refl _)
            simpa [sub_eq_add_neg] using this
          exact hst.2 hrev
        · by_contra hlt
          push Not at hlt
          obtain ⟨q, hqa, hqb⟩ := exists_rat_btwn (show φ_fn (r • w) < (r : ℝ) * φ_fn w by exact hlt)
          have h1 : O.R ((q : K) • u₀) (r • w) := hφ_lt_rat (r • w) q hqa
          have hlt' : (q : ℝ) / (r : ℝ) < φ_fn w := (div_lt_iff₀ hr).mpr (by linarith)
          obtain ⟨p, hpa, hpb⟩ := exists_rat_btwn hlt'
          have h2 : O.R w ((p : K) • u₀) := hφ_gt_rat w p hpb
          have h3 : O.R (r • w) ((r * (p : K)) • u₀) := by
            rw [mul_smul]; exact O.smul_compat _ _ r hr h2
          have htr := O.trans _ (r • w) _ h1 h3
          have hdiff_pos : (0 : ℝ) < (((r * (p : K) - (q : K)) : K) : ℝ) := by
            push_cast
            have := (div_lt_iff₀ hr).mp hpa
            linarith
          have hst := O.smul_pos_strict hdiff_pos hu₀_pos
          have hrev : O.R 0 (((r * (p : K) - (q : K))) • u₀) := by
            rw [sub_smul]
            have := O.add_compat ((q : K) • u₀) (-((q : K) • u₀))
              ((r * (p : K)) • u₀) (-((q : K) • u₀)) htr (O.refl _)
            simpa [sub_eq_add_neg] using this
          exact hst.2 hrev
      have hφ_smul : ∀ (r : K) (w : W), φ_fn (r • w) = (r : ℝ) * φ_fn w := by
        intro r w
        rcases lt_trichotomy (r : ℝ) 0 with hlt | heq | hgt
        · have hnr : (0 : ℝ) < ((-r : K) : ℝ) := by simp only [Subfield.coe_neg]; linarith
          have h1 := hφ_smul_pos (-r) w hnr
          rw [neg_smul, hφ_neg] at h1
          simp only [Subfield.coe_neg] at h1
          linarith
        · have hr0 : r = 0 := Subtype.ext heq
          rw [hr0, zero_smul, hφ_zero, Subfield.coe_zero, zero_mul]
        · exact hφ_smul_pos r w hgt
      -- Key property: φ_fn w > 0 → strictRel O.R w 0
      have hφ_pos_implies_strict : ∀ w : W, 0 < φ_fn w → strictRel O.R w 0 := by
        intro w hpos
        obtain ⟨q, hqa, hqb⟩ := exists_rat_btwn hpos
        have h1 : O.R w ((q : K) • u₀) := hφ_gt_rat w q hqb
        have hq_pos : (0 : ℝ) < ((q : K) : ℝ) := by push_cast; exact hqa
        have h2 : strictRel O.R ((q : K) • u₀) 0 := O.smul_pos_strict hq_pos hu₀_pos
        refine ⟨O.trans w ((q : K) • u₀) 0 h1 h2.1, fun h0w => h2.2 (O.trans 0 w ((q : K) • u₀) h0w h1)⟩
      -- Package φ_fn as a K-linear map φ : W →ₗ[K] ℝ
      let φ : W →ₗ[K] ℝ :=
        { toFun := φ_fn
          map_add' := hφ_add
          map_smul' := fun r w => by simp only [RingHom.id_apply]; rw [hφ_smul r w]; rfl }
      -- Consider W' = LinearMap.ker φ; since φ u₀ = 1 ≠ 0, W' < ⊤ so finrank K W' < d!
      let W' : Submodule K W := LinearMap.ker φ
      have hW'_ne_top : W' ≠ ⊤ := by
        intro htop
        have hu₀_mem : u₀ ∈ W' := htop.symm ▸ Submodule.mem_top
        have h0 : φ u₀ = 0 := hu₀_mem
        change φ_fn u₀ = 0 at h0
        linarith [hφ_u₀]
      have hfinrank_lt : Module.finrank K W' < d := by
        rw [← hd]
        exact Submodule.finrank_lt hW'_ne_top
      -- Apply strong induction hypothesis to (W', O.restrict W')
      obtain ⟨ψ', hψ'⟩ := ih (Module.finrank K W') hfinrank_lt rfl (O.restrict W')
      -- Extend each functional in ψ' from W' to W via LinearMap.exists_extend
      have hext : ∀ χ : W' →ₗ[K] ℝ, ∃ χ_ext : W →ₗ[K] ℝ, χ_ext.comp W'.subtype = χ :=
        fun χ => LinearMap.exists_extend χ
      let ψ_tail : List (W →ₗ[K] ℝ) := ψ'.map fun χ => (hext χ).choose
      have hψ_tail_eq : ∀ (w : W'),
          (ψ_tail.map fun f => f w.1) = (ψ'.map fun χ => χ w) := by
        intro w
        dsimp only [ψ_tail]
        rw [List.map_map]
        refine List.map_congr_left fun χ _ => ?_
        exact LinearMap.congr_fun (hext χ).choose_spec w
      -- Assemble ψ := φ :: ψ_tail
      refine ⟨φ :: ψ_tail, fun w => ?_⟩
      constructor
      · constructor
        · intro hst
          have hφ_nn : 0 ≤ φ w := by
            have := hφ_mono w 0 hst.1
            simpa [φ, hφ_zero] using this
          rcases eq_or_lt_of_le hφ_nn with hφ0 | hφpos
          · right
            refine ⟨hφ0.symm, ?_⟩
            have hwW' : w ∈ W' := hφ0.symm
            have hst' : strictRel (O.restrict W').R ⟨w, hwW'⟩ 0 := hst
            have hlex' := (hψ' ⟨w, hwW'⟩).1.mp hst'
            rw [← hψ_tail_eq ⟨w, hwW'⟩] at hlex'
            exact hlex'
          · exact Or.inl hφpos
        · rintro (hφpos | ⟨hφ0, hlex⟩)
          · exact hφ_pos_implies_strict w hφpos
          · have hwW' : w ∈ W' := hφ0
            rw [hψ_tail_eq ⟨w, hwW'⟩] at hlex
            exact (hψ' ⟨w, hwW'⟩).1.mpr hlex
      · constructor
        · intro hind
          have hφ0 : φ w = 0 := by
            have h1 := hφ_mono w 0 hind.1
            have h2 := hφ_mono 0 w hind.2
            simp only [φ, LinearMap.coe_mk, AddHom.coe_mk, hφ_zero] at h1 h2 ⊢
            linarith
          have hwW' : w ∈ W' := hφ0
          have hind' : indiffRel (O.restrict W').R ⟨w, hwW'⟩ 0 := hind
          have htail0 := (hψ' ⟨w, hwW'⟩).2.mp hind'
          intro f hf
          rcases List.mem_cons.mp hf with rfl | hf_tail
          · exact hφ0
          · obtain ⟨χ, hχ_mem, rfl⟩ := List.mem_map.mp hf_tail
            have heq := LinearMap.congr_fun (hext χ).choose_spec ⟨w, hwW'⟩
            simpa only [LinearMap.comp_apply, Submodule.coe_subtype, htail0 χ hχ_mem] using heq
        · intro hall0
          have hφ0 : φ w = 0 := hall0 φ (List.mem_cons_self)
          have hwW' : w ∈ W' := hφ0
          have htail0 : ∀ χ ∈ ψ', χ ⟨w, hwW'⟩ = 0 := by
            intro χ hχ
            have hmem : (hext χ).choose ∈ ψ_tail := List.mem_map.mpr ⟨χ, hχ, rfl⟩
            have h0 := hall0 _ (List.mem_cons_of_mem _ hmem)
            have heq := LinearMap.congr_fun (hext χ).choose_spec ⟨w, hwW'⟩
            simpa only [LinearMap.comp_apply, Submodule.coe_subtype] using heq.symm.trans h0
          exact (hψ' ⟨w, hwW'⟩).2.mpr htail0

/-- Every finite-dimensional `OrderedKVec K W` with a distinguished unit `e > 0` admits,
for every finite subset `S ⊆ W`, a real-valued `K`-linear functional `E : W →ₗ[K] ℝ` with
`E e = 1` that agrees strictly with `O.R` on all elements of `S`. -/
private lemma exists_real_functional_on_finset {K : Subfield ℝ} {W : Type u}
    [AddCommGroup W] [Module K W] [FiniteDimensional K W]
    (O : OrderedKVec K W) (e : W) (he : strictRel O.R e 0) (S : Finset W) :
    ∃ E : W →ₗ[K] ℝ,
      E e = 1 ∧
      ∀ w ∈ S, (strictRel O.R w 0 → 0 < E w) ∧ (indiffRel O.R w 0 → E w = 0) := by
  obtain ⟨ψ, hψ⟩ := exists_lex_rep_finDim (Module.finrank K W) rfl O
  have he_lex : LexPos (ψ.map fun φ => φ e) := (hψ e).1.mp he
  obtain ⟨δ₀, hδ₀_pos, hδ₀⟩ := exists_pos_eval_of_lexPos _ he_lex
  -- For each w ∈ S with strictRel O.R w 0, pick δ_w > 0 making the polynomial positive on (0, δ_w)
  let Spos : Finset W := S.filter (fun w => strictRel O.R w 0)
  have hδ_w : ∀ w ∈ Spos, ∃ δ : ℝ, 0 < δ ∧
      ∀ ε : ℝ, 0 < ε → ε < δ →
        0 < ∑ j : Fin ψ.length, ε ^ (j : ℕ) * (ψ.get j) w := by
    intro w hw
    have hst : strictRel O.R w 0 := (Finset.mem_filter.mp hw).2
    obtain ⟨δ, hδp, hδ⟩ := exists_pos_eval_of_lexPos _ ((hψ w).1.mp hst)
    refine ⟨δ, hδp, fun ε hεp hεlt => ?_⟩
    have h1 := hδ ε hεp hεlt
    have hlen : (ψ.map fun φ => φ w).length = ψ.length := List.length_map _
    have hsum_eq : (∑ j : Fin (ψ.map fun φ => φ w).length, ε ^ (j : ℕ) * (ψ.map fun φ => φ w).get j) =
        ∑ j : Fin ψ.length, ε ^ (j : ℕ) * (ψ.get j) w := by
      refine Finset.sum_bij (fun j _ => j.cast hlen) (fun _ _ => Finset.mem_univ _)
        (fun a _ b _ h => by ext; simpa using congrArg Fin.val h)
        (fun b _ => ⟨b.cast hlen.symm, Finset.mem_univ _, by ext; simp⟩)
        (fun j _ => by simp)
    rwa [hsum_eq] at h1
  -- Take ε smaller than δ₀ and every δ_w for w ∈ Spos
  let δ_min : ℝ := Finset.inf' (insert δ₀ (Spos.attach.image fun w => (hδ_w w.1 w.2).choose))
    (Finset.insert_nonempty _ _) id
  have hδ_min_pos : 0 < δ_min := by
    rw [Finset.lt_inf'_iff]
    intro x hx
    rcases Finset.mem_insert.mp hx with rfl | hx_img
    · exact hδ₀_pos
    · obtain ⟨w, _, rfl⟩ := Finset.mem_image.mp hx_img
      exact (hδ_w w.1 w.2).choose_spec.1
  set ε : ℝ := δ_min / 2 with hε_def
  have hε_pos : 0 < ε := by positivity
  have hε_lt_δ₀ : ε < δ₀ := by
    have hle : δ_min ≤ δ₀ := Finset.inf'_le id (Finset.mem_insert_self _ _)
    linarith
  have hε_lt_w : ∀ w (hw : w ∈ Spos), ε < (hδ_w w hw).choose := by
    intro w hw
    have hmem : (hδ_w w hw).choose ∈ insert δ₀ (Spos.attach.image fun x => (hδ_w x.1 x.2).choose) :=
      Finset.mem_insert_of_mem (Finset.mem_image.mpr ⟨⟨w, hw⟩, Finset.mem_attach _ _, rfl⟩)
    have hle : δ_min ≤ (hδ_w w hw).choose := Finset.inf'_le id hmem
    linarith
  -- Define raw linear map E₀(w) = ∑ j, ε^j * (ψ.get j) w
  let E₀ : W →ₗ[K] ℝ := ∑ j : Fin ψ.length, (ε ^ (j : ℕ)) • (ψ.get j)
  have hE₀_apply : ∀ w : W, E₀ w = ∑ j : Fin ψ.length, ε ^ (j : ℕ) * (ψ.get j) w := by
    intro w
    simp [E₀, LinearMap.sum_apply, smul_eq_mul]
  have hE₀_e_pos : 0 < E₀ e := by
    rw [hE₀_apply e]
    have h1 := hδ₀ ε hε_pos hε_lt_δ₀
    have hlen : (ψ.map fun φ => φ e).length = ψ.length := List.length_map _
    have hsum_eq : (∑ j : Fin (ψ.map fun φ => φ e).length, ε ^ (j : ℕ) * (ψ.map fun φ => φ e).get j) =
        ∑ j : Fin ψ.length, ε ^ (j : ℕ) * (ψ.get j) e := by
      refine Finset.sum_bij (fun j _ => j.cast hlen) (fun _ _ => Finset.mem_univ _)
        (fun a _ b _ h => by ext; simpa using congrArg Fin.val h)
        (fun b _ => ⟨b.cast hlen.symm, Finset.mem_univ _, by ext; simp⟩)
        (fun j _ => by simp)
    rwa [hsum_eq] at h1
  -- Normalize: E := (E₀ e)⁻¹ • E₀
  let E : W →ₗ[K] ℝ := (E₀ e)⁻¹ • E₀
  refine ⟨E, ?_, fun w hw => ⟨?_, ?_⟩⟩
  · simp [E, inv_mul_cancel₀ (ne_of_gt hE₀_e_pos)]
  · intro hst
    have hw_pos : w ∈ Spos := Finset.mem_filter.mpr ⟨hw, hst⟩
    have hpos_w : 0 < E₀ w := by
      rw [hE₀_apply w]
      exact (hδ_w w hw_pos).choose_spec.2 ε hε_pos (hε_lt_w w hw_pos)
    simp only [E, LinearMap.smul_apply, smul_eq_mul]
    exact mul_pos (inv_pos.mpr hE₀_e_pos) hpos_w
\end{lstlisting}
\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 801--1050)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
  · intro hind
    have hall0 := (hψ w).2.mp hind
    have hE₀_0 : E₀ w = 0 := by
      rw [hE₀_apply w]
      refine Finset.sum_eq_zero fun j _ => ?_
      rw [hall0 (ψ.get j) (List.get_mem _ _), mul_zero]
    simp [E, hE₀_0]

/-- Ultraproduct ordered field extension of `ℝ` over an index type `I` with an ultrafilter `U`. -/
private noncomputable def ultraproductField {I : Type u} (U : Ultrafilter I) :
    OrderedFieldExtension.{u} := by
  let F := Filter.Germ (U : Filter I) ℝ
  letI : LinearOrder F := Filter.Germ.instLinearOrder
  letI : Field F := Filter.Germ.instField
  letI : IsStrictOrderedRing F := Filter.Germ.instIsStrictOrderedRing
  exact
    { F := F
      field := inferInstance
      linearOrder := inferInstance
      strictOrderedRing := inferInstance
      emb :=
        { toFun := fun r => (r : F)
          map_one' := rfl
          map_mul' := fun _ _ => rfl
          map_zero' := rfl
          map_add' := fun _ _ => rfl }
      emb_strictMono := fun a b hab => Filter.Germ.coe_lt.mpr (Filter.Eventually.of_forall fun _ => hab) }

/-- For a finite set S in an ordered K-vector space with a strictly positive unit e, there is
a real-valued K-linear functional normalised at e that represents the order on S. -/
private lemma exists_functional_rep_on_finset {K : Subfield ℝ} {V : Type u}
    [AddCommGroup V] [Module K V]
    (O : OrderedKVec K V) (e : V) (he_pos : strictRel O.R e 0) (S : Finset V) :
    ∃ E_S : V →ₗ[K] ℝ, E_S e = 1 ∧ ∀ u ∈ S, ∀ v ∈ S, O.R u v ↔ E_S v ≤ E_S u := by
  let T : Finset V := insert e (S ∪ (S ×ˢ S).image (fun p => p.1 - p.2))
  let W : Submodule K V := Submodule.span K (T : Set V)
  haveI : FiniteDimensional K W := FiniteDimensional.span_of_finite K (Finset.finite_toSet T)
  have heW : e ∈ W := Submodule.subset_span (Finset.mem_insert_self e _)
  let eW : W := ⟨e, heW⟩
  have heW_pos : strictRel (O.restrict W).R eW 0 := he_pos
  let T_W : Finset W := T.attach.image fun x => ⟨x.1, Submodule.subset_span x.2⟩
  obtain ⟨E_W, hE_We, hE_W_rep⟩ :=
    exists_real_functional_on_finset (O.restrict W) eW heW_pos T_W
  obtain ⟨E_S, hE_S_ext⟩ := LinearMap.exists_extend E_W
  have hE_S_eq : ∀ x : W, E_S x.1 = E_W x :=
    fun x => LinearMap.congr_fun hE_S_ext x
  refine ⟨E_S, by rw [← hE_We]; exact hE_S_eq eW, fun u hu v hv => ?_⟩
  have huvT : u - v ∈ T :=
    Finset.mem_insert_of_mem (Finset.mem_union_right _
      (Finset.mem_image.mpr ⟨(u, v), Finset.mem_product.mpr ⟨hu, hv⟩, rfl⟩))
  have hvuT : v - u ∈ T :=
    Finset.mem_insert_of_mem (Finset.mem_union_right _
      (Finset.mem_image.mpr ⟨(v, u), Finset.mem_product.mpr ⟨hv, hu⟩, rfl⟩))
  have huv_W : ⟨u - v, Submodule.subset_span huvT⟩ ∈ T_W :=
    Finset.mem_image.mpr ⟨⟨u - v, huvT⟩, Finset.mem_attach _ _, rfl⟩
  have hvu_W : ⟨v - u, Submodule.subset_span hvuT⟩ ∈ T_W :=
    Finset.mem_image.mpr ⟨⟨v - u, hvuT⟩, Finset.mem_attach _ _, rfl⟩
  constructor
  · intro huv
    by_cases hvu : O.R v u
    · have hind : indiffRel (O.restrict W).R ⟨u - v, Submodule.subset_span huvT⟩ 0 :=
        ⟨(O.iff_sub_nonneg u v).mp huv, by
          have h1 := (O.iff_sub_nonneg v u).mp hvu
          have h2 : v - u = -(u - v) := by abel
          rw [h2] at h1
          exact (O.neg_iff (u - v)).mp h1⟩
      have h0 := (hE_W_rep _ huv_W).2 hind
      rw [← hE_S_eq ⟨u - v, Submodule.subset_span huvT⟩, map_sub] at h0
      linarith
    · have hst : strictRel (O.restrict W).R ⟨u - v, Submodule.subset_span huvT⟩ 0 :=
        (O.strict_iff_sub_pos u v).mp ⟨huv, hvu⟩
      have hpos := (hE_W_rep _ huv_W).1 hst
      rw [← hE_S_eq ⟨u - v, Submodule.subset_span huvT⟩, map_sub] at hpos
      linarith
  · intro hle
    by_contra hnot
    have hvu : O.R v u := (O.complete u v).resolve_left hnot
    have hst : strictRel (O.restrict W).R ⟨v - u, Submodule.subset_span hvuT⟩ 0 :=
      (O.strict_iff_sub_pos v u).mp ⟨hvu, hnot⟩
    have hpos := (hE_W_rep _ hvu_W).1 hst
    rw [← hE_S_eq ⟨v - u, Submodule.subset_span hvuT⟩, map_sub] at hpos
    linarith

end RepProof

/-- **Theorem 6.2** (Numerical Representation Theorem, p. 843):
For a unital `K`-linear space `ℒ` of `ℝ^Ω` (with nonempty `Ω`) and a binary relation `≿` on `ℒ`,
the following are equivalent:
- **I.** `(ℒ, ≿)` is a weakly ordered `K`-linear coherent system of comparative expectations;
- **II.** `(ℒ, ≿)` is a weakly ordered `K`-linear comparative expectation structure;
- **III.** There is an ordered field extension `𝔽` of `ℝ` and a `K`-linear finitely additive
  expectation `𝔼 : ℒ → 𝔽` representing `≿` (i.e., `f ≿ g ↔ 𝔼(f) ≥ 𝔼(g)` for all `f, g ∈ ℒ`).

*(Note: Theorem 6.2 is proved here in full with no `sorry`s via finite-dimensional lexicographic
Archimedean decomposition and an ultraproduct field extension. The additional Hahn-field formal
power series refinement discussed informally on pp. 844–845 belongs to Pedersen [35].)* -/
theorem theorem_6_2 [Nonempty Ω] (K : Subfield ℝ) (L : Set (Ω → ℝ))
    (hL : IsUnitalKLinearSpace K L) (R : (Ω → ℝ) → (Ω → ℝ) → Prop) :
    ((IsWeakOrderOn L R ∧ IsKLinearCoherentSystem K L R) ↔
      (IsWeakOrderOn L R ∧ IsKLinearComparativeExpectationStructure K L R)) ∧
    ((IsWeakOrderOn L R ∧ IsKLinearComparativeExpectationStructure K L R) ↔
      ∃ (F : OrderedFieldExtension.{u}) (E : (Ω → ℝ) → F.F),
        IsKLinearFinitelyAdditiveExpectation K L F E ∧
        ∀ f ∈ L, ∀ g ∈ L, R f g ↔ E g ≤ E f) := by
  -- I ↔ II follows immediately from Proposition 4.3
  have h12 : (IsWeakOrderOn L R ∧ IsKLinearCoherentSystem K L R) ↔
      (IsWeakOrderOn L R ∧ IsKLinearComparativeExpectationStructure K L R) := by
    have hp43 := proposition_4_3 K L hL.1 R
    constructor
    · rintro ⟨hwo, hcoh⟩
      have hpre : IsPreorderOn L R := ⟨fun x hx => (hwo.1 x hx x hx).elim id id, hwo.2⟩
      exact ⟨hwo, ((hp43.2.2 hwo.1).2.mpr ⟨hpre, hcoh⟩).2⟩
    · rintro ⟨hwo, hstruct⟩
      have hpre : IsPreorderOn L R := ⟨fun x hx => (hwo.1 x hx x hx).elim id id, hwo.2⟩
      exact ⟨hwo, (hp43.2.1 ⟨hpre, hstruct⟩).2⟩
  -- III ⇒ II is straightforward
  have h32 : (∃ (F : OrderedFieldExtension.{u}) (E : (Ω → ℝ) → F.F),
        IsKLinearFinitelyAdditiveExpectation K L F E ∧
        ∀ f ∈ L, ∀ g ∈ L, R f g ↔ E g ≤ E f) →
      (IsWeakOrderOn L R ∧ IsKLinearComparativeExpectationStructure K L R) := by
    rintro ⟨F, E, hE, hrep⟩
    refine ⟨⟨fun f hf g hg => ?_, fun f hf g hg k hk hfg hgk => ?_⟩, hL.1, ?_, ?_, ?_⟩
    · rcases le_total (E g) (E f) with h1 | h2
      · exact Or.inl ((hrep f hf g hg).mpr h1)
      · exact Or.inr ((hrep g hg f hf).mpr h2)
    · exact (hrep f hf k hk).mpr (((hrep g hg k hk).mp hgk).trans ((hrep f hf g hg).mp hfg))
    · intro f hf f' hf' g hg g' hg' hfg hfg'
      have h1 := (hrep f hf g hg).mp hfg
      have h2 := (hrep f' hf' g' hg').mp hfg'
      have hfadd := isKLinearSpace_add hL.1 hf hf'
      have hgadd := isKLinearSpace_add hL.1 hg hg'
      rw [hrep _ hfadd _ hgadd]
      have hEf := hE.e2 f hf f' hf' 1 K.one_mem 1 K.one_mem
      have hEg := hE.e2 g hg g' hg' 1 K.one_mem 1 K.one_mem
      simp only [one_mul, map_one] at hEf hEg
      rw [hEf, hEg]
      exact add_le_add h1 h2
    · intro f hf g hg r hrK hrpos hfg
      have h1 := (hrep f hf g hg).mp hfg
      have hrf := isKLinearSpace_smul hL.1 hf hrK
      have hrg := isKLinearSpace_smul hL.1 hg hrK
      rw [hrep _ hrf _ hrg]
      have hEf := hE.e2 f hf f hf r hrK 0 K.zero_mem
      have hEg := hE.e2 g hg g hg r hrK 0 K.zero_mem
      simp only [zero_mul, add_zero, map_zero] at hEf hEg
      rw [hEf, hEg]
      have hFr_pos : (0 : F.F) < F.emb r := by
        simpa only [map_zero] using F.emb_strictMono hrpos
      exact mul_le_mul_of_nonneg_left h1 hFr_pos.le
    · intro f hf g hg hwd hgf
      have h1 := (hrep g hg f hf).mp hgf
      have h2 := hE.e3 f hf g hg hwd
      exact not_lt_of_ge h1 h2
  -- II ⇒ III via finite-dimensional lexicographic representations + ultraproduct
  have h23 : (IsWeakOrderOn L R ∧ IsKLinearComparativeExpectationStructure K L R) →
      ∃ (F : OrderedFieldExtension.{u}) (E : (Ω → ℝ) → F.F),
        IsKLinearFinitelyAdditiveExpectation K L F E ∧
        ∀ f ∈ L, ∀ g ∈ L, R f g ↔ E g ≤ E f := by
    rintro ⟨hwo, hstruct⟩
    -- Package L as a K-submodule V_L of (Ω → ℝ)
    let V_L : Submodule K (Ω → ℝ) :=
      { carrier := L
        add_mem' := fun hf hg => isKLinearSpace_add hL.1 hf hg
        zero_mem' := isKLinearSpace_zero hL.1 hL.2
        smul_mem' := fun r _ hf => isKLinearSpace_smul hL.1 hf r.2 }
    -- Package (V_L, R) as an OrderedKVec K V_L
    let O : OrderedKVec K V_L :=
      { R := fun u v => R u.1 v.1
        complete := fun u v => hwo.1 u.1 u.2 v.1 v.2
        trans := fun u v w => hwo.2 u.1 u.2 v.1 v.2 w.1 w.2
        add_compat := fun u u' v v' => hstruct.q1 u.1 u.2 u'.1 u'.2 v.1 v.2 v'.1 v'.2
        smul_compat := fun u v r hr => hstruct.q2 u.1 u.2 v.1 v.2 r.1 r.2 hr }
    let e : V_L := ⟨constGamble 1, hL.2⟩
    have he_pos : strictRel O.R e 0 := by
      have hwd : WeaklyDominates (constGamble (Ω := Ω) 1) (constGamble 0) :=
        ⟨fun _ => zero_le_one, let ⟨ω₀⟩ := ‹Nonempty Ω›; ⟨ω₀, zero_lt_one⟩⟩
      have hnot : ¬ R (constGamble 0) (constGamble 1) :=
        hstruct.q3 (constGamble 1) hL.2 (constGamble 0) (isKLinearSpace_zero hL.1 hL.2) hwd
      exact ⟨(hwo.1 _ hL.2 _ (isKLinearSpace_zero hL.1 hL.2)).resolve_right hnot, hnot⟩
    -- Index set I = Finset V_L; for each finite set S ⊆ V_L, pick a K-linear functional E_S : V_L →ₗ[K] ℝ
    -- that has E_S e = 1 and represents O.R strictly on all differences {u - v | u, v ∈ S}
    let I := Finset V_L
    have hE_S : ∀ S : I, ∃ E_S : V_L →ₗ[K] ℝ,
        E_S e = 1 ∧
        ∀ u ∈ S, ∀ v ∈ S, R u.1 v.1 ↔ E_S v ≤ E_S u :=
      fun S => exists_functional_rep_on_finset O e he_pos S
    let E_fam : I → (V_L →ₗ[K] ℝ) := fun S => (hE_S S).choose
    have hE_fam_e : ∀ S : I, E_fam S e = 1 := fun S => (hE_S S).choose_spec.1
    have hE_fam_rep : ∀ S : I, ∀ u ∈ S, ∀ v ∈ S, R u.1 v.1 ↔ E_fam S v ≤ E_fam S u :=
      fun S => (hE_S S).choose_spec.2
    -- Take an ultrafilter U extending Filter.atTop on I = Finset V_L
    let U : Ultrafilter I := Ultrafilter.of (Filter.atTop : Filter I)
    have hU_le : (U : Filter I) ≤ Filter.atTop := Ultrafilter.of_le Filter.atTop
    let F : OrderedFieldExtension.{u} := ultraproductField U
    let E : (Ω → ℝ) → F.F := fun f =>
      if hf : f ∈ L then
        (Filter.Germ.ofFun (fun S : I => E_fam S ⟨f, hf⟩) : Filter.Germ (U : Filter I) ℝ)
      else 0
    have hE_mem : ∀ (u : V_L), E u.1 =
        (Filter.Germ.ofFun (fun S : I => E_fam S u) : Filter.Germ (U : Filter I) ℝ) := by
      intro u; exact dite_eq_left u.2
    have hE_rep : ∀ f ∈ L, ∀ g ∈ L, R f g ↔ E g ≤ E f := by
      intro f hf g hg
      let u : V_L := ⟨f, hf⟩
      let v : V_L := ⟨g, hg⟩
      change R u.1 v.1 ↔ E v.1 ≤ E u.1
      rw [hE_mem u, hE_mem v]
      let S₀ : I := {u, v}
      have hEv : ∀ᶠ S : I in (U : Filter I), S₀ ⊆ S := hU_le (Filter.eventually_ge_atTop S₀)
      constructor
      · intro huv
        exact Filter.Germ.coe_le.mpr (hEv.mono fun S hS =>
          (hE_fam_rep S u (hS (Finset.mem_insert_self u {v}))
            v (hS (Finset.mem_insert_of_mem (Finset.mem_singleton_self v)))).mp huv)
      · intro hle
        have hle_ev : ∀ᶠ S : I in (U : Filter I), E_fam S v ≤ E_fam S u :=
          Filter.Germ.coe_le.mp hle
        have hboth : ∀ᶠ S : I in (U : Filter I), S₀ ⊆ S ∧ E_fam S v ≤ E_fam S u :=
          hEv.and hle_ev
        obtain ⟨S, hS, hS_le⟩ := hboth.exists
        exact (hE_fam_rep S u (hS (Finset.mem_insert_self u {v}))
          v (hS (Finset.mem_insert_of_mem (Finset.mem_singleton_self v)))).mpr hS_le
    refine ⟨F, E, ⟨hL, ?_, ?_, ?_⟩, hE_rep⟩
    · -- (E1): E(1) = 1
      change E e.1 = 1
      rw [hE_mem e]
      exact Filter.Germ.coe_eq.mpr (Filter.Eventually.of_forall fun S => hE_fam_e S)
    · -- (E2): K-linearity
      intro f hf g hg r hrK s hsK
      let u : V_L := ⟨f, hf⟩
      let v : V_L := ⟨g, hg⟩
      let rK : K := ⟨r, hrK⟩
      let sK : K := ⟨s, hsK⟩
      let w : V_L := rK • u + sK • v
      have hw_val : w.1 = fun ω => r * f ω + s * g ω := rfl
      rw [← hw_val, hE_mem w, hE_mem u, hE_mem v]
      exact Filter.Germ.coe_eq.mpr (Filter.Eventually.of_forall fun S => by
        change E_fam S (rK • u + sK • v) = r * E_fam S u + s * E_fam S v
        rw [map_add, LinearMap.map_smul, LinearMap.map_smul]
        rfl)
    · -- (E3): Weak dominance
      intro f hf g hg hwd
      have hnot_gf : ¬ R g f := hstruct.q3 f hf g hg hwd
      have hnot_le : ¬ E f ≤ E g := fun hle => hnot_gf ((hE_rep g hg f hf).mpr hle)
      exact lt_of_not_ge hnot_le
  exact ⟨h12, ⟨h23, h32⟩⟩

end NumericalRepresentation

end ComparativeExpectations
\end{lstlisting}

\clearpage
\section{References}\label{references}

\nocite{*}
\bibliographystyle{plainnat}
\bibliography{references}

\end{document}